\documentclass[11pt]{article}
\usepackage{enumitem,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage[breaklinks,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Hom}{\operatorname{Hom}}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}\newcommand{\G}{\mathrm{Gal}}

\newcommand{\GQ}{G_{\Q}}\newcommand{\cts}{\mathrm{cts}}\newcommand{\Sha}{\operatorname{Sha}}\newcommand{\R}{\mathbb R}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{A noncuspidal Selmer section of the thrice-punctured line over $\mathbf Q$ with one finitely ramified Legendre representation has the integral Tate modules, at every prime, of the Legendre curve of a unique rational parameter, after Stix}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Fable~5.2 (Anthropic) at effort max}\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] December 2026}
\begin{document}\maketitle
\begin{abstract}
Starting from Stix's density dichotomy and the cuspidality criterion of Porowski's preprint arXiv:2509.15660, we prove that finite ramification of one Legendre representation of a noncuspidal Selmer section determines a unique rational parameter realizing all marked integral Tate modules. The case of the prime $3$ uses Zhang's preprint arXiv:2412.06812 on the Fontaine--Mazur conjecture, and the dyadic case OpenAI's October 2026 regular modularity theorem, also a preprint. We recognize the point section for parameters supported, together with their complements, on at most two primes, and for $5/14$. Everywhere ordinary completed abelian data on a split punctured line over $\Q$ or an imaginary quadratic field have boundary reductions of density zero. Over $\Q$, infinite-support ordinary data survive any prescribed finite geometric quotient joined to the full abelianization, whereas a quotient of order $512$ excludes a prescribed compact family. Schinzel's radical criterion gives an exact puncture-extension test, with a terminating local algorithm for every fixed exponent and all rational twists. McCallum and Sharifi's cup product yields integral lower-central obstructions of unbounded order that vanish locally and at every finite central exponent. Separately, each prescribed depth admits an infinite-support ordinary pair lifting that far at every coefficient prime and obstructed later.
\end{abstract}

\section{Sections and elliptic realizations}
Grothendieck asked whether every arithmetic section of a hyperbolic curve over a field finitely generated over $\Q$ is attached to a rational point or a rational cusp \cite[cote 149, \S3, scan 56, Conjecture A]{groth}. On an affine curve, a rational cusp contributes an entire packet of sections. Even when localizations are known to arise from points or cusps, the centre and its type can vary with the place. We consider
\[
 U=\mathbf P^1\setminus\{0,1,\infty\},\qquad
 E_t:\quad y^2=x(x-1)(x-t).
\]
Over a number field $k$, a section is a continuous splitting of the projection $\pi_1(U_k)\to G_k=\G(\bar k/k)$ up to geometric conjugacy. A Selmer section has at each finite place $v$ either a point $t_v\in U(k_v)$, called ordinary, or image in a cusp decomposition group. We allow every splitting in such a group. At a real place we use local point components. The centre is the point of the proper line in either case. An ordinary centre is integral if $t_v$ and $1-t_v$ are units. A section globally contained in a rational cusp decomposition group is called cuspidal. Write $s_a$ for the section of a rational point $a$.

For a prime $r$, write $L_r=s^*T_r(E)$, $V_r=L_r\otimes\Q_r$, and $\chi_r$ for the cyclotomic character. The marked ordered pair on two-torsion is $((0,0),(1,0))$. An integral realization at $a$ consists of $G_\Q$-linear isomorphisms $L_r\simeq T_r(E_a)$ for all $r$, with the isomorphism at two preserving the ordered pair. The isomorphisms may be similitudes with different multipliers.

\begin{theorem}[A single coefficient prime]\label{thm-sel-realization}
Let $s$ be a noncuspidal Selmer section of $U/\Q$. Fix a prime $r$. The following conditions are equivalent.
\begin{enumerate}
\item The representation $V_r$ is unramified outside a finite set of primes.
\item All but finitely many finite localizations of $s$ are ordinary and integral.
\item The marked integral system of $s$ has a realization at a rational parameter $a\ne0,1$.
\end{enumerate}
When these conditions hold the parameter is unique. If $v_p(j(E_a))<0$ for at most one finite prime $p$, then $s=s_a$. At $r=2$ the implication from finite ramification uses \cite[Theorem 1.1]{dyadic}.
\end{theorem}

Thus one can recover an elliptic curve even in cases where recognizing the section remains open. Proposition~\ref{prop-sel-toric} also recognizes the section when several potentially multiplicative places all have the same marked toric two-torsion point. Finiteness of the ramification is an input. Ordinary integrality on a density-one set already follows from Stix and Porowski, as shown below, but allows infinitely many exceptional primes. Helm and Voloch use finite descent on modular curves with a prescribed integral model \cite[Theorems 2 and 4]{hv}; our starting datum may have genuinely cuspidal localizations. Under a bound on the ramified primes that is uniform in the coefficient prime, Stix obtained from Serre's modularity conjecture, for a birationally liftable section and a family of elliptic curves whose residual representations along the section are irreducible at the primes used, an elliptic curve over $\Q$ with the same integral Tate modules: this is Step~4 in the proof of Theorem~32 of the first arXiv version of his paper \cite{stixv1}. The third version \cite{stix} does not contain that theorem. Theorem~\ref{thm-sel-realization} asks for one coefficient prime only.

The simultaneous finite contact test in Theorem~\ref{thm-legendre-all-contact} uses the entire local Tate class. Together with the $p$-adic theorem of Barr\'e-Sirieix, Diaz, Gramain and Philibert, the Tate calculation recognizes every parameter for which the parameter and its complement are supported on at most two primes. A separate finite calculation recognizes $5/14$, which has contacts at three odd primes. The rank-one theorem for the pointed cubic (Theorem~\ref{thm-legendre-rankone}) uses a separate arithmetic condition.

The companion abelian statement uses the full power completion
$\widehat{k^\times}=\varprojlim_m k^\times/(k^\times)^m$.
The maps to local completions are denoted by restriction; brackets denote ordinary Kummer classes. If $D\subset\mathbf P^1(k)$ is a finite marking of at least three points, choose a coordinate in which $\infty\in D$ and put $S=D\setminus\{\infty\}$. An ordinary completed tuple is a list $A_c\in\widehat{k^\times}$, $c\in S$, together with points $x_v\in k_v\setminus S$ such that $(A_c)_v=[x_v-c]$ for each $c$ and every finite $v$. This is a condition in the abelian quotient alone. We omit the finitely many primes of bad reduction of the marking when speaking of integral points.

\begin{theorem}[Density for ordinary abelian data]\label{thm-sel-abelian}
Let $k=\Q$ or an imaginary quadratic field. For any finite marking $D$ as above and any ordinary completed tuple on its complement, the set of finite places at which the reduction of $x_v$ belongs to $D$ has natural density zero among the prime ideals of $k$, ordered by norm.
\end{theorem}

In particular, the integrality conclusion for an everywhere ordinary tuple requires no nonabelian section under the hypotheses of Theorem~\ref{thm-sel-abelian}. A fixed abelian quotient modulo powers gives an explicit upper bound on the density, but by itself leaves room for nonintegral places. Every prescribed finite collection of local open neighbourhoods contains an entire Cantor family of nonrational tuples, even after prescribing agreement modulo $H$th powers with one rational point chosen in those neighbourhoods (Theorem~\ref{thm-ordinary-punctures}). Every coordinate can have infinitely many private support primes.

Betts, Kumpitsch and L\"udtke \cite[Definition 1.5 and Theorems A--C]{bkl} connect refined Chabauty--Kim loci and finite descent for sections satisfying ordinary local conditions, including the model over $\Z[1/2]$. Kim, Li and L\"udtke \cite[Theorems~1.1--1.2]{kll} compute cyclotomic polylogarithmic loci, in particular over $\Q(\zeta_8)$. Pop \cite[Theorems~1.3 and~1.7]{pop} treats splittings with a function-field lifting condition. Our integral realization uses the full section and allows finite cuspidal localizations. Porowski's later theorem identifies noncuspidal Selmer sections from equal stable reductions on a set of primes having positive upper density after every finite extension \cite[Theorems~1.5 and~7.1]{porowski2026}. That hypothesis concerns equality of reductions; it is not supplied by an isomorphism of Legendre Tate modules. Thus the newer theorem does not remove the recognition condition in Theorem~\ref{thm-sel-realization}. On the Fermat curves with the coordinate divisors removed, every Selmer section over $\Q$ is cuspidal: for prime exponents at least seven this is a theorem of Steklov \cite[Theorem~A]{steklov}, and \cite{fermatsel} proves it in every degree at least three. An equivalence of the kind in Theorem~\ref{thm-sel-realization} also appears in Steklov's preprint \cite[Proposition~3.8]{steklov2}, for Selmer sections of the moduli stack of elliptic curves over $\Q$: almost all localizations come from elliptic curves with good reduction if and only if the section has the integral Tate modules of an elliptic curve over $\Q$, and if and only if for some prime $\ell\ge5$ the $\ell$-adic representation is irreducible and unramified outside a finite set of primes. The same preprint proves that a Selmer section of $U\setminus\{t^2-t+1=0\}$ with such a representation comes from a rational point or a cusp \cite[Theorem~C]{steklov2}. The sections of $U$ in Theorem~\ref{thm-sel-realization} are not assumed to extend to that open subset. The recognition of rational tangents within a single global cusp packet \cite[Theorem A]{tangents} is a different question.

\subsection*{Finite tests with different quantifiers}
Write $\Pi=\pi_1(U)$, $\Delta=\pi_1(U_{\bar\Q})$, and $D'=\overline{[\Delta,\Delta]}$. For \emph{every} arithmetic normal $N\subset\Delta$ of finite index in $\Delta$, there exists an everywhere ordinarily locally matching section of $\Pi/(N\cap D')$ whose full completed pair has both prime supports infinite and whose image in $\Pi/N$ is the rational point $3$ (Theorem~\ref{thm-ordinary-finite-quotient}). For \emph{one} such quotient of order $512$ in its geometric part, a closed family homeomorphic to the Cantor set has an empty locally matching section fibre, already with nine prescribed local centres and one prescribed eighth-power class (Theorem~\ref{thm-sel-512}). In particular the finite test can distinguish particular families while the first theorem rules out uniform detection. We also give the exact common-character obstruction to initializing one new puncture while keeping finitely many prescribed points, with a dyadic field recursion and its stabilization bound (Theorems~\ref{thm-puncture-dyadic-recursion} and~\ref{thm-puncture-finite-character-test}).

Harari and Stix identify survival of all finite torsors in a prescribed quotient with interpolation of the same local point sections, allowing a missing set of places of Dirichlet density zero \cite[Theorem 2.1, remarks (1) and (3)]{HarariStix}. Our examples keep the whole abelianization and vary the single finite geometric test. They distinguish the order of the quantifiers in that comparison.

There is a third distinction, even above a fixed rational point. In the pro-$37$ lower central tower, at every weight $w=32+36j$, $j\ge0$, an integral family of class-$(w-1)$ sections equal to the point $37$ through class $w-2$ has next obstruction $a\Omega_w$, $a\in\Z_{37}$, with $\Omega_w$ of order $37^{v_{37}(B_w/w)}$. These orders are unbounded. All the obstructions become zero upon local restriction and reduction at every finite central exponent (Theorem~\ref{thm-sel-nil}). The point itself always supplies one compatible tower. It is the specified predecessor that can fail to lift.
\section{Proof overview}
The density dichotomy of Stix applies to the Legendre family because its invariant $j$ has poles at all three cusps. Porowski's reduction theorem rules out one of the two alternatives for a noncuspidal section. Thus good local fibres already account for a density-one set of traces. A one-dimensional constituent would contribute a finite-order character times an integral power of the cyclotomic character. At split primes its trace would violate Hasse's inequality. Under finite ramification the resulting irreducible representation is modular. Its traces on the good local fibres force its Hecke field to be $\Q$. We then recover all Tate lattices, and an invariant visible on four-torsion removes a possible quadratic twist. To recognize a point when only one cusp is possible we use a function which is a unit and takes the value one precisely at that cusp.

For the abelian theorem one uses the same three functions, now locally principal units at the primes in question. A single nonzero integral valuation makes a finite Kummer group as large as the full group of affine transformations. Counting the transformations that fix a root gives a product of factors $1-1/\ell$. Testing at arbitrarily many coefficient primes drives this product to zero. The finite unit group of the base enters only when no nonzero valuation can be found.

The infinite-support construction adjusts two rational coefficients at fresh primes while lifting points on one specified component of a pointed cover. The opposite example uses a cyclic cover of the tripod whose proper Jacobian two-cover detects a quaternion with nonzero sum of local invariants. The characters common to every factor of a boundary fibre determine whether fresh primes can realize the simultaneous CRT prescription. Finally, deforming the point $37$ in two successive integral central grades converts the known cyclotomic cup into an obstruction whose associative-word coefficient is primitive.
\section{Good fibres and irreducibility}
We spell out why density on the original base can be invoked before modularity.
\begin{proposition}[Stix and Porowski]\label{prop-sel-density}
Suppose $X/k$ is a smooth geometrically connected hyperbolic curve over a number field admitting a family of elliptic curves whose $j$-invariant has a pole at each boundary point. For a noncuspidal Selmer section the ordinary integral places have Dirichlet density one. For each $n\ge1$ only finitely many ordinary boundary contacts have positive multiplicity indivisible by $n$. Both assertions apply to every geometrically connected finite \'etale cover of $U_k$.
\end{proposition}
\begin{proof}
Stix \cite[Definition 8 and Theorem 10]{stix} gives the contact divisibility and two possibilities: density-one ordinary integrality, or boundary reduction at every place outside a finite set. The latter implies global cuspidality by Porowski \cite[Corollary 3.11]{porowski}. Its hypothesis is reduction to a cusp, which includes an ordinary point specializing to the boundary. This argument applies over $k$ itself. On a finite cover the Legendre family pulls back, and the finite map of smooth completions takes every missing point to a cusp. Each pullback pole has its original positive order multiplied by its ramification index.
\end{proof}

\begin{lemma}[Characters at a good fibre]\label{lem-sel-irreducible}
For a noncuspidal Selmer section of $U/\Q$, every $V_r$ is absolutely irreducible. It is de Rham at $r$ with weights $0,-1$, in the convention in which $\Q_r(1)$ has weight $-1$.
\end{lemma}
\begin{proof}
At an ordinary point over $\Q_r$ the representation is the Tate module of an elliptic curve. At a cusp it is a quadratic twist of an extension of $\Q_r$ by $\Q_r(1)$, by the local Tate description \cite[\S4.3]{stix}. At the coefficient prime this follows by applying Tate uniformization first to the complete parameter field $\Q_r((z))$ at the cusp, where the residue field has characteristic zero. After the splitting twist its torsion is obtained from $r$-power roots of unity and compatible roots of the Tate parameter. Pulling the resulting exact sequence back along the local splitting gives the stated extension. Such extensions, including the ones with nonintegral completed Kummer exponent, are semistable \cite[II.4.4]{berger}. Thus in both cases the representation is de Rham with the stated weights.

Suppose a line were stable over $\overline\Q_r$. The line and its character are defined over a finite coefficient field: take an eigenline of any nonscalar matrix in the image, or, if all are scalar, any rational line. Both constituents are de Rham characters since the category is closed under subquotients. A de Rham character of $G_\Q$ is finite order times a power of $\chi_r$. Indeed Tate's local algebraicity theorem \cite[III, Appendix A.7, Theorem 3]{serre} gives this equality on an open subgroup of the inertia at $r$. There is only one embedding of the local base $\Q_r$. After division by that power the remaining character has finite image on inertia at $r$. By Kronecker--Weber the global character factors through $\prod_p\Z_p^\times$. A fixed positive power sends the compact coefficient-unit image into a torsion-free pro-$r$ group. For $p\ne r$ that power kills both the finite torsion and the open pro-$p$ part of $\Z_p^\times$. By continuity and density of the finite-support product it kills the whole product outside $r$. A further power kills the finite image at $r$. This proves the assertion even without a ramification bound.

The determinant is $\chi_r$, so the two constituents would be $\eta$ and $\eta^{-1}\chi_r$ for a finite-order $\eta$. Primes split in its kernel field have positive density by Chebotarev \cite[Theorem 8.31]{ant}. By Proposition~\ref{prop-sel-density} such a prime $p$ may be chosen with $p\ne2,r$ and an ordinary integral centre. At arithmetic Frobenius its trace would be $p+1$, whereas a good elliptic fibre has absolute trace at most $2\sqrt p$. This proves absolute irreducibility.
\end{proof}

\section{From one representation to the marked parameter}
First we produce a rational isogeny class, then select an elliptic curve and a marked equation inside that class.

\begin{proof}[Proof of the equivalences and uniqueness in Theorem~\ref{thm-sel-realization}]
Assume (1). Lemma~\ref{lem-sel-irreducible} gives absolute irreducibility, de Rhamness and distinct weights at $r$. The determinant $\chi_r$ is odd. For odd $r$, the regular Fontaine--Mazur theorem over $\Q$ is Pan's theorem for $r\ge5$ and Zhang's completion at $r=3$ \cite[Theorem 1.0.4]{pan} \cite[Theorems 1.0.1--1.0.2]{zhang}. For $r=2$ we invoke the stated Theorem 1.1 of the preprint \cite{dyadic}; the mod-two triviality of $E[2]$ would preclude several older modularity lifting criteria. We obtain a cuspidal eigenform up to character twist. In the arithmetic normalization the weights of the representation of a weight-$w$ eigenform are $0,1-w$. The weight gap forces $w=2$. A twisting character is de Rham since it occurs as a line in the tensor product of the representation with the dual of the modular one. The character computation in Lemma~\ref{lem-sel-irreducible} therefore absorbs a finite-order character into the eigenform, and the weights force the remaining Tate twist to be zero. The determinant gives trivial nebentype. Let $f$ denote the normalized newform.

On the density-one set of ordinary integral places $p\ne2,r$ outside the level, $a_p(f)=p+1-\#E_{t_p}(\F_p)\in\Z$. Every algebraic conjugate of $f$ has the same eigenvalues there. For each conjugate compare its $r$-adic trace with the trace of $f$. The arithmetic Frobenius elements from this set, taken with all their conjugates, are dense in $G_\Q$: each class in each finite Galois quotient has a positive-density set of primes. Thus continuity gives equal traces everywhere, in particular at every prime away from the level and $r$. Multiplicity one for normalized newforms gives equality of the forms \cite[Theorem 9.4 and the paragraph after Example 9.5]{stein}. Consequently $f$ has rational coefficients. Eichler--Shimura yields an elliptic curve $E/\Q$ with this system of traces \cite[Proposition 11.21 and proof]{mf}. For any coefficient prime $h$, compare $V_h$ with $V_h(E)$ on the same density-one set of good fibres, omitting $h$ and the bad primes of $E$. Continuity again gives equality of traces. In characteristic zero traces determine semisimplification, and $V_h$ is absolutely irreducible by Lemma~\ref{lem-sel-irreducible}. Thus $V_h\simeq V_h(E)$ as $\Q_h[G_\Q]$-modules. Here the Frobenius comparison uses actual integral good fibres even when finite ramification has not yet been proved at $h$.

Only finitely many primes $h$ admit a rational $h$-isogeny out of $E$, by Mazur \cite[Theorem 1]{mazur}. At every other $h$, $E[h]$ is irreducible over $\F_h$. Inside $V_h(E)$ rescale the image of $L_h$ to be contained in $T_h(E)$ with nonzero reduction. The reduction must span $E[h]$, and Nakayama's lemma gives equality. At each of the finitely many remaining $h$, rescale the image $M_h$ of $L_h$ to contain $T_h(E)$. Its quotient is a finite $G_\Q$-stable subgroup of $V_h(E)/T_h(E)=E[h^\infty]$. Quotient $E$ by the sum of these finitely many primary subgroups. To see the resulting lattice, identify the rational Tate spaces by the isogeny. The inverse image of the target lattice contains the source lattice, and its quotient in $E[h^\infty]$ is exactly the $h$-primary kernel. Thus the new elliptic curve $E'$ has the prescribed lattices at every prime. Transport the ordered pair at two.

The marked two-torsion gives an equation $y^2=(x-e_1)(x-e_2)(x-e_3)$ over $\Q$, with $P=(e_1,0)$ and $Q=(e_2,0)$ the ordered points. We need $e_2-e_1$ to be a rational square. A short calculation also explains what the ordering contributes. Set $u^2=e_2-e_1$ and $v^2=e_2-e_3$. A half of $Q$ is
\[
 H=(e_2+uv,-uv(u+v)).
\]
Indeed the line of slope $-(u+v)$ through $Q$ is tangent at $H$. Changing the sign of $v$ alone adds $P$ to $H$: addition of $P$ sends the abscissa $x$ to $e_1+(e_1-e_2)(e_1-e_3)/(x-e_1)$, and its ordinate to $-y(e_1-e_2)(e_1-e_3)/(x-e_1)^2$. Substitution gives the point for $(u,-v)$. Simultaneous sign change negates $H$, or equivalently adds $Q$. Therefore the $Q$-coefficient of $\sigma H-H$ in the ordered basis $P,Q$ of $E'[2]$ records precisely the sign of $\sigma u/u$. Changing $H$ by a rational two-torsion point leaves the difference unchanged. For the universal Legendre curve $e_2-e_1=1$, so that coefficient vanishes on the entire arithmetic fundamental group; the formula holds over $\Q(t)$ and extends to the finite \'etale four-torsion on $U$. The ordered integral comparison forces the same vanishing on $E'$. Thus $e_2-e_1=d^2$ in $\Q^\times$. Substitution $x=e_1+d^2X$, $y=d^3Y$ gives the Legendre parameter $a=(e_3-e_1)/d^2$ with the asserted ordering. This proves (3).

For uniqueness suppose $a,b$ both realize the marked system. Faltings's comparison of homomorphisms \cite[\S1(b), applied to the product]{faltings} gives an isogeny. The endomorphism ring over $\Q$ of an elliptic curve is $\Z$: an endomorphism acts faithfully on its rational tangent line, and the resulting rational number is integral. The group of homomorphisms $E_a\to E_b$ is therefore freely generated by one isogeny $\phi$. Every integral comparison at $h$ is a multiple $c_h T_h\phi$, $c_h\in\Z_h$, by the integral comparison for the product. Its determinant has valuation $2v_h(c_h)+v_h(\deg\phi)=0$. Hence $\deg\phi=1$. At two a unit scalar has reduction one, so $\phi$ preserves the ordering. Its induced affine change on the $x$-lines fixes both $0$ and $1$, hence also takes the third abscissa $a$ to $a=b$.

If (3) holds, omit $2$ and the bad reduction primes of $E_a$. At any remaining prime $p$ use a coefficient prime $h\ne p$. A cuspidal localization would have, after killing a quadratic character over a finite extension of residue size $q$, Frobenius trace $1+q$. The good elliptic curve has absolute trace at most $2\sqrt q$ there. A nonintegral ordinary localization has negative valuation of
\[
 j(t)=256\frac{(1-t+t^2)^3}{t^2(1-t)^2}.
\]
Indeed at an odd prime a positive valuation of $t$ or $1-t$ makes the numerator a unit, while $v(t)<0$ gives $v(j)=2v(t)<0$. Such a fibre is potentially multiplicative and has nontrivial infinite inertia after its quadratic splitting extension, by Tate uniformization. This contradicts unramifiedness of the good curve. We have proved (2). Finally, (2) implies (1) at every $r$ since $E$ above an ordinary integral centre is an elliptic scheme outside $2$, and its prime-to-$p$ torsion is unramified.
\end{proof}

\section{Recognizing a section from omitted cusps}
We isolate the place where a calculation of a representation becomes a calculation of the section itself. For $k=\Q$ or imaginary quadratic we will use the following observation. A class $C\in\widehat{k^\times}$ whose finite valuations are ordinary integers supported on a finite set lies in $[k^\times]$. Indeed, let $P$ be the subgroup of principal divisors in the free group $D_f$ on the finite primes. The map $k^\times\to P$ splits abstractly because $P$ is free. Its kernel is the finite unit group $\mu(k)$. If $h$ kills the class group then $hD_f\subset P\subset D_f$. These inclusions show that $\widehat P\to\widehat D_f$ is injective: composing with multiplication by $h$ in the other direction gives $h$ on the torsion-free group $\widehat P$. The completion of a free abelian group embeds by its basis coordinates into a product of copies of $\widehat\Z$, as every vector modulo a fixed exponent has finite support. An ordinary divisor in the image of $\widehat P$ is principal since its reduction modulo $hD_f$ lies in $P/hD_f$. Divide $C$ by a generator of this principal divisor. The result has every valuation zero and lies in $\mu(k)$. This proves the observation; in particular finite class number suffices without assuming class number one.

\begin{proposition}[Two omitted cusps]\label{prop-sel-two-omitted}
Let $k=\Q$ or an imaginary quadratic field, let $D\subset\mathbf P^1(k)$ have at least three elements, and let $s$ be a Selmer section of $\mathbf P^1_k\setminus D$. Suppose that at least one finite localization is ordinary, that all finite cuspidal centres avoid two distinct marked points $c,d$, and that ordinary centres reduce to $c$ or $d$ at only finitely many places of good reduction of the marking. Then $s$ is a rational point section.
\end{proposition}
\begin{proof}
Choose a fractional linear coordinate $f$ with zero $c$ and pole $d$. At any cusp $b$ other than $c,d$, $f$ extends invertibly over $b$, so its Kummer class there is $[f(b)]$ independently of the chosen splitting. At every ordinary place it is $[f(x_v)]$. Thus $C=s^*[f]$ has ordinary integer valuations everywhere, zero at all but finitely many places. The observation above gives $C=[u]$ for $u\in k^\times$. The local Kummer maps are injective: valuations give the factor $\Z$ and powers separate points in the compact local unit group. At an ordinary place this forces the rational number in the coordinate line $u$ to give the interior point $a=f^{-1}(u)$. At a cusp $b$ the same argument would force $b=a$. Hence every finite centre is $a$. The section is noncuspidal because it has an ordinary localization (point and cusp sections have distinct unit data, using a coordinate regular at the cusp with unique fibre there). Stix's finite-support criterion \cite[Corollary 5]{stix} now gives $s=s_a$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm-sel-realization}]
At every finite prime where $v(j(E_a))\ge0$, the curve has potentially good reduction. A cusp localization would give, over a common finite extension where the quadratic twist dies and the curve has good reduction, Frobenius trace $1+q$ for its prime-to-residue-characteristic Tate module. This contradicts Hasse as before. There is consequently at most one finite place with a cuspidal centre. Condition (2) and Proposition~\ref{prop-sel-two-omitted} give $s=s_b$ for some $b\in U(\Q)$, and uniqueness of the marked realization gives $b=a$.
\end{proof}

\begin{corollary}[The twenty-one parameters]\label{cor-sel-twenty-one}
If $a$ and $1-a$ are units in $\Z[1/6]$, every noncuspidal Selmer section with marked integral realization $E_a$ equals $s_a$. These parameters form the four cross-ratio orbits of $2,3,4,9$.
\end{corollary}
\begin{proof}
Clearing denominators gives a primitive triple of positive integers $u+v=w$, with the primes of $uvw$ in $\{2,3\}$, up to permutation of the homogeneous coordinates and sign. The three entries are pairwise coprime. A repeated one yields $(1,1,2)$, and otherwise one entry must be $1$ and the other two consecutive pure powers of two and three. If $3^b+1=2^a$, then $a\le2$ by reduction modulo eight, giving $(3,4)$. If $2^a+1=3^b$, then $a=1$ yields $(2,3)$, $a=2$ is impossible, and $a\ge3$ forces $b$ even modulo eight. The two positive even factors $3^{b/2}-1,3^{b/2}+1$ of $2^a$ differ by two, so they are $2,4$, giving $(8,9)$. The transformations generated by $a\mapsto1-a$ and $a\mapsto1/a$ give all six orderings, with orbit sizes $3,6,6,6$. The invariant $j$ is constant on these orbits. At $a=2,3,4,9$ its two-adic valuations are respectively $6,6,4,2$, and it is integral outside $2,3$. Apply Theorem~\ref{thm-sel-realization}.
\end{proof}

\begin{proposition}[The three toric two-torsion points]\label{prop-sel-toric}
Let $E_a$ be a marked integral realization. At a finite place of potentially multiplicative reduction its toric line is the canonical line $\Q_2(1)$ after passage to a split Tate extension. Intersect it with $T_2E_a$ and reduce modulo two; this gives a nonzero marked point of $E_a[2]$, independent of the splitting field. A cusp there must be zero, one, or infinity according as this point is $(1,0)$, $(0,0)$, or $(a,0)$. At an ordinary such place its parameter equals $a$ itself. If only one of the three marked toric points occurs among all places of potentially multiplicative reduction, then $s=s_a$.
\end{proposition}
\begin{proof}
Over a finite extension $F/\Q_p$ splitting the reduction, Tate uniformization gives the exact sequence with kernel $\Z_2(1)$ and quotient $\Z_2$. The intersection is saturated, and the rational cyclotomic line is unique since $\mathrm{Hom}_{G_F}(\Q_2(1),\Q_2)=0$. It stays unique after further finite extension, proving independence. For the universal curve near the missing point zero over the complete parameter field $\Q_p((t))$, the roots $0,t$ specialize to the node and $(1,0)$ to the nonidentity point of order two in the smooth multiplicative component. This is the image of $-1$ in the uniformization. The same computation with $t\mapsto1-t$ interchanges the first two roles at one. At infinity pass to a splitting twist and replace the abscissa by $x/t$. Its roots $0,1/t,1$ put the old $(t,0)$ in the nonidentity smooth toric position. These descriptions over the characteristic-zero residue field apply also at $p=2$. The tangent parameter changes the extension class but preserves that cyclotomic line and its marked reduction. Restriction to the local splitting and the ordered integral comparison then force the stated cusp label.

If the centre $x$ is ordinary, the two curves have potentially multiplicative reduction by comparison of inertia away from $p$. Pass to one finite extension splitting them both, with Tate parameters $q_a,q_x$. The same saturated-line argument at every $\ell$ puts an integral intertwiner in upper triangular form with diagonal units $u_\ell,v_\ell$. The extension classes are $\kappa_\ell(q_a),\kappa_\ell(q_x)$, whose ratio is $u_\ell/v_\ell$ \cite[Theorem 1 and the discussion of points of finite order]{Tate1995}. The ratio of their positive integer valuations is consequently an $\ell$-adic unit at every $\ell$. It equals one, and equality of all local Kummer classes gives $q_a=q_x$ by local power separation. Tate uniformization now identifies the curves. Its comparison at two differs from the given map by an automorphism of a Tate representation. This is a scalar: in an upper triangular commuting matrix the diagonal entries are equal because their difference kills the nonzero rational extension class, and the remaining off-diagonal entry is fixed in $\Q_2(1)$, hence zero. A unit scalar acts trivially on two-torsion. The elliptic-curve isomorphism therefore fixes the ordered pair and induces the identity on the abscissa line with $0,1,\infty$ fixed. Thus $x=a$. If only one marked toric point occurs, two cusp labels are omitted throughout. Ordinary centres are integral cofinitely by Theorem~\ref{thm-sel-realization}. Apply Proposition~\ref{prop-sel-two-omitted} and uniqueness in Theorem~\ref{thm-sel-realization}.
\end{proof}

For instance $a=-15$ has two primes of potentially multiplicative reduction, $3$ and $5$. They both reduce the parameter to zero and their split toric point is $(1,0)$. At two $v_2(1-a)=4$ gives $v_2(j)=0$. The proposition recognizes this parameter even though the one-bad-prime test does not apply. More generally $a=1-2^m$ with $1\le m\le4$ and $a<0$ has no dyadic pole and every odd multiplicative prime divides $a$, so the same computation applies.

\section{Simultaneous finite contact tests}
\label{sec-legendre-local}

Throughout this section, let $s$ be a Selmer section of $U/\Q$
and fix an ordered integral realization
\[
 \phi_\ell:T_\ell E_a\xrightarrow{\;\sim\;}L_{s,\ell}
 \qquad(\ell\text{ prime}).
\]
The Weil pairings identify both determinant lines with $\Z_\ell(1)$.
We write $\Delta_\ell\in\Z_\ell^\times$ for the multiplier of
$\phi_\ell$, and $\Delta=(\Delta_\ell)_\ell$.
This is one fixed global tuple. Passing from a localized section to
its ordinary or cuspidal representative conjugates by geometric
monodromy, whose determinant is one. Changes between paired Tate
bases also have determinant one. Neither operation changes
$\Delta_\ell$.

Put $A=t_*s$ and $B=(1-t)_*s$ in $\widehat{\Q^\times}$.
\begin{proposition}\label{prop-legendre-four-torsion}
The representation of $G_F$ on $E_t[4]$, for a characteristic-zero field $F$ and $t\in F\setminus\{0,1\}$, in suitable halves of the ordered basis $(0,0),(1,0)$ has matrix
\[
\rho_{t,4}(g)=
\begin{pmatrix}
\chi_4(g)&2\kappa_2(1-t)(g)\\
2\kappa_2(t)(g)&1
\end{pmatrix}\pmod4.
\]
The same identity holds after pulling the universal representation back along a section.
An integral isomorphism respecting the ordered two-torsion therefore preserves the ordered squareclass pair $([t]_2,[1-t]_2)$.
\end{proposition}
\begin{proof}
Choose $a^2=t$, $b^2=1-t$ and $i^2=-1$. The points
\[
R=(a,ia(a-1)),\qquad S=(1+b,b(1+b))
\]
lie on $E_t$, and the chord-and-tangent addition formula gives
$2R=(0,0)$ and $2S=(1,0)$. Hence $R,S$ form a basis of $E_t[4]$.
Changing the sign of $i$ replaces $R$ by $R+(0,0)$.
Changing the sign of $a$ replaces $R$ by $R+(1,0)$.
Changing the sign of $b$ replaces $S$ by $S+(0,0)$.
These identities follow by adding the indicated two-torsion point: for example the slope from $R$ to $(1,0)$ is $ia$, and the sum is $(-a,ia(a+1))$.
The three sign characters are $\kappa_2(-1)$, $\kappa_2(t)$ and $\kappa_2(1-t)$; also $1+2\kappa_2(-1)=\chi_4$.
This proves the matrix formula, first over the function field and then by its finite \'etale descent on $U$ and pullback.

Every matrix in the formula is the identity modulo two. A change of basis preserving the ordered two-torsion is also the identity modulo two, and conjugation by $I+2M$ fixes every $I+2N$ modulo four. The two off-diagonal characters are therefore unchanged.
\end{proof}
Proposition~\ref{prop-legendre-four-torsion} gives the ordered identities
\begin{equation}\label{eq-legendre-local-squareclasses}
 [A]_2=[a]_2,\qquad [B]_2=[1-a]_2.
\end{equation}
They hold after every localization and include the two real signs.
No square-multiplier assumption is part of these conventions.

\begin{corollary}[The ordinary multiplier]\label{prop-legendre-ordinary-multiplier}
At any ordinary potentially multiplicative place the multiplier $\Delta_\ell$ is a square in $\Z_\ell^\times$ for every $\ell$.
\end{corollary}
\begin{proof}
After a common Tate splitting the upper triangular comparison of Proposition~\ref{prop-sel-toric} has equal diagonal entries. The actual uniformizations respect the principal polarizations, and the bases of roots of unity and roots of the Tate parameter are paired bases. Thus the determinant of the comparison is the square of its unit diagonal.
\end{proof}
\subsection{The complete cuspidal Tate class}

\begin{proposition}[Tate parameters at the three cusps]
\label{prop-legendre-cusp-tate}
Write $q(J)\in J\Z[[J]]$ for the formal inverse of
$J=1/j(q)\in q\Z[[q]]$.
Near the zero cusp,
\begin{equation}\label{eq-legendre-formal-nome}
 q(t)=\frac{t^2}{256}F(t),\qquad
 F(T)\in1+T\Z[1/2][[T]],\qquad F(T)=1+T+O(T^2).
\end{equation}
At an odd physical prime this series converges for $v_p(t)>0$.
For every characteristic-zero local field $F_0$, the pullback
along any section of a cusp decomposition group has, after removal
of its splitting character, the following full Tate Kummer class:
\begin{equation}\label{eq-legendre-cusp-tate-table}
\begin{array}{c|c|c|c}
 \text{cusp}&\text{regular coordinate and value}
     &\text{Tate class}&\text{splitting character}\\ \hline
 0&B=1&A^2/256&\chi_{-1}\\
 1&A=1&B^2/256&1\\
 \infty&B/A=-1&A^{-2}/256&\chi_{-A}.
\end{array}
\end{equation}
Here $\chi_{-A}$ is the quadratic character determined by the
squareclass of $-A$ in $F_0^\times/F_0^{\times2}$.
In particular, the constants in this table also apply at the
physical prime two and for arbitrary completed tangent classes.
\end{proposition}
\begin{proof}
The integral Tate expansion $j(q)=q^{-1}+744+\cdots$ and its
inverse are part of Tate's uniformization
\cite[author p.~17]{Tate1995}.
Formal inversion of a power series with linear coefficient one
takes place over $\Z$. Substituting
\[
 J(t)=\frac{t^2(1-t)^2}{256(1-t+t^2)^3}
     =\frac{t^2}{256}(1+t+O(t^2))
\]
into that inverse proves \eqref{eq-legendre-formal-nome}.
The substitution and inversion have coefficients in $\Z[1/2]$,
so the asserted odd-prime convergence follows. More generally,
the inverse in $J$ converges whenever $v_p(J)>0$.

On the formal punctured disc over $F_0$, every positive-integer
root of $F(T)$ with constant coefficient one lies in $F_0[[T]]$.
Indeed, its coefficients are found recursively, with division
only by that positive integer, which is invertible in $F_0$.
Consequently the Kummer class of $F(T)$ vanishes in every finite
Kummer quotient of $F_0((T))$.
It vanishes after pullback by every cusp splitting, including a
splitting whose tangent class is only completed.
The full Tate class is therefore $A^2/256$ at zero.
The same reasoning with $T=1-t$ gives $B^2/256$ at one.

At zero the special cubic is $y^2=x^2(x-1)$, whose two tangents
at the node have slopes $\pm\sqrt{-1}$.
Thus its splitting character is $\chi_{-1}$.
At one the tangent slopes at $(1,0)$ are $\pm1$, giving the
trivial character.
At infinity put $T=1/t$. The actual curve map
\[
 (X,Y)\longmapsto(tX,t\sqrt t\,Y)
\]
identifies $E_T$ with $E_t$ after the indicated quadratic twist.
The character $\chi_{-1}$ at $T=0$ becomes $\chi_{-t}$, whose
pullback is $\chi_{-A}$.
The tangent coordinate is $A^{-1}$, giving the last Tate class.

Finally, the regular coordinates are the restrictions of
$1-t,t$, and $(1-t)/t$, respectively.
Their values at the corresponding cusps are $1,1,-1$.
This proves the whole table in the full Kummer completion.
The formal-parameter valuation here has residue characteristic
zero even when $F_0/\Q_2$; no integrality assertion about $F(T)$
over $\Z_2$ was used.
\end{proof}

\begin{lemma}[The toric point and the contact label]
\label{lem-legendre-toric-label}
Let $E_t/\Q_p$ be potentially multiplicative, with its ordered
two-torsion points
\[
 P=(0,0),\qquad Q=(1,0),\qquad R=P+Q=(t,0).
\]
The nonzero point in the reduction modulo two of its saturated
toric $T_2$ line is $Q,P,R$ at contact zero, one, infinity,
respectively. The same table holds for the formal cuspidal
local systems and all their pullbacks by cusp sections.
Hence an ordered integral comparison with $T_2E_a$ identifies
the contact label, including at the physical prime two.
\end{lemma}
\begin{proof}
We first describe a uniform Tate-coordinate test.
After a finite extension write the Tate parameter as $q=r^2$,
with $v(r)>0$. The three nonzero points of order two are
represented by $-1,r,-r$ in the multiplicative uniformization.
The point $-1$ is the toric $\mu_2$-point.
Put $f(w)=w/(1-w)^2$.
Tate's coordinate formula
\cite[equations~(1)--(4) and Theorem~1]{Tate1995} gives
\[
 X(w)=\sum_{n\in\Z}f(q^nw)
             -2\sum_{n\ge1}\frac{q^n}{(1-q^n)^2}.
\]
The identity $f(w)=f(w^{-1})$ pairs the positive and negative
indices. If $d=v(2)$ and $k=v(r)>0$, it gives
\[
 \begin{aligned}
 X(-1)&=-\tfrac14+\text{terms of positive valuation},\\
 v(X(r)),\ v(X(-r))&>0,\\
 X(r)-X(-r)
  &=4\sum_{j\ge0}
       \frac{r^{2j+1}(1+r^{4j+2})}{(1-r^{4j+2})^2}.
 \end{aligned}
\]
Every factor $1\pm r^n$ in the last sum is a unit.
Its first term has valuation $2d+k$, strictly less than
the valuations of all later terms.
Thus
\begin{equation}\label{eq-legendre-toric-distance}
 v(X(r)-X(-r))=2d+k,\qquad
 v(X(\pm r)-X(-1))=-2d.
\end{equation}
The pair represented by $r,-r$ is the unique closest pair.
An elliptic-curve isomorphism multiplies all differences of
$x$-coordinates by the same nonzero square, so it preserves this
pair. In a Legendre equation the closest pair is $0,t$ at
zero, $1,t$ at one, and $0,1$ at infinity.
The noncolliding root is respectively $1,0,t$.
This already proves the asserted table in any residue
characteristic.

Here is also an integral-model verification at the physical
prime two, retaining the valuations responsible for the
distinction. Normalize the contact to $z$ with
$v_2(z)=h\ge5$, and use the twist
\[
 F_z:\ y^2=x(x+1)(x+z).
\]
The substitution $x=4X$, $y=8Y+4X$ gives
\begin{equation}\label{eq-legendre-dyadic-split-model}
 Y^2+XY=X^3+\frac z4X^2+\frac z{16}X,
 \qquad
 c_4=z^2-z+1,\quad
 \Delta_{\mathrm{ell}}=\frac{z^2(1-z)^2}{256}.
\end{equation}
The notation $\Delta_{\mathrm{ell}}$ here denotes the elliptic
discriminant, not a comparison multiplier.
Its $c_4$ is a unit and $v_2(\Delta_{\mathrm{ell}})=2h-8>0$,
so this is a minimal multiplicative model.
Indeed an integral model with smaller discriminant would reduce
the valuation of $c_4$ by a positive multiple of four, which
would make it negative.
Its special fibre is $Y^2+XY=X^3$.
The unique singular point is $(0,0)$, and its tangent cone
$Y(Y+X)$ splits into two distinct lines.
The three nonzero two-torsion points have the following
coordinates and reductions:
\[
\begin{array}{c|c|c}
 x\text{-coordinate on }F_z&(X,Y)&\text{reduction}\\ \hline
 0&(0,0)&\text{node}\\
 -z&(-z/4,z/8)&\text{node}\\
 -1&(-1/4,1/8)&[0:1:0].
\end{array}
\]
The second row has valuations $h-2\ge3,h-3\ge2$.
For the last row the projective coordinates are $[-2:1:8]$;
its reduction is the smooth point at infinity.

This smooth nonzero two-torsion point is precisely the toric
point. In the standard Tate equation the companion series is
\[
 Y(w)=\sum_{n\in\Z}\frac{(q^nw)^2}{(1-q^nw)^3}
           +\sum_{n\ge1}\frac{q^n}{(1-q^n)^2}.
\]
At $w=-1$ the two coordinate series give
\[
 X(-1)=-\tfrac14+q\,u,\qquad
 Y(-1)=\tfrac18+q\,v,\qquad u,v\in\Z_2,
\]
so $-1$ reduces to the smooth point at infinity.
At $\pm\sqrt q$, every term of both coordinate series has
positive valuation after negative indices are rewritten using
inverses, so these points reduce to the node.
An origin-preserving isomorphism between minimal multiplicative
models preserves the subgroup of points with nonsingular
reduction. Therefore on \eqref{eq-legendre-dyadic-split-model}
the toric point is the root $-1$.
In residue characteristic two its reduction is the identity
of the reduced torus; this does not make the original
two-torsion point trivial.

The charts preserve the original ordering explicitly.
At contact zero take $z=t$ and
$x_{\rm old}=-x_F$, $y_{\rm old}=\lambda^3y_F$ with
$\lambda^2=-1$; the roots for $P,Q,R$ become $0,-1,-z$.
At contact one take $z=1-t$ and
$x_F=x_{\rm old}-1$, $y_F=y_{\rm old}$; they become $-1,0,-z$.
At infinity take $z=1/t$ and
$x_{\rm old}=-t x_F$, $y_{\rm old}=\lambda^3y_F$ with
$\lambda^2=-t$; they become $0,-z,-1$.
The two choices of each square root differ by negation, which
acts trivially on two-torsion.
The root $-1$ thus gives exactly $Q,P,R$.

For the formal cusp over $\Q_p$, work instead over
$\Q_p((z))$ with the $z$-adic valuation.
The same equation has discriminant order two and unit $c_4$.
The roots $0,-z$ reduce to its node, whereas
$(-1/4,1/8)$ is nonsingular.
Alternatively \eqref{eq-legendre-toric-distance} applies with
$v_z(2)=0$.
The same charts therefore give the same three primitive
two-torsion lines on the formal local system.
Pullback by a cusp section preserves the primitive submodule
and its reduction modulo two.
A quadratic splitting character is a sign and is trivial
modulo two, so it does not change the identified point.

Finally, after a common finite splitting extension an
intertwiner preserves the rational cyclotomic line by the
argument in Proposition~\ref{prop-legendre-ordinary-multiplier}.
Its integral intersection is saturated, so the integral
intertwiner preserves the primitive submodule and its nonzero
reduction modulo two.
An ordered comparison fixes $P,Q$, and hence $R$.
The three possible toric points are distinct; the labels must agree.
\end{proof}

\subsection{One multiplier and the support of the completed coordinates}

\begin{lemma}[The common square coset]
\label{lem-legendre-common-coset}
Let $s$ be a Selmer section with the fixed ordered integral
realization and multiplier described at the start of this section.
At every potentially multiplicative physical prime $q$ of $E_a$,
let $q_a^{(q)}\in\Q_q^\times$ be its small Tate parameter.
There is a unit $u_q=(u_{q,\ell})_\ell\in\widehat\Z^\times$ such that,
for each coefficient $\ell$, the source Tate extension class is
$u_{q,\ell}\kappa_\ell(q_a^{(q)})$.
These units satisfy
\begin{equation}\label{eq-legendre-common-coset}
 u_{q,\ell}\in\Delta_\ell(\Z_\ell^\times)^2
       \quad\text{for every }q,\ell.
\end{equation}
At an ordinary such localization, $u_q=1$ in the full
$\widehat\Z^\times$. Thus one ordinary potentially multiplicative
place makes the common coset square at every coefficient.
\end{lemma}
\begin{proof}
An ordinary or cuspidal potentially multiplicative representation
has semisimple characters $\varepsilon\chi_\ell,\varepsilon$,
where $\varepsilon$ is its quadratic splitting character.
The two compared splitting characters agree.
For example, at a coefficient different from $q$ their equality
follows from the equality of these unordered pairs: the alternative
interchanges the two characters and would force $\chi_\ell^2=1$,
which is false on $G_{\Q_q}$.
Remove this common quadratic character.
Tate uniformization and
Proposition~\ref{prop-legendre-cusp-tate} identify the resulting
integral extension classes over $\Q_q$ itself.

By saturation of the cyclotomic line, the fixed intertwiner in
paired Tate bases is
\[
 F_{q,\ell}=
 \begin{pmatrix}r_{q,\ell}&z_{q,\ell}\\0&t_{q,\ell}\end{pmatrix},
 \qquad
 r_{q,\ell},t_{q,\ell}\in\Z_\ell^\times,\qquad
 r_{q,\ell}t_{q,\ell}=\Delta_\ell.
\]
If $c_a,c_s$ denote the realized-curve and section cocycles,
the equation $F_{q,\ell}\rho_a=\rho_sF_{q,\ell}$ gives in cohomology
$r_{q,\ell}c_a=t_{q,\ell}c_s$.
Consequently
\begin{equation}\label{eq-legendre-contact-ratio}
 c_s=u_{q,\ell}c_a,\qquad
 u_{q,\ell}=\frac{r_{q,\ell}}{t_{q,\ell}}
           =\frac{r_{q,\ell}^{\,2}}{\Delta_\ell}.
\end{equation}
The cosets of $\Delta_\ell^{-1}$ and $\Delta_\ell$ modulo
unit squares are equal. This proves
\eqref{eq-legendre-common-coset}, with the same
$\Delta_\ell$ at every physical place.
The calculation includes $q=2$ and $\ell=q$.
For an ordinary point, the positive-integer valuation argument
in Proposition~\ref{prop-legendre-ordinary-multiplier} gives
$u_{q,\ell}=1$ for all $\ell$.
\end{proof}

\begin{proposition}[Ordinary support and contact valuations]
\label{prop-legendre-ordinary-support}
Let $s$ be a Selmer section with the ordered integral realization
$E_a$, and put
\[
 m_q=v_q(a),\qquad n_q=v_q(1-a),\qquad
 h=\max\{|m_2|,|n_2|\}.
\]
Let $P$ be the odd primes with $(m_q,n_q)\ne(0,0)$ and put
$T=P$ if $h\le4$, and $T=P\cup\{2\}$ if $h\ge5$.
Then the following assertions hold.
Every odd $q\notin P$ is an ordinary integral
localization. Every cuspidal finite localization lies in $T$,
and its label agrees with the contact label of $a$.
At an ordinary $q\in T$ the exact parameter is $a$.
In particular the completed coordinates have finite prime support.
For $q\in P$ their valuations are
\begin{equation}\label{eq-legendre-odd-contact-packet}
 v_q(A)=m_qu_q,\qquad v_q(B)=n_qu_q,
\end{equation}
with the units of Lemma~\ref{lem-legendre-common-coset}.
At two with $h\le4$, the localization is ordinary and its
valuation pair is one of
$(k,0),(0,k),(-k,-k)$, $1\le k\le4$.
\end{proposition}
\begin{proof}
The invariant formula is
\begin{equation}\label{eq-legendre-contact-j}
 j(E_t)=\frac{256(t^2-t+1)^3}{t^2(1-t)^2}.
\end{equation}
We use the elliptic criterion that potentially good reduction
is equivalent to integral $j$
\cite[\S2, opening paragraph, p.~496]{SerreTate1968}.
At an odd prime, it has negative valuation precisely when
$(v_q(t),v_q(1-t))$ has one of the contact forms
$(e,0),(0,e),(-e,-e)$ with $e>0$.
For $q\notin P$, $E_a$ has good reduction.
The potentially good reduction argument in Theorem~\ref{thm-sel-realization} excludes a cusp there.
If its ordinary parameter were nonintegral on $U$, the same
formula would make its elliptic curve potentially multiplicative,
contrary to the isomorphic prime-to-$q$ representations.
Thus both ordinary coordinates are units.

At two the ultrametric inequality and the impossibility of two
odd units summing to one give exactly the three forms
$(k,0),(0,k),(-k,-k)$, $k>0$.
Formula \eqref{eq-legendre-contact-j} gives
\[
 v_2(j(E_t))=8-2k.
\]
Consequently potential good reduction is equivalent to $k\le4$.
The potentially good reduction argument in Theorem~\ref{thm-sel-realization} excludes cusps there
when $h\le4$, and equality of the representations makes the
ordinary curve potentially good.
These observations identify $T$ as precisely the possible
finite cusp support.
Lemma~\ref{lem-legendre-toric-label} proves the label assertion
at every $q\in T$, and
Proposition~\ref{prop-sel-toric} proves the
ordinary assertion.

At an odd contact put $e_q=\max(|m_q|,|n_q|)$. The realized Tate valuation is $2e_q$.
The full cuspidal class from
Proposition~\ref{prop-legendre-cusp-tate}, together with
\eqref{eq-legendre-contact-ratio}, gives
$(v_q(A),v_q(B))=(m_qu_q,n_qu_q)$.
For an ordinary contact this is the same identity with $u_q=1$.
All other odd valuations vanish, proving finite support for the odd contact pairs.

\end{proof}
\subsection{All dyadic contact ranges}

\begin{proposition}[Dyadic contact and multiplier restrictions]
\label{prop-legendre-dyadic-range}
Let $s$ be a Selmer section with ordered integral realization $E_a$, and let
$h=\max\{|v_2(a)|,|v_2(1-a)|\}>0$.
\begin{enumerate}[label=(\roman*)]
\item If $h\le4$, the dyadic localization is ordinary and has
contact height $h$.
For $h=1,3,4$ its valuation pair is exactly
$(v_2(a),v_2(1-a))$.
For $h=2$ the three possible pairs are
$(2,0),(0,2),(-2,-2)$.
The inertia groups at heights $1,2,3$ are respectively
$Q_8,\operatorname{SL}_2(\F_3),\operatorname{SL}_2(\F_3)$.
At height four inertia is scalar of order at most two.
\item If $h\in\{1,2,3\}$, then
$\Delta_\ell\in(\Z_\ell^\times)^2$ for every odd $\ell$.
If $h=4$, then $\Delta_7\in(\Z_7^\times)^2$.
These assertions impose no condition on $\Delta_2$.
\item If $h\ge5$, the realized curve is potentially multiplicative
at two with Tate valuation $2(h-4)$.
Its local contact label is fixed.
With $u_2$ as in Lemma~\ref{lem-legendre-common-coset},
the section's dyadic valuation pair is
\begin{equation}\label{eq-legendre-dyadic-affine}
 (v_2(A),v_2(B))=
 \begin{cases}
 (4+(h-4)u_2,0),&c_2=0,\\
 (0,4+(h-4)u_2),&c_2=1,\\
 (-4-(h-4)u_2,-4-(h-4)u_2),&c_2=\infty.
 \end{cases}
\end{equation}
If this localization is ordinary, $u_2=1$ and every component
of the global multiplier is square.
\end{enumerate}
\end{proposition}
\begin{proof}
Potential good reduction and ordinarity for $h\le4$ were proved
in Proposition~\ref{prop-legendre-ordinary-support}.
We give the inertia calculation, including its wild dyadic part,
before applying the symplectic criteria.

\emph{Minimal models and projective inertia.}
The actual curve maps
\begin{equation}\label{eq-legendre-normalizing-maps}
 E_t\longrightarrow E_{1-t}^{(-1)},\quad (x,y)\longmapsto(x-1,y),
 \qquad
 E_t=E_{1/t}^{(t)}
\end{equation}
use the convention
$E_z^{(d)}:y^2=x(x-d)(x-dz)$.
The latter equality interchanges the last two roots.
These maps normalize a contact to $z=2^k v$,
$v\in\Z_2^\times$, by an isomorphism and a quadratic twist.
Quadratic twisting leaves the projective inertia action unchanged.

For reference, the minimal invariant valuations at the small
contacts are
\begin{equation}\label{eq-legendre-dyadic-invariants}
\begin{array}{c|c|c}
 k&\text{label}&(v_2(c_4),v_2(c_6),v_2(\Delta_{\mathrm{ell}}))\\ \hline
 1&0,1&(4,\ge7,6)\\
 1&\infty&(6,\ge10,12)\\
 2&0,1,\infty&(4,6,8)\\
 3&0,1&(4,6,10)\\
 3&\infty&(6,9,16).
\end{array}
\end{equation}
For the zero label these follow from
\[
 c_4=16(t^2-t+1),\quad
 c_6=32(t+1)(2t-1)(t-2),\quad
 \Delta_{\mathrm{ell}}=16t^2(1-t)^2.
\]
Translation at label one changes only the sign of $c_6$.
At infinity, for $t=v/2$, $v/4$, $v/8$, respectively,
the changes $(X,Y)=(4x,8y),(4x,8y),(16x,64y)$ give
\[
 \begin{array}{c|c}
 t&\text{integral equation}\\ \hline
 v/2&Y^2=X(X-4)(X-2v)\\
 v/4&Y^2=X(X-4)(X-v)\\
 v/8&Y^2=X(X-16)(X-2v).
 \end{array}
\]
Direct substitution gives the infinity rows in
\eqref{eq-legendre-dyadic-invariants}.
Rows with discriminant valuation less than twelve are minimal.
For the remaining rows, a nonminimal change would reduce
$v_2(c_4)=6$ to two or to a negative value.
An integral Weierstrass equation cannot have $v_2(c_4)=2$:
if $a_1$ is odd, $c_4$ is odd; if $a_1$ is even, then
$4\mid b_2$, $2\mid b_4$, and
$c_4=b_2^2-24b_4$ is divisible by sixteen.
Thus those rows are minimal as well.

For a potentially good curve, inertia on $T_3$ is finite
\cite[Theorem~2(i), p.~496]{SerreTate1968}, and its fixed
field over $\Q_2^{\rm un}$ is the inertial
good-reduction field; see
\cite[\S3.3, author pp.~10--11]{FreitasKraus2022}.
Its reduction on $E[3]$ is faithful.
Indeed the kernel $1+3M_2(\Z_3)$ is torsion-free:
if $M=1+3^rN$, with $r\ge1$ and a unit entry in $N$,
the binomial formula gives
$v_3(M^m-I)=r+v_3(m)$, where matrix valuation is the
minimum entry valuation.
The Weil pairing makes its determinant one, because all
$3$-power roots of unity are unramified at two.
Thus its inertia group $\Phi$ embeds in
$\operatorname{SL}_2(\F_3)$.

For the normalized $E_z$, the three-division polynomial is
\[
 f_z(X)=3X^4-4(1+z)X^3+6zX^2-z^2.
\]
Its four roots are the $x$-coordinates of the four pairs of
nonzero three-torsion points modulo sign.
The projective image of $\Phi$ lies in
$\operatorname{PSL}_2(\F_3)=A_4$.
For roots $r_1,\ldots,r_4$, the three pair-partition quantities
$r_1r_2+r_3r_4$, $r_1r_3+r_2r_4$, $r_1r_4+r_2r_3$
have cubic resolvent
\begin{equation}\label{eq-legendre-dyadic-resolvent}
 (Z-2z/3)^3+\frac{16z^2(1-z)^2}{27}.
\end{equation}
This follows by multiplying the three linear factors and using
the coefficients of $f_z/3$.
All ensuing Newton polygons are taken over $\Q_2^{\rm un}$.

For $k=2$, put $z=4v$, $X=2(1+W)$.
Then
\[
 \frac{f_z(2(1+W))}{16}
 =3W^4+(10-8v)W^3+(12-18v)W^2
       +(6-12v)W+(1-2v-v^2).
\]
This is Eisenstein at two: the constant has valuation one,
all other nonleading coefficients are even, and the leading
coefficient is a unit.
The projective inertia therefore has an orbit of degree four.
The constant in \eqref{eq-legendre-dyadic-resolvent} has valuation
eight, so its cubic splitting field has ramification degree three.
The projective image has order divisible by both four and three,
and hence is $A_4$.

For $k=3$, the Newton polygon of $f_{8v}$ is the single segment
from $(0,6)$ to $(4,0)$; the intermediate coefficient points lie
strictly above it. Every root has valuation $3/2$.
The projective image consequently has even order.
The resolvent constant has valuation ten, so the image also has
a quotient of order three.
There is no subgroup of order six in $A_4$, and its image must
again be $A_4$.
A subgroup of $\operatorname{SL}_2(\F_3)$ mapping onto $A_4$
has order twenty-four: a subgroup of order twelve would have
index two, but the two matrices
\[
 \begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\1&1\end{pmatrix}
\]
generate $\operatorname{SL}_2(\F_3)$ and both have order three,
so no quotient of order two exists.
This proves $\Phi=\operatorname{SL}_2(\F_3)$ at heights two
and three, at every contact label.

For $k=1$, the resolvent constant has valuation six and its
unit factor has a cube root in $\Q_2$, since cubing is an
automorphism of $\Z_2^\times$.
The resolvent therefore splits over $\Q_2^{\rm un}$, which
contains $\mu_3$.
The projective image lies in $V_4$, whose inverse image in
$\operatorname{SL}_2(\F_3)$ is $Q_8$.
We show that the projective image is all of $V_4$.
The Newton polygon of $f_{2v}$ gives root valuation $1/2$.
Adjoin $\pi=\sqrt2$, put $X=\pi Z$, and divide by four.
The polynomial becomes
\[
 3Z^4-2\pi(1+2v)Z^3+6vZ^2-v^2.
\]
After $Z=1+W$, its nonleading coefficients are
\[
 \begin{aligned}
 [W^3]&=12-2\pi(1+2v),\\
 [W^2]&=18+6v-6\pi(1+2v),\\
 [W]&=12+12v-6\pi(1+2v),\\
 [1]&=3+6v-v^2-2\pi(1+2v).
 \end{aligned}
\]
In the normalization $v_\pi(\pi)=1$, each has valuation exactly
three: the integer part has valuation at least four and the
displayed $\pi$-term has valuation three.
Every root $W$ consequently has valuation $3/4$.
If the projective image had order at most two, every
$x$-coordinate field over $\Q_2^{\rm un}$ would have degree at
most two, also after adjoining $\pi$.
The valuation $3/4$ requires ramification degree divisible by
four over that field, a contradiction.
Thus the projective image is $V_4$ and $\Phi=Q_8$.
This argument concerns the $x$-coordinate field, not the larger
field generated by all coordinates of three-torsion.

For $k=4$ the model
\begin{equation}\label{eq-legendre-contact-four-model}
 G_v:\quad Y^2+XY=X^3+4vX^2+vX
\end{equation}
is $E_{16v}^{(-1)}$ under $x=4X$, $y=8Y+4X$.
Its discriminant $v^2(1-16v)^2$ is a unit.
It has good reduction, so each height-four Legendre curve is a
quadratic twist of good reduction and has scalar inertia of
order at most two.

\emph{The actual height and label.}
The ordinary dyadic point of $s$ has potentially good reduction.
Its two valuation parities are fixed by
\eqref{eq-legendre-local-squareclasses}.
If the realized height is odd, those parities fix the contact
label and leave only heights one or three.
The distinct inertia orders eight and twenty-four distinguish
them. If the height is even, the only possibilities are two
and four, distinguished by inertia orders twenty-four and at
most two.
Thus the actual height always equals $h$.

At height four the exact label follows from the actual scalar
characters, together with the ordered squareclasses.
The maps \eqref{eq-legendre-normalizing-maps} and
\eqref{eq-legendre-contact-four-model} give
\begin{equation}\label{eq-legendre-contact-four-characters}
\begin{array}{c|c|c}
 t&([t]_2,[1-t]_2)&T_\ell(E_t)|_{I_2},\quad\ell\ne2\\ \hline
 16v&(v,1)&\chi_{-1}I\\
 1-16v&(1,v)&I\\
 v/16&(v,-v)&\chi_{-v}I.
\end{array}
\end{equation}
Here $1-16v$ is a square and, in the last row,
$1-v/16$ has squareclass $-v$.
The last row is the $(-v/16)$-twist of $G_{1/v}$,
so the indicated character is exact.
The character $\chi_{-1}$ is ramified:
$(1+i)^2=2i$ shows that $1+i$ has valuation $1/2$ in
$\Q_2(i)$.

Two distinct rows cannot have both the same ordered
squareclasses and the same inertia.
For rows zero and one, equality of squareclasses forces both
unit classes to be one, while the characters differ by
$\chi_{-1}$.
For rows zero and infinity it forces the infinity unit class
to be $-1$, so its character is trivial rather than
$\chi_{-1}$.
For rows one and infinity it forces the infinity unit class
to be one, giving the nontrivial character $\chi_{-1}$
against trivial inertia.
This proves the exact pair at height four and completes (i).

\emph{Odd multipliers at heights two and three.}
The fixed integral comparisons identify the inertial fields
of the two actual elliptic curves. At these heights their
inertia group is $\operatorname{SL}_2(\F_3)$.
Their minimal discriminant valuations agree modulo three.
One may read this from
\eqref{eq-legendre-dyadic-invariants}; alternatively the
Legendre discriminant valuation satisfies
\[
 v_2(\Delta_{\mathrm{ell}})\equiv4+2h\pmod3
\]
at every label, and a change to a minimal model subtracts a
multiple of twelve.
\cite[Theorem~4, p.~296]{Freitas2016} proves that, for two
such curves with the same inertial field, odd-torsion
isomorphisms have square Weil multiplier when $(2/\ell)=1$,
and also when $(2/\ell)=-1$ provided these discriminant
valuations agree modulo three.
Its uniqueness assertion excludes the other symplectic type
for the actual intertwiner.
Thus $\Delta_\ell$ is a square modulo $\ell$ and, by Hensel
lifting, in $\Z_\ell^\times$ for every odd $\ell$.

\emph{Odd multipliers at height one.}
The labels already agree.
Apply the same contact normalization to both compared curves.
At label one the common quadratic twist is by $-1$.
At infinity the two twisting parameters have the same
squareclass by \eqref{eq-legendre-local-squareclasses}.
Thus a common twist and actual curve isomorphisms reduce the
comparison to two parameters $z=2v$.
These operations preserve the multiplier.

The integral model of $E_{2v}$ is minimal, with
\[
 (v_2c_4,v_2c_6,v_2\Delta_{\mathrm{ell}})
       =(4,\ge7,6),\qquad c_4/16\equiv-1\pmod4.
\]
Its conductor exponent is five.
Indeed its singular point is already $(0,0)$,
$a_6=0$, and $b_8=-z^2$ has valuation two.
In Tate's algorithm, after $2\mid b_2$ and $4\mid a_6$,
the condition $8\nmid b_8$ gives type III and conductor exponent
$v_2(\Delta_{\mathrm{ell}})-1=5$
\cite[\S7, step~4, p.~48]{Tate1975}.
Both compared curves are therefore exactly in case (a) of
Table~3 in \cite[author pp.~16--17]{FreitasKraus2022},
and both have inertia $Q_8$.
Theorem~8 there gives square multiplier when $(2/\ell)=1$.
Theorem~9 gives it when $(2/\ell)=-1$, because both curves
have conductor $2^5$ and belong to that same case (a).
The uniqueness clauses apply to every actual intertwiner.
Hensel lifting proves the required square-unit assertion.
The theorem and table numbering here and below refers to
the explicitly versioned arXiv v5 of that work.

\emph{The coefficient-seven multiplier at height four.}
The actual label has been fixed.
At labels zero and one, the common twists making the two
curves good are respectively $\chi_{-1}$ and the trivial
character.
At infinity they are $\chi_{-u}$ and $\chi_{-v}$;
the first ordered squareclass makes these equal on all of
$G_{\Q_2}$.
After removing that common character, the curves have models
$G_u,G_v$, or $G_{1/u},G_{1/v}$, and their actual reductions
are the same curve
\[
 \overline G:\quad Y^2+XY=X^3+X\quad\text{over }\F_2.
\]
It has four rational points:
$(0,0),(1,0),(1,1)$ and the point at infinity.
Pairing-preserving specialization identifies both odd Tate
modules with those of $\overline G$.
On $T_7\overline G$, Frobenius $M$ has trace $-1$,
determinant two, and discriminant $-7$.
It is not scalar modulo seven: an expression $M=cI+7B$
would make its discriminant divisible by $49$.
Its reduction is therefore a nontrivial Jordan block with
repeated eigenvalue three.
In a suitable basis, its invertible centralizer is
\[
 \left\{\begin{pmatrix}c&d\\0&c\end{pmatrix}:
                  c\in\F_7^\times,\ d\in\F_7\right\}.
\]
Every such determinant is $c^2$.
The given comparison, transported through the two
specializations, commutes with this same Frobenius.
Its determinant is square modulo seven, and hence square
in $\Z_7^\times$.
This proves only the asserted coefficient-seven condition.

All the representative and curve-map changes just used
preserve the pairings. The tested multipliers are therefore
the fixed global $\Delta_\ell$.
No step supplies a coefficient-two condition at the
potentially good dyadic heights.
The newer criteria of Freitas, Kraus and S\'anchez-Rodr\'iguez
\cite[\S1 and Theorem~1.3]{FreitasKrausSanchez2025} also assume an odd
coefficient prime; their good-reduction criterion therefore does not
supply the missing condition on $\Delta_2$.
This proves (ii).

Finally, if $h\ge5$, formula \eqref{eq-legendre-contact-j}
gives Tate valuation $2h-8$, and
Lemma~\ref{lem-legendre-toric-label} fixes the label.
At a zero cusp the second valuation is zero and the full
Tate class is $A^2/256$. Its valuation comparison is
\[
 2v_2(A)-8=(2h-8)u_2.
\]
Cancellation of two in $\widehat\Z$ gives the first row of
\eqref{eq-legendre-dyadic-affine}.
At one exchange $A$ and $B$.
At infinity $v_2(A)=v_2(B)$ and the class $A^{-2}/256$
gives $-2v_2(A)-8=(2h-8)u_2$.
These are the other rows.
If the localization is ordinary,
Propositions~\ref{prop-legendre-ordinary-multiplier}
and~\ref{prop-sel-toric} give $u_2=1$
and the exact integer pair.
Thus the affine formula covers both possibilities without
turning a completed cusp exponent into an ordinary integer.
\end{proof}

\begin{theorem}[Coupled finite contact tests]\label{thm-legendre-all-contact}
Let $a\in\mathbb Q\setminus\{0,1\}$, and let $s$ be a noncuspidal Selmer section with integral isomorphisms $L_{s,\ell}\simeq T_\ell E_a$ for every prime $\ell$, respecting the ordered two-torsion at two. Put
\[
 m_q=v_q(a),\quad n_q=v_q(1-a),\quad
 h=\max\{|m_2|,|n_2|\}>0.
\]
Let $P$ be the odd primes where $(m_q,n_q)\ne(0,0)$, and put $T=P$ if $h\le4$, and $T=P\cup\{2\}$ if $h\ge5$. For $q\in T$ the contact label $c_q$ is zero if $m_q>0$, one if $n_q>0$, and infinity otherwise.

At $h=1,3,4$ set $(\alpha_2,\beta_2)=(m_2,n_2)$. At $h=2$ retain three separate branches
\[
 (\alpha_2,\beta_2)=(2,0),\quad(0,2),\quad(-2,-2).
\]
At $h\ge5$ introduce a variable $u_2$ and use the affine pair
\[
 (\alpha_2,\beta_2)=
 \begin{cases}
 (4+(h-4)u_2,0),&c_2=0,\\
 (0,4+(h-4)u_2),&c_2=1,\\
 (-4-(h-4)u_2,-4-(h-4)u_2),&c_2=\infty.
 \end{cases}
\]
Work within one branch and let $O\subseteq T$ be primes already proved ordinary in that branch. To test a remaining physical prime $p\in T\setminus O$, choose a finite precision $M\ge1$. Use the same variables $u_q$ throughout the following equations, with $u_q=1$ for $q\in O$. Require all other $u_q$ to lie in one common unit-square coset
\[
 u_q\in\delta_p\bigl((\mathbb Z/p^M)^\times\bigr)^2,
 \qquad\delta_p\in(\mathbb Z/p^M)^\times.
\]
Require this coset to be square if $O\ne\varnothing$, if $p$ is odd and $h\in\{1,2,3\}$, or if $h=4$ and $p=7$.

Set $\log_p(p)=0$ and form
\[
 \begin{aligned}
 \mathcal A_p&=\alpha_2\log_p2+\sum_{q\in P}m_qu_q\log_pq,\\
 \mathcal B_p&=\beta_2\log_p2+\sum_{q\in P}n_qu_q\log_pq.
 \end{aligned}
\]
Let $q_p$ be the unique small Tate parameter satisfying $j(q_p)=j(E_a)$, and put
\[
 N_p=-v_p(j(E_a))>0,\qquad D_p=\log_p(q_p/p^{N_p}).
\]
Impose simultaneously the two congruences in the row of the realized label, modulo $p^M$:
\[
\begin{array}{c|c|c}
c_p&\text{regular coordinate}&\text{full Tate unit}\\\hline
0&\mathcal B_p=0&2\mathcal A_p-8\log_p2=u_pD_p\\
1&\mathcal A_p=0&2\mathcal B_p-8\log_p2=u_pD_p\\
\infty&\mathcal B_p-\mathcal A_p=0&-2\mathcal A_p-8\log_p2=u_pD_p.
\end{array}
\]
If this finite common-coset system has no solution, then $p$ is ordinary in that branch and may be added to $O$. If every branch reaches at most one remaining contact label after finitely many such exclusions, then $s=s_a$.

The finite tests may also include good primes. Choose finitely many odd primes $r\notin P$ and an integer $L$ divisible by $p^M$ and all $r-1$. Use one tuple $u_q\in(\mathbb Z/L)^\times$, with the same ordinary constraints and the preceding square-coset restrictions at every prime-power factor of $L$. Project this tuple to $p^M$ for the cusp equations. With $\epsilon_A=\operatorname{sgn}(a)$ and $\epsilon_B=\operatorname{sgn}(1-a)$, also require
\[
 \epsilon_A2^{\alpha_2}\prod_{q\in P}q^{m_qu_q}
 +\epsilon_B2^{\beta_2}\prod_{q\in P}q^{n_qu_q}=1
       \quad\hbox{in }\mathbb F_r
\]
for each chosen $r$, evaluating exponents modulo $r-1$ from that same tuple. Insolubility of this enlarged finite system also makes $p$ ordinary. For each such prime one may also impose the Frobenius condition
\[
 \#E_{A_r}(\mathbb F_r)=\#E_a(\mathbb F_r),
\]
where $A_r$ is the first monomial of that same packet. Insolubility after adding these conditions likewise makes $p$ ordinary. Good primes introduce residue and Frobenius equations; they do not themselves force the comparison multiplier to be square.

All coefficients have certified finite computations, including at two. For fixed branch, $p$ and $O$, the exact local common-coset system is insoluble if and only if some finite precision is insoluble. A solution of these necessary equations is not asserted to give a cusp or a section. Termination for every rational parameter, and recognition for every finite denominator set, remain open.
\end{theorem}

\subsection{Proof of the coupled finite contact criterion}

\begin{proof}[Proof of Theorem~\ref{thm-legendre-all-contact}]
We retain the theorem's notation $P,T,m_q,n_q,h$ and fix one
of its dyadic branches.

\emph{The global packet and the common multiplier.}
Proposition~\ref{prop-legendre-ordinary-support} confines all
finite cusp places to $T$ and fixes their contact labels.
At each $q\in T$ use the unit $u_q$ of
Lemma~\ref{lem-legendre-common-coset}.
These units belong to one common square coset at every
coefficient, because the fixed $\Delta_\ell$ is the same
at every physical prime.
At an ordinary $q$, $u_q=1$ in the entire
$\widehat\Z^\times$, not only in one coefficient.
In particular an ordinary contact forces a square coset
at every coefficient.

At two, Proposition~\ref{prop-legendre-dyadic-range} gives
exactly the three types of branches in the theorem:
the exact pair at $h=1,3,4$; the three possible pairs at
$h=2$; and the affine pair \eqref{eq-legendre-dyadic-affine}
at $h\ge5$.
It also supplies all the additional square restrictions:
every odd coefficient for $h=1,2,3$, and coefficient seven
for $h=4$.
No other coefficient restriction is inserted.

By \eqref{eq-legendre-odd-contact-packet}, the completed
coordinates in the actual branch are therefore
\begin{equation}\label{eq-legendre-all-contact-packet}
 \begin{aligned}
 A&=\epsilon_A\,2^{\alpha_2}
                    \prod_{q\in P}q^{m_qu_q},\\
 B&=\epsilon_B\,2^{\beta_2}
                    \prod_{q\in P}q^{n_qu_q},
 \end{aligned}
 \qquad
 \epsilon_A=\operatorname{sgn}(a),\quad
 \epsilon_B=\operatorname{sgn}(1-a).
\end{equation}
All products are finite, and
Proposition~\ref{prop-sel-fixed} justifies these equalities
in the full multiplicative power completion.
The valuations have not been regarded as a product-topology
completion of an unrestricted infinite product.

\emph{The two equations at a hypothetical cusp.}
Let $p\in T\setminus O$ and suppose the actual localization
there is cuspidal.
Applying the branch of $\log_p$ with $\log_p(p)=0$ to
\eqref{eq-legendre-all-contact-packet} gives exactly
$\mathcal A_p,\mathcal B_p$ in the theorem.
A completed exponent acts through its coefficient-$p$
component, and both signs have logarithm zero, also at two.
The regular-coordinate row of
Proposition~\ref{prop-legendre-cusp-tate} gives, respectively,
\[
 \mathcal B_p=0,\qquad
 \mathcal A_p=0,\qquad
 \mathcal B_p-\mathcal A_p=0.
\]
The full Tate class in that same row is
$A^2/256$, $B^2/256$, or $A^{-2}/256$.

Let $q_p$ be the small Tate parameter of $E_a/\Q_p$.
Its Kummer valuation is
$N_p=-v_p(j(E_a))>0$.
The full integral extension comparison
\eqref{eq-legendre-contact-ratio} identifies the cusp class
with $u_{p,p}\kappa_p(q_p)$.
At odd $p$, its valuation gives the same $u_p$ already used
in \eqref{eq-legendre-all-contact-packet}.
At $p=2$, precisely this agreement is the calculation
$2\alpha_2-8=2(h-4)u_2$ or its other-label analogue.
Consequently the logarithmic equations are
\[
 \begin{array}{c|c}
 0&2\mathcal A_p-8\log_p2=u_{p,p}D_p\\
 1&2\mathcal B_p-8\log_p2=u_{p,p}D_p\\
 \infty&-2\mathcal A_p-8\log_p2=u_{p,p}D_p,
 \end{array}
\]
where $D_p=\log_p(q_p/p^{N_p})=\log_p(q_p)$.
Both equations use the same tuple and the same multiplier
coset. In particular the factor $256$ contributes its full
constant $8\log_p2$.

One can alternatively make the Tate comparison after a common
finite splitting extension. The resulting rational Kummer
identity descends to $\Q_p$: restriction followed by
corestriction is multiplication by the nonzero extension
degree and is therefore injective on rational cohomology.
Thus neither the logarithmic equations nor their constants
depend on a choice of splitting extension.

Reducing the actual units and equations modulo $p^M$ produces
a solution of the displayed finite common-coset system.
Its insolubility therefore excludes a cusp at $p$.
The Selmer condition makes that localization ordinary, and
the ordinary equality proposition fixes its full $u_p$ to
one. This justifies each enlargement of $O$ and the square
coset imposed at all subsequent stages.

\emph{Good-prime residue and Frobenius conditions.}
For the optional conditions, reduce the same actual tuple
of profinite units modulo $L$.
The constraints $u_q=1$ at known ordinary contacts and the
common-coset restrictions at each prime-power factor hold
for that tuple.
At an odd $r\notin P$, the localization is ordinary and both
of its coordinates are units.
Reduction of Kummer unit classes to $\F_r^\times$ evaluates
a completed exponent through its residue modulo $r-1$.
Since $r-1\mid L$, the two reductions are exactly
\[
 A_r=\epsilon_A2^{\alpha_2}
                 \prod_{q\in P}q^{m_qu_q},\qquad
 B_r=\epsilon_B2^{\beta_2}
                 \prod_{q\in P}q^{n_qu_q},
\]
evaluated from that single tuple, and $A_r+B_r=1$.
Both are nonzero, so $A_r\in\F_r\setminus\{0,1\}$.
Negative exponents use the inverses of the displayed
nonzero residues.
This proves the necessity of every optional residue
equation, with no new square-multiplier assertion.

The actual local parameter $x_r$ reduces to $A_r$.
The fibres $E_{x_r}$ and $E_a$ both have good reduction.
At any coefficient $\ell\ne r$, their integral comparison
and smooth proper specialization identify their Frobenius
actions, as in the integral case of
\cite[\S4.3, arXiv-v3 pp.~7--8]{stix}.
Their traces, and therefore their finite-field point
counts, agree.
Indeed finite-field Frobenius $F_r$ satisfies
\[
 \#E(\F_r)=\deg(1-F_r)
   =\det(1-F_r\mid T_\ell E)
   =r+1-\operatorname{tr}(F_r).
\]
The first equality holds because $1-F_r$ is separable with
kernel $E(\F_r)$, and the determinant-degree identity follows
from the Weil pairing.
These are the actual Legendre fibres in the original
coordinate, so no unmarked $j$-invariant or quadratic twist
has been substituted. The additional Frobenius condition
is therefore necessary for the same packet.
Any finite insolubility with these extra conditions still
excludes the proposed cusp.

\emph{Certified computation of the coefficients.}
The rational number $J=1/j(E_a)$ has valuation $N_p>0$.
The integral inverse series $q(J)\in J\Z[[J]]$ computes
$q_p$ to arbitrary certified precision.
Its truncation after degree $K$ has error of valuation at
least $(K+1)N_p$; after division by $p^{N_p}$ the error has
valuation at least $KN_p$.
All required coefficients of this inverse are determined
by finite integer power-series arithmetic.
For odd $p$ and a unit $v$, compute
\[
 \log_p(v)=\frac{1}{p-1}\log(v^{p-1}),
 \qquad v^{p-1}\in1+p\Z_p.
\]
The degree-$k$ logarithm term has valuation at least
$k-v_p(k)$, giving an explicit tail bound.
At two, for every odd unit,
\[
 \log_2(v)=\tfrac12\log(v^2),\qquad v^2-1\in8\Z_2.
\]
The degree-$k$ term before division by two has valuation
at least $3k-v_2(k)$.
Keeping one extra digit before that division and truncating
with this bound certifies any requested precision.
The same procedures compute the logarithms of the rational
primes in the packet; their uniformizer factors have
logarithm zero.
At physical two, $N_2=2(h-4)\ge2$, so the integral inverse
$j$-series applies directly. No assertion that the series
$F(T)$ in \eqref{eq-legendre-formal-nome} is integral at two
is needed.
The residue equations use finite modular exponentiation;
the optional point counts are finite enumerations.
Thus every stated finite test has certified coefficients
and a finite search space.

\emph{Compactness for a fixed local system.}
Fix a branch, $p$ and the set $O$.
Parameterize the exact common-coset condition by
\[
 u_q=\delta z_q^2,\qquad
       \delta,z_q\in\Z_p^\times,
\]
and, when required, restrict $\delta$ to
$(\Z_p^\times)^2$.
This is a compact parameter space, also at two.
The ordinary constraints and the two cusp equations are
continuous; the conditions modulo $p^M$ define nested
closed subsets.
Every finite unit lifts to a $p$-adic unit and every finite
square is the reduction of the square of such a lift.
Hence a finite solution is exactly a point of the
corresponding nonempty congruence subset of this compact
space. If all finite precisions are soluble, their nested
intersection is nonempty and solves the exact equations.
The converse follows by reduction.
This proves the fixed-system equivalence claimed in the
theorem, without a bound for the required precision.

If every dyadic branch terminates with at most one remaining
contact label, then so does the actual branch.
Proposition~\ref{prop-legendre-ordinary-support} gives
cofinitely many ordinary integral localizations and in
particular at least one ordinary localization.
Proposition~\ref{prop-sel-two-omitted} therefore makes $s$ a
rational point section.
Its ordered integral realization identifies the rational
parameter with $a$ by
Theorem~\ref{thm-sel-realization}.
This also covers $T=\varnothing$.
All the finite equations are necessary conditions; a
solution has not been asserted to construct a local cusp
or a global section. The proof supplies no universal
termination assertion.
\end{proof}

At physical prime two, if $O$ is empty, the two logarithmic
equations are homogeneous in the contact units because
$\log_2(2)=0$. Writing $u_q=\delta_2z_q^2$ cancels the
common unit $\delta_2$ and leaves square-unit variables.
If $O$ is nonempty, its ordinary ratio already makes the
common coset square. This is an optional simplification
of the finite search and imposes no additional hypothesis.

\section{Recognition for two allowed denominator primes and at five fourteenths}
\subsection{A rational Tate line and a dyadic completed coordinate}
The coefficient prime of the same residue characteristic retains a transcendence obstruction
that a comparison of ramified valuations cannot detect.
\begin{lemma}[A rational Kummer line]\label{lem-legendre-rational-tate-line}
Let $E/\Q$ be potentially multiplicative at $p$, and let $q_0\in\Q_p^\times$
be its small Tate parameter. For every $r\in\Q^\times$,
$\kappa_p(q_0)\notin\Q_p\kappa_p(r)$ in
$H^1(G_{\Q_p},\Q_p(1))$. The same exclusion holds after restriction
to a finite extension of $\Q_p$.
\end{lemma}
\begin{proof}
 Let $E/\Q$ be potentially multiplicative at a prime
$p$.  Put $j_0=j(E)$ and let $q_0\in\Q_p^\times$ be its Tate
parameter, characterized by
\begin{equation}
              0<|q_0|_p<1,\qquad J(q_0)=j_0,
       \qquad J(q)=q^{-1}+744+196884q+\cdots.
\label{eq-legendre-rational-tate-line-3}
\end{equation}
This parameter lies in $\Q_p$ before taking a splitting extension:
the series $1/J(q)\in q\Z[[q]]$ has linear coefficient one, so
its inverse belongs to $z\Z[[z]]$ and converges at
$z=1/j_0\in p\Z_p$.  After a quadratic extension the curve is
the split Tate curve with this parameter.

For every rational number $r\ne0$, one has
\begin{equation}
                 \kappa_p(q_0)\notin
                 \Q_p\,\kappa_p(r)
               \quad\hbox{in }H^1(\Q_p,\Q_p(1)).
\label{eq-legendre-rational-tate-line-4}
\end{equation}
Here and below the Kummer map includes the map from integral to
rational coefficients.  To prove \eqref{eq-legendre-rational-tate-line-4}, suppose that
$\kappa_p(q_0)=a\kappa_p(r)$ for $a\in\Q_p$ and put
$N=v_p(q_0)>0$, $m=v_p(r)\in\Z$.
The valuation map on Kummer cohomology gives $N=am$.
If $m=0$, this is already impossible.  Otherwise $a=N/m$ and
\begin{equation}
                       \kappa_p(q_0^m/r^N)=0.
\label{eq-legendre-rational-tate-line-5}
\end{equation}
The kernel of the rational Kummer map on $\Q_p^\times$ is its
finite group of roots of unity.  Indeed, decompose that group as
$p^\Z$ times its roots of unity times the principal units; after
tensoring with $\Q_p$, valuation detects the first factor and
the $p$-adic logarithm detects the last factor.  For $p=2$ use
$\Q_2^\times=2^\Z\times\{\pm1\}\times(1+4\Z_2)$.
Thus \eqref{eq-legendre-rational-tate-line-5} makes $q_0^m/r^N$ a root of unity, and makes
$q_0$ algebraic over $\Q$.

The $p$-adic Mahler--Manin theorem of
Barr\'e-Sirieix, Diaz, Gramain and Philibert states that a
nonzero algebraic $q\in\mathbf C_p$ with $|q|_p<1$ has
transcendental $J(q)$
\cite[pp.~73--74]{Gramain1999}.
It contradicts $J(q_0)=j_0\in\Q$, proving \eqref{eq-legendre-rational-tate-line-4}.
The same assertion holds after restriction to any finite
$F/\Q_p$: on rational cohomology the composite of restriction
and corestriction is multiplication by $[F:\Q_p]$, so
restriction is injective.  Both classes in \eqref{eq-legendre-rational-tate-line-4} are
restrictions of the indicated $\Q_p$-classes.

\end{proof}

\subsection{Normalized prime-power parameters}\label{sec-legendre-normalized}
\begin{theorem}\label{thm-legendre-normalized}
Let $p$ be an odd prime, $n\ge1$ an integer, and $\epsilon\in\{1,-1\}$. Let $a$ be any of the six cross-ratio transforms of $\epsilon16p^n$. A noncuspidal Selmer section with integral isomorphisms $L_{s,\ell}\simeq T_\ell E_a$ for every prime $\ell$, respecting the ordered two-torsion at two, is $s_a$. No full congruence conjugacy or multiplier condition is required.

Thus all these parameters are recognized in the finitely ramified class of Theorem~\ref{thm-sel-realization} whenever they occur as its ordered realization.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm-legendre-normalized}]
First let $a=\epsilon16p^n$, with $p$ odd and $n\ge1$. Proposition~\ref{prop-legendre-dyadic-range} fixes the dyadic valuation pair to $(4,0)$. At odd bad primes, Proposition~\ref{prop-legendre-ordinary-support} confines label zero to $p$ and label one to divisors of $1-a$; there are no infinity cusps. At ordinary bad places Proposition~\ref{prop-sel-toric} fixes the parameter exactly. At every other odd prime both coordinate valuations are zero. The sign is fixed by Proposition~\ref{prop-legendre-four-torsion}. Hence
\[
 A=\epsilon16p^\beta,\qquad \beta\in\widehat\Z.
\]
If the localization at $p$ were cuspidal, it would have label zero. Its formal Tate class from Proposition~\ref{prop-legendre-cusp-tate} would be
\[
 A^2/256=p^{2\beta}.
\]
At coefficient $p$ this lies on $\Q_p\kappa_p(p)$. The integral comparison, after a common finite splitting extension, identifies the actual Tate class of $E_a$ with a nonzero scalar multiple of this class. Lemma~\ref{lem-legendre-rational-tate-line} forbids it. Thus $p$ is ordinary. Every remaining cusp has label one, so Proposition~\ref{prop-sel-two-omitted} makes $s$ a rational point section. Its local parameter at $p$ is $a$ by Proposition~\ref{prop-sel-toric}, identifying the rational point.

For completeness, ordered integral realization is preserved by the two generating automorphisms $t\mapsto1-t$ and $t\mapsto1/t$ of $U$. The actual curve maps are
\[
 (x,y)\longmapsto(1-x,iy),\qquad
 (x,y)\longmapsto\bigl(x/t,y/(t\sqrt t)\bigr).
\]
Their descent characters are $\chi_{-1}$ and $\chi_t$. The first is constant. The second is the same on the section and its realized parameter because Proposition~\ref{prop-legendre-four-torsion} gives $[A]=[a]$ modulo squares. Transport the integral comparison through these curve maps and cancel the common quadratic character. The two ordered frames undergo the same permutation, so the transformed comparison is again ordered. The preceding case applies after the inverse permutation, and returning by the automorphism gives the section of the specified transformed parameter.
\end{proof}

The contact-four lemma also supplies the exact dyadic support for other realized parameters at this contact. It does not make every remaining local Tate class lie on a rational Kummer line. With several rational prime directions, their coefficients can be arbitrary $p$-adic numbers, and the valuation comparison in Lemma~\ref{lem-legendre-rational-tate-line} no longer forces those coefficients to be rational.

\subsection*{Every set of at most two primes}
\begin{theorem}\label{thm-legendre-two-primes}
Let $S$ be a set of at most two rational primes, and let $s$ be a noncuspidal Selmer section of $U/\Q$. Suppose that $a,1-a\in\Z[S^{-1}]^\times$ and that, for every prime $\ell$, there is an integral isomorphism $L_{s,\ell}\simeq T_\ell E_a$, respecting the ordered two-torsion at two. Then $s=s_a$ up to geometric conjugacy.

Consequently every such realized parameter is recognized in the finitely ramified class of Theorem~\ref{thm-sel-realization}, for every set $S$ of size at most two.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm-legendre-two-primes}]
If $2\notin S$, the two $2$-adic units $a,1-a$ would both reduce to one, contradicting their sum. Hence $S$ contains two. Write $a=b/c$ in lowest terms and put $d=c-b$. The three nonzero integers $b,c,d$ are pairwise coprime and supported on $S$. A permutation of their absolute values yields positive coprime integers $B+D=C$, corresponding to a cross-ratio transform of $a$.

At least one of $B,D,C$ is one: otherwise each would have a prime divisor in $S$, and two of the three would share one. If two are one, the triple is $(1,1,2)$ and Corollary~\ref{cor-sel-twenty-one} applies. Otherwise the two nontrivial entries are powers of distinct primes, hence $2^k$ and $p^m$ for the odd prime $p\in S$, with $k,m\ge1$. A further cross-ratio permutation gives a parameter $a'=\epsilon2^k$ with $|1-a'|=p^m$. The curve maps at the end of the proof of Theorem~\ref{thm-legendre-normalized} transport the ordered integral realization to this parameter.

We prove recognition for this transformed section. At every odd prime other than $p$, the realized curve has good reduction. The proof of Theorem~\ref{thm-sel-realization} therefore shows that both local coordinates are units at each such prime. At $p$, any cusp has label one by Proposition~\ref{prop-legendre-ordinary-support}, while an ordinary point has parameter $a'$ by Proposition~\ref{prop-sel-toric}. Thus the first global Kummer coordinate has no odd prime support and is $A=\eta2^\beta$, with $\eta\in\{1,-1\}$ and $\beta\in\widehat\Z$.

At a cusp of label zero or infinity, Proposition~\ref{prop-legendre-cusp-tate} puts the coefficient-$q$ Tate class, at its physical prime $q$, on the rational line $\Q_q\kappa_q(2)$:
\[
 (2\beta_q-8)\kappa_q(2)
 \quad\hbox{or}\quad
 (-2\beta_q-8)\kappa_q(2).
\]
The realized Tate class cannot lie on that line by Lemma~\ref{lem-legendre-rational-tate-line}, including after a finite splitting extension. Both labels are excluded. Proposition~\ref{prop-sel-two-omitted} then makes the section a rational point section. The prime $p$ is potentially multiplicative for $E_{a'}$, so Proposition~\ref{prop-sel-toric} identifies the rational parameter with $a'$. Applying the inverse cross-ratio permutation gives exactly $s_a$.
\end{proof}

\subsection{The unit part of the Tate class at five fourteenths}\label{sec-legendre-five-fourteen}
The full unit component of the Tate extension provides two independent local contradictions.

\begin{theorem}\label{thm-legendre-five-fourteen}
Every noncuspidal Selmer section with integral isomorphisms $L_{s,\ell}\simeq T_\ell E_{5/14}$ for every prime $\ell$, respecting the ordered two-torsion at two, is the point section $s_{5/14}$. The same conclusion holds for all six cross-ratio transforms.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm-legendre-five-fourteen}]
Proposition~\ref{prop-legendre-dyadic-range} gives the exact dyadic pair $(-1,-1)$. At the odd bad primes $3,5,7$ the contact labels are respectively one, zero and infinity. Every other odd prime is ordinary integral. Hence the completed coordinates have the form
\[
 A=2^{-1}5^u7^{-w},\qquad
 B=2^{-1}3^{2v}7^{-w},\qquad
 u,v,w\in\widehat\Z^\times.
\]
The signs are positive by Proposition~\ref{prop-legendre-four-torsion}. The unit assertions follow from the integral Tate valuation ratios. The following two contradictions use only that these ratios are units.

Suppose first that the localization at five is cuspidal, necessarily at zero. The realized small nome, by Proposition~\ref{prop-legendre-cusp-tate}, is
\[
 q_5=5^2\,2^{-10}7^{-2}F(5/14),\qquad
 F(T)=1+T+O(T^2)\in1+T\Z[1/2][[T]].
\]
For the branch $\log_5(5)=0$ put
\[
 D_5=\log_5(q_5/5^2)
    =-10\log_5(2)-2\log_5(7)+\log_5F(5/14).
\]
The first two terms have valuation at least two: $v_5(\log_52)=1$, while $v_5(\log_57)=2$ because $7^4-1=2400$. The last term is $5/14$ modulo $25$, so $v_5(D_5)=1$.

The full formal cusp nome is $A^2/256$. Comparing its extension class with the realized Tate class, after a common splitting extension, gives a proportionality factor whose valuation equation is $2u_5=2\rho_5$. Thus $\rho_5=u_5$, and the unit logarithm equation is
\[
 u_5D_5=-10\log_5(2)-2w_5\log_5(7).
\]
Restriction to the splitting extension is injective on rational Kummer cohomology, so the displayed equation holds over $\Q_5$. Its right side has valuation at least two, while its left side has valuation one because $u_5$ is a unit. This is impossible. Five is therefore ordinary. Proposition~\ref{prop-sel-toric} fixes its point as $5/14$ and hence fixes $u=1$ in the full $\widehat\Z$.

Suppose next that the localization at three is cuspidal, necessarily at one. Its regular coordinate $A$ is one, giving
\[
 w_3\log_3(7)=\log_3(5)-\log_3(2).
\]
Use the small parameter $1-5/14=9/14$. Its realized nome and unit logarithm are
\[
 q_3=3^4\,2^{-10}7^{-2}F(9/14),\qquad
 D_3=\log_3(q_3/3^4)
       =-2\log_3(224)+\log_3F(9/14).
\]
Since $-224=1-225$, the first term is $450\equiv18\pmod{27}$. The second is $9/14\equiv18\pmod{27}$. Terms of degree at least two in either logarithmic series have valuation at least four, so these congruences are exact. Therefore
\[
                 D_3\equiv9\pmod{27},\qquad v_3(D_3)=2.
\]
The cusp-one nome $B^2/256$ has extension valuation $4v_3$, whereas the realized nome has valuation four. Its proportionality factor is consequently the unit $v_3$ (the three-component of $v$). The unit equation becomes
\[
\begin{aligned}
 v_3D_3
 &=-10\log_3(2)-2w_3\log_3(7)\\
 &=-8\log_3(2)-2\log_3(5)=-2\log_3(80).
\end{aligned}
\]
The right side has valuation four because $-80=1-81$. The left side has valuation two. This contradiction makes three ordinary as well.

Only the infinity cusp at seven remains possible. Proposition~\ref{prop-sel-two-omitted} gives a rational point section, and its ordinary localization at five identifies the point as $5/14$. The already proved cross-ratio transport gives the six transforms.
\end{proof}

\section{The rank of the pointed cubic}
\label{sec-legendre-cubic-rank}

At dyadic contact one or three, the coefficient-three part of
the multiplier is a square unit. The odd contact exponents are
therefore unchanged modulo three, and the dyadic valuation pair
is exact. Since signs are cubes, the two completed Kummer
coordinates are $a,1-a$ modulo cubes. This produces the
degree-nine neighbourhood
\begin{equation}\label{eq-legendre-pointed-cubic-cover}
 C_a^\circ:\quad aX^3+(1-a)Y^3=Z^3,\quad XYZ\ne0,
 \qquad t=aX^3/Z^3.
\end{equation}
We prove the lifting assertion below. At contact two, the three
possible dyadic valuation pairs must be retained separately;
they need not define the same twist in
\eqref{eq-legendre-pointed-cubic-cover}.

Stoll's criterion applies when a curve maps nonconstantly to an
abelian variety with finite Mordell--Weil group and no divisible
Tate--Shafarevich subgroup
\cite[Corollary~6.2, p.~374, Proposition~8.5, p.~384,
and Theorem~8.6, p.~385]{Stoll2007}.
The next calculation identifies the obstruction to using this
criterion with an elliptic target of the displayed cubic.

\begin{proposition}[The marked class of the diagonal cubic]
\label{prop-legendre-cubic-rank}
Let $a\in\Q\setminus\{0,1\}$, put $b=1-a$, and let
$C_a:aX^3+bY^3=Z^3$. Let $H$ be its hyperplane divisor class,
$P=(1:1:1)$, and $J_a=\operatorname{Jac}(C_a)$. There is an
isomorphism over $\Q$
\[
 J_a\simeq E_d:\ y^2=x^3-432d^2,\qquad d=ab,
\]
under which the marked class $R_a=[3P-H]$ is
\begin{equation}\label{eq-legendre-marked-mordell-point}
             T_a=\bigl(4(1-d),\;4(a-b)(d+2)\bigr).
\end{equation}
This class is torsion if and only if
$a\in\{-1,\tfrac12,2\}$, and its order is then two.
At every other parameter $J_a(\Q)$ has positive rank, as does
every elliptic curve admitting a nonconstant $\Q$-morphism
from $C_a$.
\end{proposition}
\begin{proof}
The partial derivatives of the defining cubic have no common
projective zero, since $a,b\ne0$, so $C_a$ is smooth.
Put $k=d^2/4$. The formulas
\begin{equation}\label{eq-legendre-cubic-degree-three-map}
 u=-\frac{dXY}{Z^2},\qquad
 v=\frac{d(aX^3-bY^3)}{2Z^3}
\end{equation}
define a map to $E_+:v^2=u^3+k$. Indeed,
$(aX^3-bY^3)^2=Z^6-4dX^3Y^3$ on $C_a$.
The rational map extends to the smooth projective curves. At
each of the three points $Z=0$, the functions $u,v$ have pole
orders two and three, respectively. There are no other poles,
so the pullback of infinity consists of these three points,
each with multiplicity one, and the map has degree three.

The formulas
\begin{equation}\label{eq-legendre-mordell-three-isogeny}
 u'=\frac{u^3+4k}{u^2},\qquad
 v'=v\frac{u^3-8k}{u^3}
\end{equation}
give a degree-three isogeny to $v'^2=u'^3-27k$. Its equation
follows from the identity
\[
 (u^3+k)(u^3-8k)^2-(u^3+4k)^3=-27ku^6.
\]
The poles of $u'$ have order two at infinity and at
$(0,\pm d/2)$, and no others. Thus the extended map has degree
three, takes infinity to infinity, and has precisely those three
points as its kernel. Scaling $x=4u'$, $y=8v'$ gives a
degree-nine map
\[
                    \Phi:C_a\longrightarrow E_d.
\]

The nine points with $XYZ=0$ are flexes. For example, at
$Q=(0:Y_0:Z_0)$ the tangent is
$bY_0^2Y-Z_0^2Z=0$. Substitution in the cubic leaves $aX^3=0$,
so the tangent intersection multiplicity at $Q$ is three.
The same argument applies on the other coordinate lines.
There are nine distinct points, three on each coordinate line.
Choose one geometric flex as origin. The class $H$ is then
three times that origin, and
\begin{equation}\label{eq-legendre-flex-map}
              C_a\longrightarrow J_a,\qquad Q\longmapsto[3Q-H]
\end{equation}
is multiplication by three after the origin identification.
It has degree nine. Its zero fibre consists exactly of the
nine displayed flexes.

All these points map to infinity under $\Phi$. Those with
$Z=0$ already map to infinity under
\eqref{eq-legendre-cubic-degree-three-map}; those with $X=0$
or $Y=0$ map to $(0,-d/2)$ or $(0,d/2)$, the remaining kernel
points of \eqref{eq-legendre-mordell-three-isogeny}.
With the chosen geometric flex as origin, both $\Phi$ and
\eqref{eq-legendre-flex-map} are degree-nine isogenies with
the same kernel. They therefore differ by a unique
isomorphism $\eta:J_a\to E_d$:
\[
                    \Phi(Q)=\eta([3Q-H]).
\]
Both maps on the right and left are defined over $\Q$ and
the map to $J_a$ is surjective. Uniqueness consequently makes
every Galois conjugate of $\eta$ equal to $\eta$, so this
isomorphism descends to $\Q$.
At $P$, one has $u=-d$, $v=d(a-b)/2$, whence
$u'=1-d$ and $v'=(a-b)(d+2)/2$. This proves
\eqref{eq-legendre-marked-mordell-point}. In particular $T_a$
is an affine point, not the identity.

We next bound torsion on a rational Mordell curve
$y^2=x^3+c$, $c\ne0$. At every good prime $q\equiv2\pmod3$,
cubing permutes $\F_q$, and therefore
\[
 \#E(\F_q)=1+\sum_{y\in\F_q}1=q+1:
\]
for each $y$ there is exactly one solution of $x^3=y^2-c$.
Reduction is injective on torsion of order prime to $q$.
Indeed, its kernel is the formal group; the successive
parameter ideals have additive $q$-group quotients with zero
intersection. Multiplication by an integer prime to $q$ has
unit linear coefficient on this formal group, so it has
trivial kernel there.

Let $n$ be the order of a rational torsion point. If a prime
$r\ge5$ divided $n$, Dirichlet's theorem would give a good
prime $q\nmid n$ with
\[
                   q\equiv5\pmod{36},\qquad q\equiv1\pmod r.
\]
The residue class exists by the Chinese remainder theorem and
is prime to $36r$; see
\cite[p.~1 and \S10, translated pp.~19--21]{Dirichlet}.
Reduction would give $n\mid q+1$, whereas $r\nmid q+1$.
Thus $n$ has only the prime factors two and three. Choosing
any further good prime $q\nmid n$, $q\equiv5\pmod{36}$,
gives $v_2(q+1)=v_3(q+1)=1$. It follows that $n\mid6$.

For $E_d$ rational two-torsion requires
$x^3=432d^2$, and hence
\[
                       v_2(d)\equiv1\pmod3.
\]
For a nonzero point of order three on $y^2=x^3+c$, the
duplication formula gives $3x(x^3+4c)=0$.
On $E_d$ the case $x=0$ would give $y^2=-432d^2<0$,
which is impossible over $\Q$. Rational three-torsion
therefore requires $x^3=1728d^2$, and hence
$v_2(d)\equiv0\pmod3$. These two conditions are
incompatible. A point of order six would produce both a
point of order two and a point of order three, so no such
point exists.

The point $T_a$ cannot have order three. Its abscissa is
positive, because
\[
               1-d=(a-\tfrac12)^2+\tfrac34>0.
\]
The three-torsion equation would therefore give
\[
              (1-d)^3=27d^2,
              \qquad d^3+24d^2+3d-1=0.
\]
The only possible rational roots of this monic polynomial
are $1$ and $-1$, where its values are $27$ and $19$.
Thus $T_a$ is torsion precisely when it has order two,
which is equivalent to
\[
 (a-b)(d+2)=0
       \quad\Longleftrightarrow\quad
       a\in\{-1,\tfrac12,2\}.
\]
At these parameters its affine ordinate is zero, so its order
is indeed two. At every other parameter it is a nontorsion
rational point of $J_a$.

Finally identify $C_a$ with $J_a$ by using $P$ as rational
origin. A nonconstant morphism to an elliptic curve, translated
to send this origin to the target origin, is an isogeny.
Rational Mordell--Weil rank is invariant under isogeny, since
the isogeny and its dual have composites equal to a nonzero
multiplication map. This proves the assertion about every
elliptic target.
\end{proof}

This calculation does not assert that $J_a$ has rank zero
at the three exceptional parameters; it determines exactly
when the specified class is torsion. The obstruction concerns
this cubic and its elliptic targets. It imposes no restriction
on other section neighbourhoods or on elliptic factors of
their higher-genus Jacobians.

\begin{theorem}[Rank one and the flex obstruction]
\label{thm-legendre-rankone}
Let $s$ be a noncuspidal Selmer section with ordered integral
realization $E_a$. Suppose
\[
 \max\{|v_2(a)|,|v_2(1-a)|\}\in\{1,3\}.
\]
Set $C_a:aX^3+(1-a)Y^3=Z^3$ and
$J_a=\operatorname{Jac}(C_a)$. Assume
\[
 \operatorname{rank}J_a(\Q)=1,
 \qquad T_3\Sha(J_a/\Q)=0.
\]
Here the Tate module of $\Sha$ is the inverse limit of
$\Sha[3^n]$ under multiplication by three. If none of $a$, $1-a$,
and $-a/(1-a)$ is a rational cube, then the localization at three
is ordinary. If, in addition, the other potentially multiplicative primes have
at most one contact label, then $s=s_a$.
\end{theorem}
\subsection{A rank-one localization lemma}

Write $M^{\wedge3}=\varprojlim_n M/3^nM$ for the
pro-three completion of an abelian group.

\begin{lemma}
\label{lem-legendre-rankone-localization}
If $J/\Q$ is an elliptic curve with
$\operatorname{rank}J(\Q)=1$, then localization induces
an injection
\[
                  J(\Q)^{\wedge3}\longrightarrow
                         J(\Q_3)^{\wedge3}.
\]
No good-reduction hypothesis at three is required.
\end{lemma}
\begin{proof}
A sufficiently small open subgroup of $J(\Q_3)$ is
its one-dimensional formal group. The integral of an
invariant differential has linear coefficient one,
and on a smaller subgroup its logarithm is an
analytic isomorphism onto an open subgroup of
$\Q_3$. This construction also uses the formal
group of the N\'eron model at a bad-reduction
place; see \cite[\S4.1 and Remarks~4.1, 4.3,
author pp.~3--5]{McCallumPoonen}.
The subgroup has finite index. Multiplying any
point into it and dividing its logarithm by that
integer extends the logarithm additively to
$J(\Q_3)$, independently of the integer chosen.
Its kernel is exactly the torsion subgroup: a
point with zero logarithm has a nonzero multiple
equal to zero inside the small subgroup.

The compact abelian group $J(\Q_3)$ has an open
subgroup isomorphic to $\Z_3$. Its pro-three
Sylow subgroup is consequently a finitely generated
$\Z_3$-module of rank one, and all its other
Sylow subgroups are finite. The structure theorem
therefore identifies it, noncanonically, with
$\Z_3$ times a finite group. It follows that
the kernel of its pro-three completion is its
prime-to-three torsion subgroup, whereas its
three-primary torsion injects into that completion.
The logarithm induces a $\Z_3$-linear map on the
completion.

Choose a rational point $G$ generating the free
quotient of $J(\Q)$. Every element of its
completion has a unique expression
$zG+\tau$, with $z\in\Z_3$ and
$\tau\in J(\Q)[3^\infty]$.
The point $G$ stays nontorsion over $\Q_3$,
so its logarithm is nonzero. If $zG+\tau$
has zero local image, its logarithm gives
$z\log_3G=0$, hence $z=0$. Injectivity on
three-primary torsion then gives $\tau=0$.
\end{proof}

\subsection{The rank-one flex obstruction}

\begin{proof}[Proof of Theorem~\ref{thm-legendre-rankone}]
Put $b=1-a$ and let $A,B$ be the completed global
Kummer classes. Proposition~\ref{prop-legendre-dyadic-range}
gives the exact dyadic valuation pair and
$\Delta_3\in(\Z_3^\times)^2$. At every odd
potentially multiplicative prime $q$, the contact
packet of Proposition~\ref{prop-legendre-ordinary-support}
is
\[
             v_q(A)=v_q(a)u_q,
             \qquad v_q(B)=v_q(b)u_q,
\]
where $u_q\in\widehat\Z^\times$ and
$u_{q,3}\in\Delta_3(\Z_3^\times)^2$
by Lemma~\ref{lem-legendre-common-coset}.
Thus $u_{q,3}\equiv1\pmod3$. At every other
odd prime all four valuations vanish. The dyadic
pair is already exact. Since rational cubeclasses
are determined by their finite-prime valuations
modulo three, and $-1$ is a cube, we obtain
\begin{equation}\label{eq-legendre-pointed-cubic-characters}
          [A]_3=[a]_3,\qquad [B]_3=[b]_3
          \quad\hbox{in }\Q^\times/(\Q^\times)^3.
\end{equation}
The argument includes the physical prime three;
its localization has not been assumed ordinary.

The cover \eqref{eq-legendre-pointed-cubic-cover}
is the $\mu_3^2$-torsor defined by $t/a$ and
$(1-t)/b$. Its geometric degree is nine, because
the valuations of $t$ and $1-t$ at zero and one
make their geometric Kummer classes independent.
Equation~\eqref{eq-legendre-pointed-cubic-characters}
makes its pullback along $s$ trivial. Choose a
fixed point of this pullback torsor; the
corresponding geometric conjugate of its open
fundamental subgroup contains $s(G_\Q)$.
This gives a lifted section $r$ of $C_a^\circ$.
The smooth completion is $C_a$, a genus-one
curve with rational point $P=(1:1:1)$.

The localizations of the lift have genuine
ordinary or full cuspidal centres. At an ordinary
centre this is the fixed-point description of a
lift in the finite fibre. At a full cusp it is
the intersection of the open subgroup with the
full cusp decomposition group. Its projection
to the local Galois group is surjective, so
the point of the normalization above that
cusp is locally rational. After passage to
$C_a$ its inertia vanishes. Consequently the
proper section has local point centres
$Q_v\in C_a(\Q_v)$, with real places read
by connected components.

Identify $C_a$ with $J_a$ by
$j(Q)=[Q-P]$. The pro-three part of the
proper section determines a class in
$H^1(\Q,T_3J_a)$ whose finite-level
localizations are the Kummer classes of
$j(Q_v)$. These give a compatible element
$\xi$ of the inverse three-Selmer group.
At the real place multiplication by $3^n$
is surjective on $J_a(\mathbf R)$, so its
three-primary local condition is automatic.
The finite Kummer sequences give
\[
 0\longrightarrow J_a(\Q)/3^nJ_a(\Q)
 \longrightarrow\operatorname{Sel}^{(3^n)}(J_a/\Q)
 \longrightarrow\Sha(J_a/\Q)[3^n]\longrightarrow0.
\]
The transition on the right is multiplication
by three. The left transition maps are
surjective, so inverse limits give the exact
sequence
\begin{equation}\label{eq-legendre-inverse-three-selmer}
 0\longrightarrow J_a(\Q)^{\wedge3}
 \longrightarrow\varprojlim_n
       \operatorname{Sel}^{(3^n)}(J_a/\Q)
 \longrightarrow T_3\Sha(J_a/\Q)
 \longrightarrow0;
\end{equation}
see \cite[\S2, pp.~352--353]{Stoll2007}.
Equivalently, continuous cohomology may be
passed through this inverse system: its
$H^0$ groups are finite and hence satisfy
the Mittag--Leffler condition. The assumed
vanishing of $T_3\Sha$ places
$\xi$ in $J_a(\Q)^{\wedge3}$.

Let $D=C_a\setminus C_a^\circ$ and retain
$R_a=[3P-H]$. By the flex calculation in
Proposition~\ref{prop-legendre-cubic-rank},
\begin{equation}\label{eq-legendre-rankone-flex-equation}
                     3j(Q)+R_a=0
                     \qquad(Q\in D(\overline\Q)).
\end{equation}
Moreover a rational point on its three
coordinate lines exists precisely as follows:
\[
 \begin{array}{c|c}
 X=0&b\in(\Q^\times)^3\\
 Y=0&a\in(\Q^\times)^3\\
 Z=0&-a/b\in(\Q^\times)^3.
 \end{array}
\]
For example, on $Z=0$ one has
$(Y/X)^3=-a/b$. The three noncube
hypotheses say exactly that $D(\Q)$
is empty.

If $s_3$ were cuspidal, the lifted proper
centre would be $Q_3\in D(\Q_3)$.
Equation~\eqref{eq-legendre-rankone-flex-equation}
would imply
\[
                3\xi+R_a=0
                    \quad\hbox{in }J_a(\Q_3)^{\wedge3}.
\]
By rank one and
Lemma~\ref{lem-legendre-rankone-localization},
the same equality holds in
$J_a(\Q)^{\wedge3}$.
For a finitely generated abelian group $M$,
\[
              M/3M\simeq M^{\wedge3}/3M^{\wedge3}.
\]
This follows from its free and finite-torsion
decomposition; multiplication by three is
invertible on the prime-to-three torsion.
Reducing the preceding equality modulo
three therefore gives $R_a\in3J_a(\Q)$.
Choose $S\in J_a(\Q)$ with $3S=-R_a$
and put $Q=j^{-1}(S)\in C_a(\Q)$.
Then $[3Q-H]=3S+R_a=0$.
The zero fibre of \eqref{eq-legendre-flex-map}
is exactly $D$, so $Q\in D(\Q)$, a
contradiction. Thus $s_3$ is ordinary.

All possible finite cusps lie at the
potentially multiplicative primes of $E_a$,
and their contact labels agree with those
of $a$, by
Proposition~\ref{prop-legendre-ordinary-support}.
The prime two is ordinary, and the prime
three has just been excluded. Under the
last hypothesis of the theorem, all
remaining possible cusps therefore have
at most one label. Cofinite integrality
and an ordinary localization hold, so
Proposition~\ref{prop-sel-two-omitted} gives
$s=s_x$ for some $x\in U(\Q)$.
Its ordered integral realization is
isomorphic to that of $a$ at every
coefficient. Theorem~\ref{thm-sel-realization}
then gives $x=a$.
\end{proof}

The argument uses precisely rank one and
$T_3\Sha(J_a/\Q)=0$. It requires neither
good reduction of $J_a$ at three nor
finiteness of its entire Tate--Shafarevich
group. Rank one alone would not place
$\xi$ in the Mordell--Weil completion;
the equality $3\xi=-R_a$ is established
globally before rational divisibility is
deduced. The ordinary conclusion at three
can be combined with any of the other
ordinary-prime tests. The rank and
Tate--Shafarevich conditions remain
additional arithmetic assumptions on the
cubic, not consequences of its Legendre
realization.

\begin{corollary}
\label{cor-legendre-rank-25-81}
Let $a=25/81$ and
$J_a=\operatorname{Jac}(aX^3+(1-a)Y^3=Z^3)$.
Assume
\[
           \operatorname{rank}J_a(\Q)=1,
           \qquad T_3\Sha(J_a/\Q)=0.
\]
Every noncuspidal Selmer section with
ordered integral realization $E_a$ is
$s_a$.
\end{corollary}
\begin{proof}
Here $b=56/81$, and the nonzero
valuation pairs are
\[
 \begin{array}{c|rr|c|r}
 p&v_p(a)&v_p(b)&\text{contact label}&v_p(j(a))\\\hline
 2&0&3&1&2\\
 3&-4&-4&\infty&-8\\
 5&2&0&0&-4\\
 7&0&1&1&-2.
 \end{array}
\]
These follow from
\[
      a=5^2 3^{-4},\qquad b=2^3 7\,3^{-4},
      \qquad j(a)=\frac{549871953124}{200930625}.
\]
All other coordinate valuations vanish.
Thus the dyadic contact is three and
the potentially multiplicative primes
are exactly $3,5,7$.
The numbers $a,b,-a/b$ are noncubes,
as witnessed respectively by their
valuations $2$ at five, $1$ at seven,
and $2$ at five. Theorem~\ref{thm-legendre-rankone}
therefore makes $s_3$ ordinary.

It remains to exclude a cusp at five;
the other possible label then occurs
only at seven. At two the valuation
of $B$ is three. At three it is $-4$,
because that localization is ordinary.
At five it is zero, whether the
localization is ordinary or a cusp
of its required label zero.
At seven it is $n=1$ in the ordinary
case and $n\in\widehat\Z^\times$
in the cuspidal case. Thus in both
cases $n\in\widehat\Z^\times$.
All other valuations of $B$ vanish.
At five the valuation of $A$ is $2m$
with $m\in\widehat\Z^\times$; its
only other nonzero valuation is $-4$
at three. Proposition~\ref{prop-sel-fixed}
and Proposition~\ref{prop-legendre-four-torsion}
therefore give the full pair
\begin{equation}\label{eq-legendre-25-81-completed-unit}
       A=5^{2m}3^{-4},\qquad
       B=\frac8{81}\,7^n,\qquad
       m,n\in\widehat\Z^\times.
\end{equation}
Neither factor has a negative sign:
the first already has squareclass
$[25/81]_2=1$, and $n$ is
odd in its two-adic component, so
the second factor already has
the required squareclass $[56/81]_2$.

If $s_5$ were cuspidal, its label
would be zero and $1-t$ would
specialize to one. Equation
\eqref{eq-legendre-25-81-completed-unit}
would give $7^n=81/8$ in the
local multiplicative completion.
Raise to the fourth power and
apply the five-adic logarithm on
$1+5\Z_5$:
\[
             n_5\log_5(7^4)
                    =\log_5((81/8)^4),
             \qquad n_5\in\Z_5^\times.
\]
For $z\in5\Z_5$, the first term
of $\log(1+z)$ has smaller
valuation than every later term,
so $v_5(\log(1+z))=v_5(z)$.
The exact identities
\[
 7^4-1=2400=5^2\cdot96,
 \qquad
 (81/8)^4-1
       =\frac{43042625}{4096}
       =5^3\frac{344341}{4096}
\]
show that the two logarithms
have valuations two and three.
The equation would force
$v_5(n_5)=1$, contrary to its
being a unit. Thus five is
ordinary. Only the label one
at seven can remain cuspidal.
Proposition~\ref{prop-sel-two-omitted}
and Theorem~\ref{thm-sel-realization}
give $s=s_a$.
\end{proof}

\section{An affine Kummer sieve}
The density estimate can be made before constructing or comparing any elliptic representation.
\begin{lemma}\label{lem-sel-affine}
Let $k$ be a number field, $C\in\widehat{k^\times}$, and suppose some $v_0(C)=m$ is a nonzero ordinary integer. Let $N$ be a squarefree positive integer prime to $m$ and to the residue characteristic of $v_0$, with $k\cap\Q(\mu_N)=\Q$. The upper natural density of finite places where $C$ is represented by a principal unit is at most $\varphi(N)/N$.
\end{lemma}
\begin{proof}
Choose $c\in k^\times$ representing $C$ modulo $N$th powers. On the roots of $X^N-c$ the Galois group acts by $z\mapsto az+b$ on $\Z/N$ after choosing a root and a primitive $N$th root of unity. The slopes fill $(\Z/N)^\times$. The field $k(\mu_N)$ is unramified at $v_0$. In a strict henselian local field at that place all units admit an $N$th root, and an $N$th root of a uniformizer gives tame inertia of order $N$. Since $v_0(c)\equiv m\pmod N$ is invertible modulo $N$, inertia supplies all translations. The finite Galois group is therefore the full affine group. At a place away from $N$ where $C$ is a principal unit, that unit has an $N$th root by Hensel's lemma. Outside the finite ramification set Frobenius consequently fixes a root. For $N=\ell$ prime, the $\ell(\ell-2)$ affine maps of slope different from one each have a fixed point. Among translations only the identity does. The fraction fixing a point equals $(\ell-1)/\ell$. Chinese remaindering makes the fraction at squarefree $N$ the product of these fractions. Apply natural-density Chebotarev \cite[Definition 8.30 and Theorem 8.31]{ant} to the union of conjugacy classes of maps fixing a root.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm-sel-abelian}]
Start with $D=\{0,1,\infty\}$ and write $A,B$ for the classes evaluating to $x_v,1-x_v$. Use regular coordinates $C_0=B$, $C_1=A$, $C_\infty=-A/B$. They correspond to the fractional linear functions $1-t,t,t/(t-1)$, respectively. Each has value one at the indicated cusp, and boundary reduction there makes its value a principal unit. The valuations of all three classes are ordinary integers. If any of them has every valuation zero, it is in $[\mu(k)]$ by the divisor observation above. The corresponding fractional linear function then has one fixed global value at every $x_v$, which forces the same rational point at every place. That point meets the boundary at finitely many primes.

In every other case choose a witness $v_0$ for each $C_b$ with $v_0(C_b)\ne0$. In the lemma take products of increasingly many primes, omitting the finitely many divisors of $m$, of the discriminant of $k$ and of the residue characteristic. The disjointness condition holds for $\Q$; for an imaginary quadratic $k$ its only nontrivial subfield is itself, ramified at a prime of its discriminant, whereas $\Q(\mu_N)$ is unramified there. The Euler products $\prod_{\ell\mid N}(1-1/\ell)$ tend to zero by divergence of the prime harmonic series. Each of three upper densities is zero.

For a general marking, fix $c,d\in S$, $c\ne d$, and use the normalized coordinate $(t-c)/(d-c)$. Its two classes and those of its complement are provided by $A_c,A_d$ and constants. Away from finitely many primes of collision or denominator, the tripod estimate for this coordinate bounds the union of reductions to $c,d,\infty$. Vary $c,d$ over the finite set, so that every marked point is included. A finite union of sets of upper density zero has density zero.
\end{proof}

\section{What survives a finite power test}
An infinite set of exceptional primes really occurs in the preceding theorem. We first describe how retaining the local centres across exponents changes a power test.

\begin{proposition}[One prescribed local family]\label{prop-sel-fixed}
Let $b_p\in\Q_p^\times$ for every finite prime and choose a sign $\varepsilon$. Put $e_p=v_p(b_p)$. There is a completed rational class of this sign inducing $[b_p]$ at every $p$ precisely when both of the following hold:
\begin{enumerate}
\item for every $n\ge1$, $n\mid e_p$ outside a finite set of primes;
\item for each $q$, $b_q=\varepsilon q^{e_q}\prod_{p\ne q}p^{e_p}$ in $\Q_q^\times$.
\end{enumerate}
The product converges under the first condition and the class is unique. Equivalently, for each $n$ a single rational number must match the prescribed power classes at every place, including the sign at infinity modulo $n$th powers.
\end{proposition}
\begin{proof}
Unique factorization expresses $\Q^\times$ as $\{\pm1\}\times\bigoplus_p\Z$. Reduction modulo $n$ uses only finite-support vectors. Passing to the inverse limit gives exactly the valuation vectors in $\prod_p\widehat\Z$ whose reductions at every fixed exponent have finite support, together with the sign. Under (1) the displayed vector gives such a class. In $\Z_q^\times/(1+q^a\Z_q)$ the exponent is finite. Thus all but finitely many of the factors with $p\ne q$ equal one in each of these quotients, proving convergence and the claimed local formula. This proves the first characterization. For the equivalent form note that a rational number that is an $n$th power at every finite $p$ has all valuations divisible by $n$; its sign is the only remaining obstruction and $-1$ is not a square in $\Q_2$. Thus diagonal localization at each level is injective. Uniqueness makes the separately matching rational classes at levels $n\mid m$ compatible. Their inverse limit has exactly the required localizations.
\end{proof}

\begin{proposition}[Infinite exceptional sets]\label{prop-sel-infinite}
There are everywhere ordinary completed pairs on $U/\Q$ for which both coordinates have infinitely many nonzero valuations. For any prescribed positive integer $N$, such a pair can be chosen to agree with $([3],[-2])$ modulo $N$th powers.
\end{proposition}
\begin{proof}
Here are the prime choices needed for the construction. Let $24\mid h$ and let $c=3w^8$ or $-2w^8$ with $w$ a positive integer prime to six. In $L=\Q(\mu_h,c^{1/h})$ the largest abelian subextension of $\Q$ is $K=\Q(\mu_h)$. To see this, $c$ is a square in $K$ since $\sqrt3,\sqrt{-2}\in\Q(\mu_{24})$. For odd primes $e\mid h$, $X^e-c$ is Eisenstein at three or two. Its real root generates a nonnormal real extension, hence cannot belong to an abelian extension; multiplying by $\mu_e$ excludes all the roots in $K$. A fourth root in $K$ would similarly put $3^{1/4}$ or $2^{1/4}$ in $K$, after removing $w^2$ and, in the negative case, an eighth root of unity. Thus the class of $c$ in $K^\times/K^{\times h}$ has order $h/2$: an order dividing $h/(2e)$ would give $c=z^{2e}\eta$ with $\eta\in\mu_{h/(2e)}$, itself a $2e$th power in $K$. The Kummer translation subgroup $T$ is cyclic of order $h/2$. Complex conjugation acts by inversion so that $2T\subset[\G(L/\Q),\G(L/\Q)]\subset T$. The fixed field of $2T$ is $K(c^{1/4})$, containing $\Q(i,3^{1/4})$ or $\Q(i,2^{1/4})$. Neither is abelian, by conjugating the rotation of the fourth roots by complex conjugation. Hence the commutator is $T$. Consequently, if $h\mid M$ and $u\equiv1\bmod h$ is a unit modulo $M$, infinitely many primes both split in $L$ and lie in $u\bmod M$. Indeed $L\cap\Q(\mu_M)=K$; the compatible pair $(1,u)$ in the compositum occurs by Chebotarev.

Set $n_j=24N(j+4)!$ and $B(n)=(n+1)^4$. Starting at $a_0=3,b_0=-2$, we produce pairwise coprime coefficients $a_j=3u^8$, $b_j=-2v^8$ with $u,v>0$ prime to six. Keep these two invariants, for $n=n_j$, $m=n_{j+1}$:
\begin{align*}
 &a_jX^n+b_jY^n=1 \quad\text{has a solution in units at every finite place},\\
 &v_p(a_j+b_j-1)\ge 2v_p(m)+j+3\qquad(p\le B(n)).
\end{align*}
The initial pair satisfies both. Abbreviate $a_j,b_j$ to $a,b$, let $S$ consist of primes up to $B(m)$ and those dividing $ab$, and put $L_p=2v_p(n_{j+2})+j+4$. Choose old local unit solutions $(\xi_p,\eta_p)$ for $p\in S$. At primes dividing $m$ both coordinates can be chosen $1\bmod p^{v_p(m)}$. Indeed those primes are at most $B(n)$: fixed divisors of $24N$ are at most $n$, and the new factorial factor is $j+5$. Set the variable with nonunit coefficient to one, or either variable to one if both coefficients are units. The error at $(1,1)$ has valuation at least $2v_p(m)+j+3$. The other partial derivative has valuation $v_p(n)$. Strong Hensel lifting gives a solution differing from one in that coordinate to valuation at least $2v_p(m)+j+3-v_p(n)$.

Put $M=\prod_{p\in S}p^{L_p}$. By the prime choice above choose $q\notin S$ congruent to $\xi_p$ modulo each $p^{L_p}$ and split in $\Q(\mu_n,b^{1/n})$. The unit residue class is one modulo $m$. Since $b$ is an $n$th power modulo $q$, choose $z\in\F_q^\times$ such that $bz^n=1$. Choose $r>q$ outside $S$, congruent to $z\bmod q$ and to $\eta_p\bmod p^{L_p}$ on $S$, split in $\Q(\mu_m,(aq^n)^{1/m})$. Here $aq^n$ is again of the required form. The modulus $Mq$ is divisible by $m$ and the specified unit class is one modulo $m$. Put $a_{j+1}=aq^n$, $b_{j+1}=br^n$. Coprimality and the eighth-power condition persist. At $p\in S$, the new sum equals one modulo $p^{L_p}$; one coefficient is a unit and Hensel lifting at $(1,1)$ yields a unit solution at exponent $m$. This also gives the next precision invariant. At $q$ the congruence $br^n=1\bmod q$ gives a simple solution, and at $r$ the coefficient $aq^n$ is an $m$th power modulo $r$, again giving a unit solution by Hensel. At every other prime $p>B(m)$ both coefficients are units. The smooth plane curve
\[
 a_{j+1}X^m+b_{j+1}Y^m=Z^m
\]
has genus $(m-1)(m-2)/2$ and at most $3m$ points on its coordinate lines over $\F_p$. The Weil bound gives at least $p+1-(m-1)(m-2)\sqrt p-3m>0$ points off those lines. For the inequality put $t=\sqrt p>(m+1)^2$ and observe $t-(m-1)(m-2)>5m-1$. Each such point lifts after setting $Z=1$. This finishes the induction.

The successive $n_j$ are eventually divisible by each integer; the two products of the new prime powers give limits $A,B$ in the power completion, with the initial signs. For fixed $p$ the valuations eventually stabilize, and the remaining unit factors converge since their exponents eventually annihilate every finite unit quotient. Write $x_p,y_p$ for the ordinary nonzero limits. Their Kummer classes localize $A,B$, and the precision invariant gives $x_p+y_p=1$. Each new $q$ gives the distinct valuation $n_j$ in $A$ and each $r$ the same in $B$. The sign at infinity is represented by $3$. All new exponents are divisible by $N$, proving the finite power assertion.
\end{proof}

\section{Prescribed neighbourhoods on split punctured lines}
\label{sec-sel-many}
The finite-support tests have an approximation counterpart at the abelian level for any fixed split marking. Write $V=\mathbb A^1_\Q\setminus S$ and let $[z]$ denote the Kummer class in the pertinent power completion. Give each power quotient its discrete topology and the completion the inverse-limit topology. A private support prime of $U_c$ means a prime of nonzero valuation in that coordinate and zero valuation in all the other coordinates.
\begin{theorem}[Local approximation with a common rational finite-power class]\label{thm-ordinary-punctures}
Let $S\subset\Q$ be finite with $|S|\ge2$. Fix a finite set $T$ of rational primes, nonempty open sets $O_p\subset V(\Q_p)$ for $p\in T$, a connected component $I$ of $V(\R)$, and an integer $H\ge1$. There is a rational point $R\in I\cap V(\Q)$ lying in all $O_p$, and a subset of $(\widehat{\Q^\times})^S$ homeomorphic to Cantor space, such that each of its tuples $(U_c)$ satisfies the following.
\begin{enumerate}
\item At each finite $q$ there is an ordinary point $x_q\in V(\Q_q)$ giving $(U_c)_q=[x_q-c]$ for every $c$. At $p\in T$ this point belongs to $O_p$. At the real place the signs are those of $R-c$.
\item For each $c$, all valuations of $U_c$ are ordinary integers, and infinitely many primes are private support primes of $U_c$.
\item $U_c/[R-c]$ is an $H$th power in $\widehat{\Q^\times}$ for every $c$. The point $R$ works for the entire family.
\end{enumerate}
\end{theorem}
The ordinary tuples in the theorem cannot be the tuple of a rational point since a nonzero rational number has only finitely many nonzero valuations. By Theorem~\ref{thm-sel-abelian} the union of their exceptional places, for any one fixed tuple, still has natural density zero.
\begin{lemma}[Simultaneous radical splitting]\label{lem-ordinary-radicals}
Let $4\mid m$, let $d_1,\ldots,d_s$ be positive rational
numbers, and suppose there are distinct primes $P_i$ with
$v_{P_i}(d_i)\in\{1,-1\}$ and $v_{P_i}(d_j)=0$ for
$i\ne j$. Put $F=\Q(\mu_{2m})$ and suppose
$\sqrt{d_i}\in F$ for every $i$. Then
\begin{equation}
 L=F(d_1^{1/m},\ldots,d_s^{1/m})
 \quad\text{satisfies}\quad
 L^{\mathrm{ab}}=F.
 \label{eq-ordinary-a-47-1}
\end{equation}
For every multiple $M$ of $2m$ and every unit class
$u\pmod M$ with $u\equiv1\pmod {2m}$, infinitely many
primes split completely in $L$ and are congruent to $u$
modulo $M$.
\end{lemma}
\begin{proof}
Choose the positive real roots $\alpha_i=d_i^{1/m}$ and
put $h=m/2$. We first determine all relations among the
classes of the $d_i$ in $F^\times/(F^\times)^m$.
If a positive rational $d$ has an $m$th root in the
abelian extension $F/\Q$, its positive real root
$\alpha$ also lies in $F$, since $\mu_m\subset F$.
The field $\Q(\alpha)$ is a subfield of $\R$ and is
Galois over $\Q$. All conjugates of $\alpha$ are
therefore real roots of $T^m-d$, and hence lie in
$\{\alpha,-\alpha\}$. Thus $\alpha^2\in\Q$, and
$d=(\alpha^2)^h$ is an $h$th power in $\Q$.

Apply this to $d=\prod_i d_i^{e_i}$. A relation
$d\in(F^\times)^m$ implies that each
$v_{P_i}(d)=\pm e_i$ is divisible by $h$.
Conversely $d_i^h=(\sqrt{d_i})^m$. The subgroup of
$F^\times/(F^\times)^m$ generated by these classes
is consequently $(\Z/h)^s$. The perfect Kummer
pairing
\begin{equation}
 \operatorname{Gal}(L/F)\times
 \langle[d_1],\ldots,[d_s]\rangle
 \longrightarrow\mu_m,\qquad
 (\sigma,[d])\longmapsto
             \frac{\sigma(d^{1/m})}{d^{1/m}},
 \label{eq-ordinary-a-47-2}
\end{equation}
gives $N:=\operatorname{Gal}(L/F)\simeq(\Z/h)^s$.
This is the explicit pairing of
\cite[Theorem 5.30 and Remark 5.32]{MilneFT};
it follows from the power exact sequence and Hilbert 90.
We use coordinates in which the $i$th basis element
sends $\alpha_i$ to $\zeta_m^2\alpha_i$ and fixes
the other roots.

The extension $L/\Q$ is Galois because it contains all
roots of each rational polynomial $T^m-d_i$. Let
$G=\operatorname{Gal}(L/\Q)$, and let $\iota$ be
complex conjugation. It fixes the positive $\alpha_i$.
Conjugation by $\iota$ acts as $-1$ on $N$, so
$2N\subset[G,G]$. Also $[G,G]\subset N$, since
$F/\Q$ is abelian.

For $\sigma\in G$, write
$\sigma(\alpha_i)=\zeta_m^{k_i}\alpha_i$.
Its action on $\sqrt{d_i}=\alpha_i^h$ is
$(-1)^{k_i}$. Direct composition gives
\begin{equation}
 [\iota,\sigma](\alpha_i)
                 =\zeta_m^{-2k_i}\alpha_i.
 \label{eq-ordinary-a-47-3}
\end{equation}
In the coordinates of $N/2N$, this commutator is
$(-k_i\bmod2)_i$. The squareclasses of the $d_i$
in $\Q^\times/(\Q^\times)^2$ are independent by
the same prime valuations. The quadratic subfield
$\Q(\sqrt{d_1},\ldots,\sqrt{d_s})\subset F$ therefore
has Galois group $(\Z/2)^s$, and restriction from
$G$ realizes every vector of its quadratic
characters. Equation~\eqref{eq-ordinary-a-47-3} shows that
$[G,G]$ surjects onto $N/2N$. Together with
$2N\subset[G,G]$, this gives $[G,G]=N$ and proves
\eqref{eq-ordinary-a-47-1}.

For $2m\mid M$, the intersection
$L\cap\Q(\mu_M)$ equals $F$: it contains $F$
and is an abelian subextension of $L/\Q$.
The restriction map to the two fields identifies
the Galois group of their compositum with their
fibre product over $\operatorname{Gal}(F/\Q)$.
The pair consisting of the identity on $L$ and
$\zeta_M\mapsto\zeta_M^u$ belongs to this fibre
product. Chebotarev
\cite[Theorem 8.31]{ant} supplies the
claimed primes, outside any prescribed finite set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ordinary-punctures}]

Write $S=\{c_1,\ldots,c_k\}$. Choose distinct odd primes $P_i$ outside $T$, avoiding every denominator of a marking and every nonzero difference of markings. At $P_i$ require $v_{P_i}(R-c_i)=1$, an open nonempty condition forcing all the other differences to be units. Weak approximation, or CRT followed by archimedean approximation with denominators prime to the specified primes, gives a single rational $R$ satisfying these conditions, the local open conditions, and $R\in I$. At each $p\in T$ choose an integer $b_p$ such that $R+p^{b_p}\Z_p\subset O_p$. Scale the coordinate by a positive common denominator $D$ of $R,c_1,\ldots,c_k$ coprime to all $P_i$; these numbers were integral there. The scaled $R,c_i$ are integers. In the integer construction below we use these scaled symbols, and at $p\in T$ we demand congruence to the scaled $R$ modulo $p^{B_p}$, with $B_p\ge1$ and $B_p\ge b_p+v_p(D)$. Define $a_{i,0}=R-c_i$, signed nonzero integers satisfying
\begin{equation}\label{eq-ordinary-a-48-2}
        v_{P_i}(a_{i,0})=1,\qquad v_{P_i}(a_{t,0})=0\quad(t\ne i).
\end{equation}
Let
\begin{equation}
 D_0=\prod_i |a_{i,0}|
             \prod_{i<t}|c_i-c_t|,\qquad
 N_0=8H\,\operatorname{rad}(D_0)\prod_{p\in T}p^{B_p},\qquad
 n_j=N_0(j+1)!.
 \label{eq-ordinary-a-48-3}
\end{equation}
The field $\Q(\mu_{N_0})$ contains every
$\sqrt{|(c_i-c_t)/a_{t,0}|}$. Here is an explicit
verification. For an odd prime $P$, the quadratic
Gauss sum belongs to $\Q(\mu_P)$ and its square
is $(-1/P)P$: its squared absolute value is $P$,
by the usual orthogonality sum $|\sum_{x\bmod P}(x/P)e^{2\pi i x/P}|^2=P$, and complex conjugation
multiplies it by $(-1/P)$. Since $i\in\Q(\mu_{N_0})$,
this puts $\sqrt P$ in that field for each odd
$P\mid D_0$. Also
$\sqrt2=\zeta_8+\zeta_8^{-1}$ lies there.
Factoring the numerator and denominator into prime
powers proves the assertion.

\emph{A uniform large-prime bound for the Kummer curves.}
For an exponent $m$ prime to $p$, distinct residues
$c_i\pmod p$, and units $a_i\pmod p$, consider the
affine curve
\begin{equation}
          T-c_i=a_iX_i^m\quad(1\le i\le k),
          \qquad \prod_i X_i\ne0.
 \label{eq-ordinary-a-48-4}
\end{equation}
It is a smooth geometrically connected cover of
$\mathbb A^1_{\mathbf F_p}\setminus\{c_i\}$ of
degree $m^k$. Indeed, over an algebraic closure,
the classes of $T-c_i$ in
$\overline{\mathbf F}_p(T)^\times/
       (\overline{\mathbf F}_p(T)^\times)^m$
are independent, as their valuations at $c_i$
are the standard basis vectors. The Kummer
pairing \eqref{eq-ordinary-a-47-2} gives degree $m^k$, and the
coordinate derivatives in $X_i$ are units on
the displayed affine curve.

Its smooth projective completion has ramification
index $m$ above each $c_i$ and above infinity,
and no other ramification. At $c_i$, precisely
the corresponding Kummer function has valuation
one; all other functions are units with $m$th
roots in the strict local ring. At infinity,
with parameter $z=1/T$, each function is a
constant times $z^{-1}(1-c_i z)$, so a single
$m$th root of $z$ accounts for the ramification.
The tame Riemann--Hurwitz formula
\cite[Tags~0C1B, 0C1D and~0C1F]{Stacks} consequently gives
\begin{equation}
 2g-2=(k-1)m^k-(k+1)m^{k-1}.
 \label{eq-ordinary-a-48-5}
\end{equation}
The removed fibres contain exactly
$(k+1)m^{k-1}$ geometric points.
The Hasse--Weil bound therefore makes the number
of interior $\mathbf F_p$-points at least
\begin{equation}
 p+1-2g\sqrt p-(k+1)m^{k-1}.
 \label{eq-ordinary-a-48-6}
\end{equation}
For the precise cohomological statement used here,
the trace formula is \cite[(1.5.1)]{Deligne1974},
the absolute values of the eigenvalues in degree
one are \cite[Theorem (1.6)]{Deligne1974},
and that degree has dimension $2g$ by
\cite[Proposition 14.2]{MilneLEC}.

Set
\begin{equation}
             B_k(m)=\bigl((k+1)m^k+3\bigr)^2.
 \label{eq-ordinary-a-48-7}
\end{equation}
For $T_0=(k+1)m^k+3$, \eqref{eq-ordinary-a-48-5} gives
$T_0-2g=2m^k+(k+1)m^{k-1}+1$.
Thus the quadratic
$T^2-2gT+1-(k+1)m^{k-1}$ is positive at $T_0$
and increasing for $T\ge T_0$.
Consequently \eqref{eq-ordinary-a-48-6} is positive whenever
$p>B_k(m)$. An interior residue point lifts
to a point with all $X_i\in\Z_p^\times$:
keep a lift of $T$ fixed and apply simple-root
Hensel lifting to each of the $k$ equations.

\emph{The simultaneous induction.}
We construct nonzero signed integer coefficients $a_{i,j}$
with private valuations $v_{P_i}(a_{i,j})=1$ and
$v_{P_i}(a_{t,j})=0$ for $t\ne i$. Each coefficient
is its initial value times eighth powers of new
primes. At every finite prime $p$ we require a
point
\begin{equation}
 T_p-c_i=a_{i,j}X_{i,p}^{n_j},
       \qquad X_{i,p}\in\Z_p^\times
       \quad(1\le i\le k).
 \label{eq-ordinary-a-48-8}
\end{equation}
Put $V_j(p)=\max_i v_p(a_{i,j})$ and require also
\begin{equation}
 \begin{split}
 v_p\bigl((a_{i,j}+c_i)-(a_{1,j}+c_1)\bigr)
       &\ge H_j(p),\\
 H_j(p)&=V_j(p)+2v_p(2n_{j+1})+j+3,
       \qquad p\le B_k(n_j).
 \end{split}
 \label{eq-ordinary-a-48-9}
\end{equation}
The initial coefficients satisfy both conditions
with $T_p=R$ and all $X_{i,p}=1$.

At stage $j$, write $n=n_j$, $m=n_{j+1}$,
and $a_i=a_{i,j}$. Let $\mathcal T$ consist of
the primes at most $B_k(m)$, the prime divisors
of the $a_i$, and the prime divisors of the
nonzero differences $c_i-c_t$. For $p\in\mathcal T$
put
\begin{equation}
 L_p=V_j(p)+2v_p(2n_{j+2})+j+4,\qquad
 M=\prod_{p\in\mathcal T}p^{L_p}.
 \label{eq-ordinary-a-48-10}
\end{equation}
This set contains all prime divisors of $2m$,
and $2m\mid M$.

Choose a local point \eqref{eq-ordinary-a-48-8}. At $p\mid2m$
choose it with
\begin{equation}
                 X_{i,p}\equiv1\pmod {p^{v_p(2m)}}
                       \quad\text{for every }i.
 \label{eq-ordinary-a-48-11}
\end{equation}
To justify this choice, every such $p$ divides
$2N_0$ or is at most $j+2$, and hence
$p\le B_k(n)$. Set $T_p=a_1+c_1$ and
$X_{1,p}=1$. For $i\ne1$ the quotient
\[
 \frac{T_p-c_i}{a_i}
    =1+\frac{(a_1+c_1)-(a_i+c_i)}{a_i}
\]
differs from one by an element of valuation at
least $2v_p(2m)+j+3$. Applying the strong Hensel inequality at one to its
$n$th root gives a unit root whose difference
from one has valuation at least
$2v_p(2m)+j+3-v_p(n)\ge v_p(2m)$.
This proves \eqref{eq-ordinary-a-48-11}, including at two and at
primes dividing several coefficients.

We now choose fresh primes $q_1,\ldots,q_k$
sequentially. Suppose $q_1,\ldots,q_{i-1}$
have been chosen. Set
\begin{equation}
 b_t=\begin{cases}
          a_tq_t^n,&t<i,\\
          a_t,&t\ge i,
       \end{cases}
 \qquad
 D_{it}=\frac{c_i-c_t}{b_t}\quad(t\ne i).
 \label{eq-ordinary-a-48-12}
\end{equation}
Consider the Galois field
\begin{equation}
 F=\Q(\mu_{2m}),\qquad
 L_i=F\bigl(|D_{it}|^{1/m}:t\ne i\bigr).
 \label{eq-ordinary-a-48-13}
\end{equation}
It contains $m$th roots of the signed $D_{it}$
as well, since an $m$th root of $-1$ lies in $F$.
For each $t\ne i$, the private prime $P_t$
has valuation $-1$ on $|D_{it}|$ and valuation
zero on all other radicands of \eqref{eq-ordinary-a-48-13}.
The numerator differences are $P_t$-units by
\eqref{eq-ordinary-a-48-2}; prior updates use different fresh
primes and do not change these private valuations.
Moreover the squareclass of $|D_{it}|$ is the
fixed squareclass of $|(c_i-c_t)/a_{t,0}|$,
because every update exponent is even.
The square roots of these numbers already lie
in $\Q(\mu_{N_0})\subset F$. Lemma~\ref{lem-ordinary-radicals}
therefore gives
\begin{equation}
                        L_i^{\mathrm{ab}}=F.
 \label{eq-ordinary-a-48-14}
\end{equation}

At each previously selected $q_h$, with $h<i$,
there is a nonzero residue $\rho_{hi}$ satisfying
\begin{equation}
              \rho_{hi}^{\,n}
                    \equiv(c_h-c_i)/a_i\pmod {q_h}.
 \label{eq-ordinary-a-48-15}
\end{equation}
Indeed, the choice of $q_h$ required complete
splitting in the field \eqref{eq-ordinary-a-48-13} for index $h$;
at that time coordinate $i$ had not yet been
updated. That field contains an $m$th root of
$(c_h-c_i)/a_i$, and $n\mid m$.
Now impose on $q_i$ the finite congruences
\begin{equation}
 \begin{aligned}
 q_i&\equiv X_{i,p}\pmod {p^{L_p}}
                         &&(p\in\mathcal T),\\
 q_i&\equiv\rho_{hi}\pmod {q_h}
                         &&(h<i).
 \end{aligned}
 \label{eq-ordinary-a-48-16}
\end{equation}
They specify a unit residue class modulo
$M\prod_{h<i}q_h$. By \eqref{eq-ordinary-a-48-11}, its reduction
modulo $2m$ is one. Each earlier $q_h$ is prime
to $2m$ and to $M$, so its prescribed residue
in the second line imposes no additional
condition modulo $2m$. Applying Lemma~\ref{lem-ordinary-radicals} with
\eqref{eq-ordinary-a-48-14}, choose $q_i$ in this residue class
which splits completely in $L_i$ and is larger
than all primes excluded or previously chosen
and than $n_{j+2}$. There are infinitely many
choices. This completes all $k$ selections.

Define
\begin{equation}
                 a_{i,j+1}=a_iq_i^n,\qquad
                 q_{i,j}=q_i.
 \label{eq-ordinary-a-48-17}
\end{equation}
All the new primes avoid the supports of the
old coefficients and the puncture differences.
The private valuations remain as required,
and the coefficients retain their initial
squareclasses and eighth-power forms.

We verify the new local condition at every prime.
For $p\in\mathcal T$, \eqref{eq-ordinary-a-48-16} gives
$a_iq_i^n+c_i\equiv T_p\pmod {p^{L_p}}$
for every $i$. Thus all their pairwise
differences have valuation at least $L_p$.
Also $v_p(a_iq_i^n)=v_p(a_i)$, since $q_i\ne p$.
Set $T'_p=a_{1,j+1}+c_1$. Each quotient
$(T'_p-c_i)/a_{i,j+1}$ differs from one by
an element of valuation at least
$L_p-V_j(p)>2v_p(m)$. Hensel's estimate gives
an $m$th root in $\Z_p^\times$, proving the
new local condition. Since $V_{j+1}(p)=V_j(p)$
on $\mathcal T$, \eqref{eq-ordinary-a-48-10} is exactly the next
precision bound in \eqref{eq-ordinary-a-48-9} for every
$p\le B_k(m)$.

At a new prime $q_h$, set $X_h=1$ and
$T=c_h+a_hq_h^n$. For $i<h$, the quotient
$(T-c_i)/(a_iq_i^n)$ reduces modulo $q_h$
to $D_{hi}$ from the field used when $q_h$
was chosen, and this residue is an $m$th
power by complete splitting. For $i>h$,
\eqref{eq-ordinary-a-48-15}--\eqref{eq-ordinary-a-48-16} give
$a_iq_i^n\equiv c_h-c_i\pmod {q_h}$,
so the quotient reduces to one. The numerators
and denominators in these quotients are units,
because $q_h$ divides no puncture difference.
As $q_h\nmid m$, all these $m$th roots lift
to $\Z_{q_h}^\times$. This verifies the
simultaneous local point at every new prime.

At every remaining prime the coefficients and
puncture differences are units, the exponent
$m$ is invertible, and the prime exceeds
$B_k(m)$. Equations \eqref{eq-ordinary-a-48-4}--\eqref{eq-ordinary-a-48-7}
give an interior residue point and hence a
unit-coordinate local point. All finite
primes are now covered, completing the induction.

\emph{The limits and the rational-puncture comparison.}
For each $i$, the product
\begin{equation}
                  U_i=a_{i,0}
                         \prod_{j\ge0}q_{i,j}^{\,n_j}
                     \quad\text{in }\widehat{\Q^\times}
 \label{eq-ordinary-a-48-18}
\end{equation}
is defined because the $n_j$ are eventually
divisible by every positive integer. All selected
primes are distinct throughout the construction.
Their valuations in coordinate $i$ are $n_j$,
and their valuations in the other coordinates
are zero. The valuation at every fixed prime
is eventually constant in every coefficient
sequence. Factorial divisibility
annihilates each finite local-unit quotient,
so $a_{i,j}$ converges in $\Q_p^\times$ to
an ordinary nonzero $y_{i,p}$ with
$(U_i)_p=[y_{i,p}]$.
Equation~\eqref{eq-ordinary-a-48-9} shows that
$y_{i,p}+c_i$ is independent of $i$.
Call its common value $x_p$. Then
$x_p-c_i=y_{i,p}\ne0$ for every puncture,
and the local equations hold. At the real place every update uses positive prime powers, so the signs are represented by the chosen anchor $R$.

Every $U_i$ has an infinite set of positive
valuation coordinates at its own selected
primes. The tuple cannot equal a rational
number $r$: that would force the nonzero
rational $r-c_i$ to have these infinitely
many nonzero valuations.

At each $p\in T$ all chosen auxiliary primes are one modulo $p^{B_p}$, by \eqref{eq-ordinary-a-48-11} and \eqref{eq-ordinary-a-48-16}, since $p^{B_p}\mid N_0$. Thus $a_{i,j}\equiv a_{i,0}\bmod p^{B_p}$ at every stage. The limit satisfies $x_p\equiv R\bmod p^{B_p}$ in the scaled coordinate. Undo the scaling by $D$: take the point $x_p/D$ and divide each $U_i$ by $[D]$. Then every prescribed $O_p$ is reached. The correspondence $D(t-c_i)=Dt-Dc_i$ verifies all ordinary localizations, including at divisors of $D$. Only finitely many valuations change. Every added exponent $n_j$ is divisible by $H$, and $n_j/H$ is eventually divisible by every fixed positive integer. Dividing all exponents by $H$ in the convergent product therefore gives an actual $H$th root of $U_i/[R-c_i]$ in the full completion, with $R,c_i$ now unscaled.

All fibres of admissible prime choices in the recursion are infinite. Run it on a binary tree, with one coefficient tuple per vertex and two successor tuples. Process vertices by depth, allowing each new prime also to avoid the finitely many primes already used anywhere in the tree and the prime divisors of $D$. This leaves every existence argument unchanged. Each infinite branch gives the tuple just proved. Two branches separating at a vertex have distinct valuations at the first private prime of either successor; that prime never occurs on the other branch. For each fixed exponent $m$, all factors beyond a depth depending only on $m$ are $m$th powers on every branch. The resulting injection of the binary sequence space into the product of completions is continuous. Its domain is compact and its target Hausdorff, so it is a homeomorphism onto its image.
\end{proof}

\section{Ordinary matching after a finite geometric test}
\label{sec-sel-joint}
Write $\Pi_U=\pi_1(U)$, $\Delta_U=\pi_1(U_{\bar\Q})$ and $D=\overline{[\Delta_U,\Delta_U]}$. Set $E_{\mathrm{ab}}=\Pi_U/D$. For $N\subset\Delta_U$ closed and normal in $\Pi_U$, with $Q=\Delta_U/N$ finite, put $E_Q=\Pi_U/N$ and $E_{Q^{\rm ab}}=E_Q/[Q,Q]$. The joint quotient fits into a cartesian square:
\begin{equation}\label{eq-ordinary-joint-intro}
 E_{\mathrm{joint}}=\Pi_U/(N\cap D)
   =E_Q\times_{E_{Q^{\mathrm{ab}}}}E_{\mathrm{ab}}.
\end{equation}
Indeed the geometric fibre product is the image of $\Delta_U$: lift the $Q$-coordinate, then correct its abelianization with an element of $N$. Such a correction exists because the elements of $\Delta_U$ mapping into $[Q,Q]$ form $ND$, by lifting finite products of commutators in $Q$. The kernel is $N\cap D$, and the same computation on each arithmetic coset proves the formula. Compactness makes the identification topological.

\begin{theorem}[An arbitrarily prescribed finite quotient]\label{thm-ordinary-finite-quotient}
For each such $Q$ there are $N_0>0$ and pairwise distinct primes $q_j,r_j>3$ such that
\begin{equation}\label{eq-ordinary-quotient-products}
 n_j=N_0(j+4)!,\qquad A=3\prod_{j\ge0}q_j^{n_j},\quad
 B=-2\prod_{j\ge0}r_j^{n_j}.
\end{equation}
There is a continuous section of $E_{\mathrm{joint}}$ with these completed coordinates and with $E_Q$-component $s_3$. At each finite prime its full joint localization is geometrically conjugate to the image of an ordinary local point. Its real localization is the image of $3$. It has infinitely supported abelian coordinates and lies outside all global point and cusp images. Both the pair and the section can depend on $Q$.
\end{theorem}
A finite collection of tests can be combined into one finite geometric image. Local conjugacy in a fibre product requires simultaneous conjugators, which accounts for the pointed component in the proof.

\begin{proof}[Proof of Theorem~\ref{thm-ordinary-finite-quotient}]
We retain the full abelianization and the local conjugacies in the
same arithmetic quotient.  We first prove the extra field-intersection
calculation required to impose a finite cover in the prime recursion.
Write $T=\Delta_U^{\mathrm{ab}}=\widehat\Z(1)^2$ throughout this proof.

\emph{A uniform intersection calculation.}
Let $F/\Q$ be a fixed finite Galois extension and set $M=[F:\Q]$.
Choose $C$ divisible by $24$ and $4M$.  For $d_0=3$ or $-2$, put
\begin{equation}
 K_{d_0}=F\bigl(\mu_{4M},d_0^{1/(4M)}\bigr).
\label{eq-ordinary-a-72-3}
\end{equation}
These are fixed finite Galois fields.  Choose $f_{d_0}$ with
$K_{d_0}^{\rm ab}\subset\Q(\mu_{f_{d_0}})$, for example the least
such positive integer.  Existence is precisely the finite-extension
case of the Kronecker--Weber theorem
\cite[I, Theorem 4.16, pp.~49--50]{MilneCFT}.
For every $n$ divisible by $24,4M,f_3,f_{-2}$ and every positive
rational $w$ of valuation zero at two and three, set
\[
 d=d_0w^C,\qquad L=\Q(\mu_n,d^{1/n}).
\]
Then
\begin{equation}
                         (FL)^{\rm ab}=\Q(\mu_n).
\label{eq-ordinary-a-72-4}
\end{equation}
Here the superscript denotes the fixed field of the closed
commutator subgroup of the finite Galois group over $\Q$.

Indeed, the radical computation in Proposition~\ref{prop-sel-infinite} applies without change to
the $C$th-power factor: its valuation at three or two is still one,
and $8\mid C$.  Thus
$N_L=\operatorname{Gal}(L/\Q(\mu_n))=\langle\sigma\rangle$
has order $n/2$, with $\sigma(d^{1/n})=\zeta_n^2d^{1/n}$.
In $G=\operatorname{Gal}(FL/\Q)$ the subgroup
$N_F=\operatorname{Gal}(FL/F\Q(\mu_n))$ embeds in $N_L$ with
index dividing $M$.  Hence $MN_L\subset N_F$.
Complex conjugation acts by inversion on $N_F$, so
\begin{equation}
                 2MN_L\subset2N_F\subset[G,G].
\label{eq-ordinary-a-72-5}
\end{equation}
The fixed field of $2MN_L$ in $L$ is exactly
$\Q(\mu_n,d^{1/(4M)})$, since $4M\mid n$.
The subgroup in \eqref{eq-ordinary-a-72-5} fixes $F$, so its fixed field in $FL$ is
\[
 F\Q(\mu_n,d^{1/(4M)})
   =F\Q(\mu_n,d_0^{1/(4M)})\subset K_{d_0}\Q(\mu_n).
\]
For any finite Galois field $K$ and finite abelian field $T$ over
$\Q$, restriction identifies $\operatorname{Gal}(KT/\Q)$ with the
fibre product over $\operatorname{Gal}(K\cap T/\Q)$.
Every element of $\operatorname{Gal}(K/\Q)$ has a lift to this
fibre product.  Commutators are consequently exactly the subgroup
$[\operatorname{Gal}(K/\Q),\operatorname{Gal}(K/\Q)]\times\{1\}$.
It follows that $(KT)^{\rm ab}=K^{\rm ab}T$.
Apply this with $K=K_{d_0}$ and $T=\Q(\mu_n)$; the conductor
choice proves \eqref{eq-ordinary-a-72-4}.

Consequently, for every modulus $m$ divisible by $n$, every unit
class $u\pmod m$ with $u\equiv1\pmod n$ contains infinitely many
primes splitting completely in both $F$ and $L$.
The intersection $(FL)\cap\Q(\mu_m)$ is $\Q(\mu_n)$
by \eqref{eq-ordinary-a-72-4}, so the pair $(1,u)$ is an element of the Galois
fibre product.  Chebotarev, in the form used in Proposition~\ref{prop-sel-infinite},
supplies these primes and permits any fixed finite set to be omitted.

\emph{The pointed finite cover and its boundary fields.}
The subgroup $N s_3(G_\Q)\subset \Pi_U$ defines a connected finite
etale cover $f:Y\to U$ of degree $q=|Q|$, with a rational point
$y_0$ above $3$.  Geometrically it is the regular $Q$-cover.
Let $\overline Y\to\mathbf P^1$ be its normalization compactification.
Choose a finite Galois field $F$ over which all points above zero
and one, all their tangent leading coefficients, and the geometric
deck transformations are defined.  Enlarge $F$ to contain
$\mu_q$, and the required roots described next.
At a point above zero of ramification index $e$ write in its
completed local ring
\begin{equation}
                   t=d z^e(1+z h(z)),
\label{eq-ordinary-a-72-6}
\end{equation}
and use $1-t$ at a point above one.  Adjoin $e$th roots of $d$
at every such point, and $q$th roots of $3$ and $-2$.
This requires only finitely many algebraic numbers.

Choose an integer $\Delta$ divisible by $6q$ and by the finitely
many primes needed for good models of this cover, its boundary,
and these local parameters.  Outside $\Delta$ the boundary is
finite etale, all indicated units are integral, and all $e$ are
invertible.  The power series $1+zh(z)$ then has a unique $e$th
root of constant term one over each completed local ring.
The change of parameter $z\mapsto z(1+zh(z))^{1/e}$ has unit
linear coefficient.  Hensel's lemma proves the following precise
property: at a prime $p\nmid\Delta$ split in $F$, every sufficiently
small nonzero $e$th-power value of $t$ is reached by every branch
above zero, with all $e$ root choices rational over $\Q_p$.
The analogous statement holds for $1-t$ above one.
With the displayed good integral parameters, positive valuation
already suffices.  Thus the entire fibre of $Y$ splits over the
values used below, not merely one unspecified branch.

Now set $M=[F:\Q]$ and choose $C$ divisible by $24,4M,q$.
Take $N_0$ divisible by $C,\Delta,f_3,f_{-2}$, with the conductors
from \eqref{eq-ordinary-a-72-3}.  These choices fix the exponents in \eqref{eq-ordinary-quotient-products}.

\emph{The distinguished component and a bound for its good fibres.}
Let $e=\exp(Q^{\rm ab})$, so $e\mid C$.
For coefficients $a=3u^C$, $b=-2v^C$ with positive rational $u,v$
and for $e\mid n$, consider
\begin{equation}
 F_{a,b,n}:aX^n+bY^n=1,\quad XY\ne0,
       \qquad t=aX^n,
\label{eq-ordinary-a-72-7}
\end{equation}
and its fibre product with $Y\to U$.
Its largest common geometric quotient is exactly $Q^{\rm ab}$:
the Kummer group is $T/nT$, and the map from $Q$ to any common
quotient is abelian; conversely $e\mid n$ makes $Q^{\rm ab}$ a
quotient of $T/nT$.
Since $a/3$ and $b/(-2)$ are rational $e$th powers, the component
corresponding to the point-$3$ framing of this common quotient is
defined over $\Q$.  Denote it by $W_{a,b,n}$.
More explicitly, its geometric group is
\begin{equation}
                 Q\mathop{\times}_{Q^{\rm ab}}T/nT.
\label{eq-ordinary-a-72-8}
\end{equation}
The two common $e$-power coordinates are obtained from
$(a/3)^{1/e}X^{n/e}$ and $(b/(-2))^{1/e}Y^{n/e}$.
Their rational prefactors specify the framing.  More explicitly, let
$Z_Q=Y/[Q,Q]$ be the pointed common abelian cover.  The displayed
coordinates define a $\Q$-morphism from $F_{a,b,n}$ to the pointed
$e$-Kummer cover, and its quotient gives $F_{a,b,n}\to Z_Q$.  Then
$W_{a,b,n}=Y\times_{Z_Q}F_{a,b,n}$.  This fibre product is
geometrically connected because $Z_Q$ is the largest common geometric
quotient.  At $(a,b)=(3,-2)$ it contains $(y_0,1,1)$.
Thus every component and its framing are specified by morphisms.

The degree $d$ of this geometrically connected component is at most
$D=qn^2$.  Its only branch values are zero, one, and infinity.
Riemann--Hurwitz gives $2g\le d+2$, and its boundary has at most
$3d$ geometric points.  At primes outside $\Delta nab$ its smooth
projective completion has good reduction with the same geometric
group and boundary data.  To justify this last comparison, apply
the prime-to-$p$ specialization of the smooth pair
$(\mathbf P^1,\{0,1,\infty\})$:
\cite[Expos\'e XIII, Corollary 2.9 and \S2.10; proof of
Corollary~2.12, original pp.~389--394]{SGA1}.
Here $p\nmid qn$, so \eqref{eq-ordinary-a-72-8} has order prime to $p$.
The Kummer twists by $p$-adic units extend etale over the base;
the comparison preserves the component and its inertia groups.
Equivalently, the tame local normalization of \eqref{eq-ordinary-a-72-6} supplies
the same smooth compactification after taking the fibre product.

The Hasse--Weil estimate used in Proposition~\ref{prop-sel-infinite} now gives an interior point
whenever
\begin{equation}
 p>B_Q(n):=(4qn^2+10)^2.
\label{eq-ordinary-a-72-9}
\end{equation}
Indeed its lower bound is
$p+1-(D+2)\sqrt p-3D$.
At $\sqrt p=4D+10$ this expression is
$12D^2+59D+81>0$, and it increases thereafter.
An interior point lifts to $\Q_p$, with both Kummer coordinates
units, by smooth Hensel lifting.  This proves the required uniform
large-prime assertion for the distinguished component.

\emph{The recursion with local component matching.}
We construct positive-support coefficients
\begin{equation}
 a_j=3u_j^C>0,\qquad b_j=-2v_j^C<0,
 \quad u_j,v_j\in\Z_{>0},\quad \gcd(a_j,b_j)=1,
\label{eq-ordinary-a-72-10}
\end{equation}
with $u_jv_j$ prime to six, and put $W_j=W_{a_j,b_j,n_j}$.
For every finite prime, $W_j$ has a point with $X,Y\in\Z_p^\times$.
At every $p\le B_Q(n_j)$ and every $p\mid\Delta$ we additionally
retain a point on this same component with
\begin{equation}
 t=a_j,\quad X=1,\quad
 Y\equiv1\pmod {p^{v_p(n_{j+1})}},\qquad
 v_p(a_j+b_j-1)\ge V_j(p)+2v_p(n_{j+1})+j+3,
\label{eq-ordinary-a-72-11}
\end{equation}
where $V_j(p)=\max(v_p(a_j),v_p(b_j))$.
Start with $a_0=3,b_0=-2$ and $(y_0,1,1)$ at every place.

At stage $j$, write $n=n_j$, $m=n_{j+1}$ and let $S$ consist
of the primes at most $B_Q(m)$, those dividing $\Delta$, and all
prime divisors of $a_jb_j$.
For $p\in S$ choose an old unit-coordinate point
$(y_p,\xi_p,\eta_p)\in W_j(\Q_p)$, with
$f(y_p)=a_j\xi_p^n$.
At $p\mid m$ use the point in \eqref{eq-ordinary-a-72-11}.
Such a prime is at most $B_Q(n)$: it divides $N_0$ or is at most
$j+5$.  Thus
\begin{equation}
                   \xi_p\equiv\eta_p\equiv1
                          \pmod {p^{v_p(m)}}\quad(p\mid m).
\label{eq-ordinary-a-72-12}
\end{equation}

Choose precision integers $L_p$ as large as needed, initially with
\begin{equation}
 L_p\ge V_j(p)+2v_p(n_{j+2})+j+4.
\label{eq-ordinary-a-72-13}
\end{equation}
There is also a finite, explicit local requirement on $L_p$:
the new point constructed below must continue the chosen old
component.  We specify why this can always be imposed before
choosing either new prime.  For unit variables $Q_p,R_p$ tending
to $\xi_p,\eta_p$, the value $a_jQ_p^n$ tends to $f(y_p)$.
Since $Y\to U$ is etale at $y_p$, it has a unique local analytic
inverse on a sufficiently small ball about this value.
The normalized polynomial
\begin{equation}
 Z^m-\frac{1-a_jQ_p^n}{b_jR_p^n}
\label{eq-ordinary-a-72-14}
\end{equation}
has error at $Z=1$ of valuation at least $L_p-v_p(b_j)$ when
$Q_p\equiv\xi_p$, $R_p\equiv\eta_p\pmod {p^{L_p}}$.
By \eqref{eq-ordinary-a-72-13} it has a root $Z_p$ with
$v_p(Z_p-1)\ge L_p-v_p(b_j)-v_p(m)$.
This estimate tends to infinity with $L_p$.
Writing $k=m/n$, the point
\begin{equation}
 \bigl(y'_p,Q_p,R_pZ_p^k\bigr),\qquad
                         f(y'_p)=a_jQ_p^n,
\label{eq-ordinary-a-72-15}
\end{equation}
is therefore arbitrarily close to
$(y_p,\xi_p,\eta_p)$ in the old fibre product.
The chosen geometric component $W_j$ is an open-and-closed
subscheme of that product, so \eqref{eq-ordinary-a-72-15} belongs to it for all
sufficiently large $L_p$.
This is a finite Hensel condition on the fixed old point and
local equations.  Increasing $L_p$ until the corresponding
Jacobian and root-separation inequalities hold is a terminating
choice.  It also gives
$Z_p\equiv1\pmod {p^{v_p(n_{j+2})}}$ by \eqref{eq-ordinary-a-72-13}.
This argument includes $p\mid e$: the finite etale common-cover
branches are separated by taking a sufficiently small ball;
no reduction modulo $p$ is used to distinguish those branches.

Put $P=\prod_{p\in S}p^{L_p}$.
It is divisible by $m$.
Using \eqref{eq-ordinary-a-72-4}, choose a fresh prime $q_j$ above every prime in
$S$ and above $n_{j+2}$ such that
\begin{equation}
 q_j\equiv\xi_p\pmod {p^{L_p}}\ (p\in S),\qquad
 q_j\text{ splits in }F\Q(\mu_n,b_j^{1/n}).
\label{eq-ordinary-a-72-16}
\end{equation}
The CRT class is one modulo $m$ by \eqref{eq-ordinary-a-72-12}, hence one modulo
$n$, as required by the proved intersection lemma.
At $q_j$ choose a unit $z$ with
$b_jz^n=1-a_jq_j^n$; complete splitting and simple-root Hensel
lifting give it exactly at a split prime.
Choose a second fresh prime $r_j>q_j$, again by \eqref{eq-ordinary-a-72-4}, with
\begin{equation}
 \begin{split}
 r_j&\equiv\eta_p\pmod {p^{L_p}}\quad(p\in S),\\
 r_j&\equiv z\pmod {q_j},\\
 r_j&\text{ splits in }
        F\Q(\mu_m,(a_jq_j^n)^{1/m}).
 \end{split}
\label{eq-ordinary-a-72-17}
\end{equation}
The new positive radicand is still $3$ times a $C$th power,
because $C\mid n$.  All hypotheses of the uniform field lemma
hold.  Define $a_{j+1}=a_jq_j^n$ and $b_{j+1}=b_jr_j^n$.

There is a morphism of covers
\begin{equation}
 W_{j+1}\longrightarrow W_j,\qquad
        (y,X,Y)\longmapsto(y,q_jX^{m/n},r_jY^{m/n}).
\label{eq-ordinary-a-72-18}
\end{equation}
Define $W_{j+1}$ as the component mapping to $W_j$.
It is unique, since the common geometric quotient is the same
$Q^{\rm ab}$ at both exponents; the map on component labels is
the identity under the rational prefactors in \eqref{eq-ordinary-a-72-8}.
It is defined over $\Q$.  In terms of the preceding fibre product,
the equality of the common coordinates follows from
$(a_{j+1}/3)^{1/e}=(a_j/3)^{1/e}q_j^{n/e}$
and the analogous identity for $b$ and $r_j$.

For $p\in S$, apply \eqref{eq-ordinary-a-72-14}--\eqref{eq-ordinary-a-72-15} with
$Q_p=q_j,R_p=r_j$.  They give a point
$(y'_p,1,Z_p)\in W_{j+1}(\Q_p)$ with
$f(y'_p)=a_{j+1}$.  The component assertion follows from
\eqref{eq-ordinary-a-72-18} and the already verified membership of \eqref{eq-ordinary-a-72-15}.
The coefficient sum error has valuation at least $L_p$, and
$V_{j+1}(p)=V_j(p)$, so \eqref{eq-ordinary-a-72-11} holds at the next stage.

At $p=q_j$, the new Fermat equation has a unit solution with
$X=1$, by the congruence involving $z$ and simple-root Hensel
lifting.  Its value $t=a_jq_j^n$ has positive valuation and is
an $e_0$th power for every zero-boundary ramification index
$e_0$: $e_0\mid q\mid C,n$ and $3^{1/q}\in F\subset\Q_{q_j}$.
Here the last inclusion means a chosen split completion.
Thus the entire $Y$-fibre at this value is rational by \eqref{eq-ordinary-a-72-6}.
Every common $Q^{\rm ab}$ branch is available, so one of these
rational lifts lies with the chosen Fermat point in $W_{j+1}$.

At $p=r_j$, take $Y=1$ in the new Fermat equation.
Its unit $X$ exists by the splitting in \eqref{eq-ordinary-a-72-17}.
Now $t=1-b_jr_j^n$, and $1-t$ is an $e_1$th power of positive
valuation for every one-boundary index, using $(-2)^{1/q}\in F$.
Again the whole $Y$-fibre splits, so a lift in the designated
component exists.  At every other prime the coefficients and
$\Delta m$ are units and $p>B_Q(m)$, so \eqref{eq-ordinary-a-72-9} supplies a
unit-coordinate point of that component.
This proves all local invariants and completes the induction.

\emph{The full quotient section and all its local conjugacies.}
The products in \eqref{eq-ordinary-quotient-products} converge as in the convergence step of Proposition~\ref{prop-sel-infinite}.
The divided products with exponents $n_j/C$ converge as well;
hence $A/3$ and $B/(-2)$ are $C$th powers.
Their relative Kummer cocycles can therefore be chosen pointwise
in $CT\subset\ker(T\to Q^{\rm ab})$.  Concretely, fix compatible
roots of each selected positive prime and use the literal sums
$\sum_j n_j\kappa(q_j)$ and $\sum_j n_j\kappa(r_j)$.
For every finite coefficient modulus their tails are identically zero,
so these are uniformly convergent sums of continuous cocycles.
The exact fibre-product map in \eqref{eq-ordinary-joint-intro} identifies
\begin{equation}
 E_{\mathrm{joint}}=E_Q\mathop{\times}_{E_{Q^{\rm ab}}}E_{\mathrm{ab}}.
\label{eq-ordinary-a-72-19}
\end{equation}
Combining these abelian cocycles with $s_3$ in $E_Q$
defines the asserted continuous section $\tau$.

At exponent $n_j$, its finite geometric quotient is \eqref{eq-ordinary-a-72-8},
and the finite cover associated to this section is precisely
$W_j$.  This can be checked on the common coordinates displayed
after \eqref{eq-ordinary-a-72-8}: the rational $e$th roots are the same ones used
to form the pointwise $CT$-valued cocycles.
Under an update the additional Kummer cocycles are
$n_j\kappa(q_j)$ and $n_j\kappa(r_j)$, which reduce to zero
at exponent $n_j$.  Thus the sections and their covers are
compatible by the morphisms \eqref{eq-ordinary-a-72-18}, including their framing.

For a fixed finite prime $p$, the ordinary limits of $a_j,b_j$
are nonzero numbers $x_p,y_p$ with $x_p+y_p=1$, by \eqref{eq-ordinary-a-72-11}.
For each $j$ choose any of the proved unit-coordinate points on
$W_j(\Q_p)$ and let its image be $t_j=a_jX_j^{n_j}$.
The powers $X_j^{n_j}$ tend to one uniformly for
$X_j\in\Z_p^\times$, since $n_j$ eventually annihilates every
finite unit quotient.  Hence $t_j\to x_p$.
For every fixed $i$, \eqref{eq-ordinary-a-72-18} gives lifts of all $t_j$, $j\ge i$,
to $W_i(\Q_p)$.  The image of this finite cover on local points
is closed inside $U(\Q_p)$: use compactness of its projective
compactification and the fact that the limiting value $x_p$ is
away from the three boundary points.  Therefore $x_p$ itself
lifts to every $W_i(\Q_p)$.

A fixed sheet in this pulled-back cover is exactly a geometric
conjugacy between the point section and $\tau$ in the corresponding
finite geometric quotient.  The inverse images of these conjugator
sets in the compact geometric group of $E_{\mathrm{joint}}$ are nonempty,
closed, and nested.  Their intersection gives one conjugator for
the whole arithmetic section, because the quotients at $n_i$
are cofinal in its abelian factor.  This proves the asserted
joint local matching in \eqref{eq-ordinary-joint-intro}, not only matching in its two
projections separately.

At the real place choose positive compatible roots for the divided
products.  Their Kummer cocycles vanish on complex conjugation,
so $\tau$ has the real image of $s_3$.
At a point both coordinates have finite support. At the cusp zero the second coordinate is one, and at one the first coordinate is one. At infinity the class of $t/(t-1)=-A/B$ is one. The two disjoint infinite supports rule out each possibility.
\end{proof}

\section{The full congruence quotient and the ordinary abelian data}
\label{sec-sel-congruence}
Write $\Pi=\pi_1(U)$, $\Delta=\pi_1(U_{\overline{\Q}})$, and let $H$ be the geometric image on the product of the integral Legendre Tate modules. Let $C$ be the kernel of $\Delta\to H$ and $T=\Delta^{\rm ab}=\widehat\Z(1)^2$ in the coordinates $(t,1-t)$. The Fermat congruence classification belongs to the classical theory: Mason proves that the simultaneous power covers are congruence exactly at exponents dividing eight, and bounds the level of a lattice subgroup of the projective level-two group that is normal in the full projective modular group \cite[Theorems 7 and 10]{Mason1969}. We need the actual two meridian characters and the induced arithmetic fibre product.

\begin{proposition}[Marked congruence and abelian intersection]\label{prop-legendre-congruence-abelianization}
The induced quotient of arithmetic modules is
\[
 T\longrightarrow H^{\rm ab}=(\Z/8(1))^2\oplus\Z/3(1),
 \qquad (x,y)\longmapsto(x\bmod 8,y\bmod8,x+y\bmod3).
\]
The image of $C$ in $T$ is the kernel of this map. Write $E_H=\Pi/C$, $E_1=\Pi/[\Delta,\Delta]$ and $E_{H^{\rm ab}}=E_H/[H,H]$, using closed commutators. Then
\[
 \Pi/(C\cap[\Delta,\Delta])=E_H\times_{E_{H^{\rm ab}}}E_1.
\]
Given $R\in U(\Q)$ and global completed classes $A,B$, this joined quotient admits a section with abelian classes $(A,B)$ and with the full congruence section of $R$ precisely when $A/[R]$ and $B/[1-R]$ are trivial modulo eighth powers and $AB/[R(1-R)]$ is trivial modulo cubes.
\end{proposition}
\begin{proof}
The Legendre curve is the double cover of the line branched at $0,1,t,\infty$. The arcs joining the moving branch point to $0$ and $1$ lift to the two simple vanishing cycles of a torus with intersection number one. A positive meridian moving $t$ around either fixed branch point is the square of the half-twist exchanging them. The lifted half-twist is the positive Dehn twist about that vanishing cycle, acting on first homology by its intersection transvection. In an oriented basis the two positive meridians therefore act by $x=U(2)$ and $y=L(-2)$ (in either order after a simultaneous basis change), where $U,L$ are the upper and lower elementary matrices. Comparison over $\mathbf C$ gives their profinite closure. Profinite powers produce $U(2z),L(2z)$ for $z\in\widehat\Z$, including idempotents supported at individual primes. The odd factors are $\operatorname{SL}_2(\Z_\ell)$ by row reduction. At two the factor is
\[
 H_2=\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\operatorname{SL}_2(\Z_2):
           a,d\equiv1\bmod4,\quad b,c\equiv0\bmod2\right\}.
\]
The generators have this form, and Gaussian elimination and the identity
$\operatorname{diag}(a,a^{-1})=U(2)L((a-1)/2)U(-2/a)L(-a(a-1)/2)$ give the converse. Thus $H$ is the product of these factors.

In $H_2$ the commutator $z=[x,y]$ is $\left(\begin{smallmatrix}13&8\\8&5\end{smallmatrix}\right)$. Modulo 16 it is central of order four, and $z^2=9I$ in that reduction. The group has order $4\cdot8^2=256$ there: its order modulo four is four, and the next two successive determinant-one kernels each have the three trace-zero binary coordinates. Consequently the mod-16 abelianization has order 64 and is generated by the two elements of exponent dividing eight. It equals $(\Z/8)^2$. With $K_j$ the principal level-$2^j$ subgroup, the matrices $z^4,[x,z],[y,z]$ lie in $K_4$ and their $(g-I)/16$ modulo two are respectively $I,I+e_{12},I+e_{21}$. These follow by direct multiplication and span the trace-zero matrices in characteristic two. Squaring $I+2^jD$ for $j\ge4$ preserves its leading term in the next layer. Products of successive powers therefore approximate every element of $K_4$ by commutators to every precision. The derived subgroup is closed, so $K_4$ makes no further abelian contribution.

For $\ell\ge5$, the commutator $[\operatorname{diag}(u,u^{-1}),U(z)]=U((u^2-1)z)$ and its lower counterpart generate both elementary groups by taking $u^2-1$ a unit. At three use $u=2$, obtaining the two elementary groups with arguments in $3\Z_3$. For $a\equiv1\bmod3$ the identity $\operatorname{diag}(a,a^{-1})=U(1)L(a-1)U(-1/a)L(-a(a-1))$ maps trivially to the abelianization. Gaussian elimination then kills the entire level-three kernel. In $\operatorname{SL}_2(\mathbf F_3)$ the eight matrices $\{\pm I\}$ and the six trace-zero matrices form the normal quaternion group. Its quotient is cyclic of order three. The commutator of $U(1),L(1)$ has order four and its conjugates generate this quaternion group, as multiplication in the $24$-element group verifies. The two meridians are conjugate by $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and their common image generates the cubic quotient. This explains the plus sign. The two order-eight coordinates may be ordered by the labels $0,1$. The map is equivariant for $G_\Q$, whose action on these meridians in the abelianization is the cyclotomic action. This proves the marked module formula.

The image of $[\Delta,\Delta]$ in $H$ equals $[H,H]$, by compactness and by lifting each commutator. If a lift in $\Delta$ of $t\in T$ maps to $[H,H]$, correct it by an element of $[\Delta,\Delta]$ to put it in $C$. Thus the image of $C$ is precisely the asserted kernel. Lifting the $E_H$ coordinate and correcting its $T$ coordinate by $C$ likewise proves surjectivity onto the arithmetic fibre product, whose defining map has kernel $C\cap[\Delta,\Delta]$. A continuous bijection of compact Hausdorff groups is a topological isomorphism. Relative to the rational point $R$, a section of $E_1$ with classes $A,B$ agrees in $H^1(G_\Q,H^{\rm ab})$ with the congruence point section exactly under the three Kummer tests displayed in the proposition. Lift an element giving their conjugation in $H^{\rm ab}$ to $T$. After this adjustment their cocycles agree literally and the fibre product pairs the two sections. Necessity follows by projection.
\end{proof}

As a check, the kernel in $T$ has generators $(24,0),(0,24),(8,-8)$ after a compatible generator of the Tate twists is chosen. Thus the cyclic cover $w^n=t^a(1-t)^b$ is congruence precisely when $n\mid24a,24b,8(a-b)$. Applying this to both coordinate covers gives Mason's exponent-eight criterion. The small modular pullbacks themselves are classical: for odd $N$, the Chinese remainder theorem gives $\overline{\Gamma(2)}\cap\overline{\Gamma(N)}=\overline{\Gamma(2N)}$ in the projective modular group (the central sign at odd $N$ leaves reduction at two unchanged). The component is $X(2N)$, and at level four the map is $X(4)\to X(2)$ since $\Gamma(4)\subset\Gamma(2)$. These identifications describe geometric covers.

\begin{theorem}[Prescribed congruence sections with infinitely many local failures]\label{thm-sel-full-congruence}
Given any finite local neighbourhoods and real component on the tripod as in Theorem~\ref{thm-ordinary-punctures}, there is a rational $R$ in those neighbourhoods and a Cantor family of everywhere ordinary nonpoint abelian pairs in them. Each pair admits a global section of $\Pi/(C\cap[\Delta,\Delta])$ with these abelian classes and with the full congruence image of $s_R$. Every such section fails to be the image of a local point or cusp at infinitely many finite primes. One may additionally prescribe any integer $M\ge1$ and require the pair to agree globally with $([R],[1-R])$ modulo $M$th powers.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm-ordinary-punctures} with exponent $\operatorname{lcm}(24,M)$, replacing the signed coordinate $x-1$ by $1-x$. Its simultaneous powers imply all three conditions of Proposition~\ref{prop-legendre-congruence-abelianization}. Fix any of the resulting sections. At every private support prime of the first coordinate the local ordinary parameter $t$ has nonzero integral valuation and $1-t$ has valuation zero. Thus $v_q(t)>0$. The same reasoning with the two coordinates interchanged applies to the other private primes. Exclude two and the finite bad primes of $E_R$. At every remaining such prime the ordinary Legendre curve has unit $c_4=16(t^2-t+1)$ and discriminant of positive valuation, hence potentially multiplicative reduction and nontrivial inertia on every prime-to-$q$ Tate module. The chosen congruence image $E_R$ is unramified there. Any other ordinary centre giving these full abelian classes must equal $t$ by injectivity of ordinary local multiplicative Kummer classes. A cuspidal image is also impossible: after a finite extension its Tate representation is triangular with diagonal $1,\chi_\ell$; the trace at a good Frobenius there would be $1+q^f$, violating the Hasse bound $2q^{f/2}$ for $E_R$. This reasoning depends only on the prescribed projections. There are infinitely many such primes for every pair in the family. 
\end{proof}

\section{The common field and the obstruction to adding a puncture}
\label{sec-sel-puncture}
In the prime construction for a finite quotient, completely split radical fibres suffice. When adding a puncture to a general cover, a residue point requires just one fixed root tuple. The abelian field contained in every such root field gives the precise ray restriction. We give the field computation and apply the resulting reciprocity criterion. Schinzel's abelian-radical criterion describes abelian radical monomials in the splitting field \cite[Corollary 2.21 and Theorem 2.22]{Palenstijn2014}. Intersecting all embedded factors is a further operation.
Fix an algebraic closure of $\Q$ in $\mathbb C$.  For nonzero rational
numbers $D_1,\ldots,D_k$ and an integer $n\ge2$, put
\begin{equation}\label{eq-puncture-root-algebra}
 \mathcal E_n=\Q[Z_1^{\pm1},\ldots,Z_k^{\pm1}]/(Z_i^n-D_i)_i,
 \qquad
 \Omega_n=\{(z_i)_i:z_i^n=D_i\text{ for every }i\}.
\end{equation}
The algebra is finite and etale.  Its field factors correspond to
Galois orbits in $\Omega_n$; a chosen tuple gives the actual embedded
field $\Q(z_1,\ldots,z_k)$.

\begin{definition}[Common abelian field]\label{def-puncture-common-field}
Let $B_n$ be the largest abelian extension of $\Q$ contained in every
field $\Q(z_1,\ldots,z_k)$ with $(z_i)_i\in\Omega_n$.  A
\emph{common character} is a character of
$\Gal(B_n/\Q)$ with values in $\Q/\Z$.
\end{definition}
An abelian extension is normal, so the definition is independent of
which embedding is chosen for each field factor.  All inclusions below
are inside the fixed algebraic closure.  They therefore give actual
inclusions into every factor, rather than only abstract isomorphisms.
Write
\begin{equation}\label{eq-puncture-signed-valuations}
 D_i=(-1)^{\delta_i}\prod_{P\in\mathcal P}P^{w_{iP}},
 \qquad \delta_i\in\{0,1\},\qquad W=(w_{iP}),
\end{equation}
where $\mathcal P$ is a finite set of rational primes containing the
support of every $D_i$.  The entries of $W$ may be negative.
For $b\in\Q^\times$, the quadratic character $\chi_b$ takes values
$0,1/2$ and cuts out $\Q(\sqrt b)$.

For an even exponent $n=2m$, the signed valuation data define
\begin{equation}\label{eq-puncture-relation-module}
 \mathcal R_m=\ker\bigl(W^{\mathsf t}:(\Z/m)^k
                  \longrightarrow(\Z/m)^{\mathcal P}\bigr).
\end{equation}
and, for $t\in\mathcal R_m$ represented by $0\le t_i<m$,
\begin{equation}\label{eq-puncture-relation-radical}
 r_t=\prod_P P^{\frac1m\sum_i t_iw_{iP}}>0,
 \qquad \delta_t=\sum_i t_i\delta_i\pmod2,
 \qquad \prod_iD_i^{t_i}=(-1)^{\delta_t}r_t^m.
\end{equation}
The positive rational number $r_t$ is well defined for these representatives.
The following theorem gives the whole tower, including a finite
bound whenever the tower stops.

\begin{theorem}[Exact recursion and stabilization]
\label{thm-puncture-dyadic-recursion}
For the radicands in \eqref{eq-puncture-signed-valuations}, put
$K=\Q(\sqrt{D_i}:1\le i\le k)$.  One has $B_2=K$, and the
coordinate-square maps give $B_{n/2}\subset B_n$ at each dyadic step.
For $n=2^r\ge4$ the following alternatives compute the entire field.

If $\mu_n\not\subset B_{n/2}$, then
\begin{equation}\label{eq-puncture-permanent-flat-step}
                    B_{2^s}=B_{n/2}\quad\text{for every }2^s\ge n.
\end{equation}
If $\mu_n\subset B_{n/2}$, put $m=n/2$ and use
\eqref{eq-puncture-relation-module}--\eqref{eq-puncture-relation-radical}.
Let $\chi_{2n}$ be the even character of
$(\Z/2n)^\times=\langle-1\rangle\times\langle5\rangle$ with
$\chi_{2n}(5)=1/m$, and let $K_t$ be the field cut out by
$\lambda_t=\chi_{r_t}+\delta_t\chi_{2n}$.  Then
\begin{equation}\label{eq-puncture-common-field-recursion}
                        B_n=B_{n/2}(K_t:t\in\mathcal R_m).
\end{equation}
The relative extension $B_n/B_{n/2}$ is elementary abelian of
exponent at most two.

The tower is unbounded exactly when there is an integral vector $t$
with
\begin{equation}\label{eq-puncture-negative-integral-relation}
                W^{\mathsf t}t=0,\qquad \sum_i\delta_i t_i=1\pmod2.
\end{equation}
Such a vector gives $\Q(\mu_{2n})\subset B_n$ at every dyadic level.
In the absence of such a vector, let $d_1,\ldots,d_\rho$ be the
nonzero Smith invariants of $W^{\mathsf t}$ and put
\begin{equation}\label{eq-puncture-smith-threshold}
 a=\max_jv_2(d_j),\quad a=0\text{ if }\rho=0.
 \qquad B_n=B_{2^{a+2}}\quad(n\ge2^{a+2},\ n\text{ dyadic}).
\end{equation}
When $a=0$ the tower is already constantly $B_2$.
For every odd $v$, its full-exponent comparison is
$B_{nv}=B_n$ as in Lemma~\ref{lem-puncture-odd-factor}.
\end{theorem}
\begin{lemma}[Abelian monomials]\label{lem-puncture-abelian-radicals}
Let $n=2m$ and let $L_n=\Q(\mu_n,z_1,\ldots,z_k)$, where
$z_i^n=D_i$.  Use the relation module and rational radicals in \eqref{eq-puncture-relation-module}--\eqref{eq-puncture-relation-radical}.
Then
\begin{equation}\label{eq-puncture-splitting-abelian}
 L_n\cap\Q^{\mathrm{ab}}
 =\Q\bigl(\mu_n,\sqrt{D_i},
              \sqrt{r_t}\,\zeta_{2n}^{\delta_t}:
              1\le i\le k,\ t\in\mathcal R_m\bigr).
\end{equation}
Each displayed product belongs to $L_n$; its two factors need not
belong to $L_n$ separately.
\end{lemma}
\begin{proof}
First let $\rho>0$ with $\rho^n\in\Q$.  If
$\rho\in\Q^{\mathrm{ab}}$, then $\Q(\rho)/\Q$ is Galois and
abelian and lies in $\mathbb R$.  Every conjugate of $\rho$ is
therefore a real root of $X^n-\rho^n$, hence is $\rho$ or $-\rho$.
It follows that $\rho^2\in\Q$.  Conversely, $\rho^2\in\Q$
makes $\rho$ quadratic and thus abelian.  Multiplication by a root
of unity does not affect membership in $\Q^{\mathrm{ab}}$.

Put $K_n=\Q(\mu_n)$ and $H=\Gal(L_n/K_n)$.  Laurent monomials
$\prod_i z_i^{u_i}$, with $0\le u_i<n$, span $L_n$ over $K_n$.
The group $H$ acts diagonally on these monomials, with eigenvalues in
$\mu_n$.  The averaging projector for each character of $H$ has
coefficients in $K_n$.  A nonzero eigenspace is one-dimensional over
$K_n$, since the ratio of two nonzero eigenvectors with the same
character is fixed by $H$.  If an $H$-stable subfield contains $K_n$,
these projectors show that it is spanned, and hence generated as a
field, by the monomial eigenspaces it contains.

Apply this to $L_n\cap\Q^{\mathrm{ab}}$.  A monomial has positive
absolute value $\prod_P P^{\sum_i u_iw_{iP}/n}$ and differs from
that value by a root of unity.  The preceding paragraph shows that
it is abelian exactly when $m$ divides $\sum_i u_iw_{iP}$ for every
$P$.  Write $u_i=t_i+m\epsilon_i$, with $0\le t_i<m$ and
$\epsilon_i\in\{0,1\}$.  The second part gives a product of the
$\sqrt{D_i}$, up to elements of $\mu_n$.  The first part is
\[
 \prod_i z_i^{t_i}
     \in \mu_n\,\sqrt{r_t}\,\zeta_{2n}^{\delta_t}.
\]
This proves both inclusions in \eqref{eq-puncture-splitting-abelian},
and also proves that the displayed products are actual elements of
$L_n$.  Laurent monomials allow negative valuations without any change.
\end{proof}

\begin{lemma}[The fixed-field description]\label{lem-puncture-common-stabilizers}
Let $L/\Q$ be finite Galois and contain every root in $\Omega_n$,
and let $G=\Gal(L/\Q)$.  Then
\begin{equation}\label{eq-puncture-common-stabilizers}
 B_n=L^{J_n},\qquad
 J_n=\langle [G,G],\,G_\omega:\omega\in\Omega_n\rangle.
\end{equation}
In the splitting field $L_n$, identify $\Omega_n$ with
$(\Z/n)^k$ by multiplying a chosen root tuple coordinatewise by
powers of $\zeta_n$.  If
$g(z_i)=\zeta_n^{b_i(g)}z_i$ and $g(\zeta_n)=\zeta_n^{\chi_n(g)}$,
the action is
\begin{equation}\label{eq-puncture-affine-root-action}
 a\longmapsto b(g)+\chi_n(g)a,
 \qquad b(gh)=b(g)+\chi_n(g)b(h).
\end{equation}
Such a $g$ fixes some tuple if and only if every coordinate of $b(g)$
is divisible by $\gcd(n,\chi_n(g)-1)$ in $\Z/n$.
\end{lemma}
\begin{proof}
The union of the point stabilizers is stable under conjugation, so
$J_n$ is normal.  Its fixed field is abelian because $J_n$ contains
the commutator subgroup, and is contained in every root field because
$J_n$ contains every point stabilizer.  Conversely, an abelian field
inside all root fields is fixed by these two kinds of generator.
This proves \eqref{eq-puncture-common-stabilizers} and shows that
it is unchanged upon enlarging $L$.
The action and its composition law follow directly by applying $h$
and then $g$ to each root.  The equation for a fixed point is
$(\chi_n(g)-1)a_i=-b_i(g)$ in $\Z/n$ for each $i$.  The image of
multiplication by $\chi_n(g)-1$ is exactly the set of multiples of
the stated greatest common divisor, proving the criterion.
\end{proof}

\begin{lemma}[Removing an odd exponent factor]\label{lem-puncture-odd-factor}
For a power of two $n\ge4$ and every odd positive integer $v$,
\begin{equation}\label{eq-puncture-odd-factor}
                         B_{nv}=B_n.
\end{equation}
The equality is compatible with the actual map of root tuples
$(z_i)_i\mapsto(z_i^v)_i$.
\end{lemma}
\begin{proof}
Set $q=nv$, take $L_q$, and put
$G=\Gal(L_q/\Q)$ and $H=\Gal(L_q/\Q(\mu_q))$.
The group $H$ is a subgroup of the translation group $(\Z/q)^k$.
Complex conjugation $c$ acts on $H$ by inversion.  Write
$H=H_2\oplus H_{\mathrm{odd}}$ for its primary decomposition.
Multiplication by two is invertible on $H_{\mathrm{odd}}$, so
\begin{equation}\label{eq-puncture-odd-commutators}
                 H_{\mathrm{odd}}\subset [G,G].
\end{equation}
The odd part acts trivially on $\Omega_n$, and $H_2$ acts trivially
on $\Omega_v$, since these actions are translations of respectively
two-power and odd exponent.

Let $g$ fix a tuple in $\Omega_n$.  Its commutator
$[g,c]$ lies in $H$, because the cyclotomic quotient is abelian.
Write $[g,c]=k_2+k_{\mathrm{odd}}$ additively and choose
$h\in H_{\mathrm{odd}}$ with $2h=-k_{\mathrm{odd}}$.
The identities $chc^{-1}=-h$ and $[g,c]\in H$ give
$[hg,c]=2h+[g,c]=k_2$.  Thus $hg$ commutes with $c$ on
$\Omega_v$.  Complex conjugation has exactly one fixed tuple there,
the tuple of real $v$th roots of the $D_i$.  Consequently $hg$ fixes
that tuple.  It still fixes the chosen tuple in $\Omega_n$.

There is a $G$-equivariant bijection
\[
 \Omega_q\longrightarrow\Omega_n\times\Omega_v,
 \qquad z\longmapsto(z^v,z^n).
\]
If $sv+tn=1$, its inverse in each coordinate is $(a,b)\mapsto a^sb^t$;
raising to the two powers verifies the inverse, since $a^n=b^v=D_i$.
It follows that $hg$ fixes an element of $\Omega_q$.  By
\eqref{eq-puncture-odd-commutators}, $g$ belongs to $J_q$.
Every level-$n$ stabilizer is therefore contained in $J_q$, and
$J_n\subset J_q$.  The power map gives the reverse inclusion.
Taking fixed fields proves the assertion.
\end{proof}

\begin{proposition}[An exact finite character classifier]
\label{prop-puncture-character-classifier}
Suppose $4\mid n$, and set
\begin{equation}\label{eq-puncture-ambient-fields}
 F=\Q(\mu_{2n},\sqrt P:P\in\mathcal P),\qquad
 L=F(P^{1/n}:P\in\mathcal P),\qquad \Gamma=\Gal(F/\Q).
\end{equation}
For $\sigma\in\Gamma$ retain its actual compatible actions
\[
 \sigma(\zeta_{2n})=\zeta_{2n}^{u_\sigma},\qquad
 \sigma(\sqrt P)=(-1)^{\epsilon_P(\sigma)}\sqrt P.
\]
Let $\mathcal A$ consist of the elements $\sigma$ for which there
are $k_P,e_i\in\Z/n$ satisfying
\begin{equation}\label{eq-puncture-literal-stabilizers}
 \begin{split}
 k_P&\equiv\epsilon_P(\sigma)\pmod2,\\
 (u_\sigma-1)(\delta_i+2e_i)+2\sum_Pw_{iP}k_P
       &\equiv0\pmod{2n}\quad(1\le i\le k).
 \end{split}
\end{equation}
Then
\begin{equation}\label{eq-puncture-exact-character-group}
 H=\langle\mathcal A\rangle,\qquad B_n=F^H,
 \qquad\widehat{\Gal(B_n/\Q)}=\Hom(\Gamma/H,\Q/\Z).
\end{equation}
If $n=2^rv$, with $v$ odd and $r\ge2$, then
\begin{equation}\label{eq-puncture-two-primary-bound}
 B_n\subset\Q(\mu_{2^{r+1}},\sqrt P:P\in\mathcal P),
 \qquad \operatorname{exp}\Gal(B_n/\Q)\mid2^{r-1}.
\end{equation}
In particular every common character has order dividing $n$.
\end{proposition}
\begin{proof}
Put $h=n/2$ and choose the positive real roots $\alpha_P=P^{1/n}$.
A product $\prod_P P^{a_P}$ is an $n$th power in $F$ precisely when
$h\mid a_P$ for every $P$.  Indeed, if a root lies in $F$, multiplying
by a root of unity in $F$ puts the positive real root in $F$.
The first paragraph of Lemma~\ref{lem-puncture-abelian-radicals}
forces its square to be rational, which gives the stated divisibilities.
Conversely those divisibilities give an $n$th root that is a product
of the $\sqrt P$.  The Kummer pairing therefore gives
\begin{equation}\label{eq-puncture-prime-radical-degree}
               \Gal(L/F)\simeq(\Z/h)^{\mathcal P}.
\end{equation}
Here the precise pairing is
\cite[Theorem~5.30 and Remark~5.32, pp.~75--76]{MilneFT}.

The monomial argument of Lemma~\ref{lem-puncture-abelian-radicals},
now over $\Q(\mu_{2n})$, also shows that the maximal abelian
subfield of $L$ is exactly $F$: an abelian monomial in the positive
prime radicals has exponents divisible by $h$, and hence is a product
of square roots, up to a root of unity.  Thus, for $G=\Gal(L/\Q)$,
\begin{equation}\label{eq-puncture-prime-radical-commutator}
                       [G,G]=\Gal(L/F),\qquad L^{\mathrm{ab}}=F.
\end{equation}
A lift of $\sigma\in\Gamma$ sends
$\alpha_P$ to $\zeta_n^{k_P}\alpha_P$, necessarily with
$k_P\equiv\epsilon_P(\sigma)\pmod2$.  Every collection with that
parity occurs, since \eqref{eq-puncture-prime-radical-degree}
permits all even changes after one lift has been chosen.  Its exact
group law is
\begin{equation}\label{eq-puncture-prime-radical-group-law}
             (\sigma,k)(\tau,l)=(\sigma\tau,k+u_\sigma l)
                                      \quad\text{in }(\Z/n)^{\mathcal P}.
\end{equation}
The signs are those in the actual field $F$; for example the sign
of $\sqrt2$, if present, is constrained by the cyclotomic action.

Every tuple has the form
$z_i=\zeta_{2n}^{\delta_i+2e_i}\prod_P\alpha_P^{w_{iP}}$.
Applying a lift gives exactly
\eqref{eq-puncture-literal-stabilizers}.  The images of all point
stabilizers in $\Gamma$ are therefore exactly $\mathcal A$.
Equations \eqref{eq-puncture-common-stabilizers} and
\eqref{eq-puncture-prime-radical-commutator} prove
\eqref{eq-puncture-exact-character-group}.

The test is finite integer linear algebra.  For a fixed choice of
$\sigma$ and the $k_P$ of the required parity, the variables $e_i$
exist if and only if
\begin{equation}\label{eq-puncture-stabilizer-divisibility}
 \gcd(n,u_\sigma-1)\ \bigm|\
       \frac{u_\sigma-1}{2}\delta_i+\sum_Pw_{iP}k_P
                                      \quad\text{for every }i.
\end{equation}
This follows by dividing the congruence by two and computing the
image of multiplication by $u_\sigma-1$ in $\Z/n$.
Finally Lemma~\ref{lem-puncture-odd-factor} reduces the common field
to exponent $2^r$.  The ambient field at that exponent is the one in
\eqref{eq-puncture-two-primary-bound}; its Galois group has exponent
dividing $2^{r-1}$.  This proves both the field bound and the character
order assertion.
\end{proof}

\subsection{The dyadic recursion and its stopping criterion}

\subsection*{Proof of Theorem~\ref{thm-puncture-dyadic-recursion}}
\begin{proof}
Squaring a tuple at level $n$ gives a tuple at level $n/2$, and every
lower tuple has $2^k$ upper preimages.  Each upper factor therefore
contains its selected lower field factor, and hence contains the
common field $B_{n/2}$.  At exponent two every root field is the
same multiquadratic field $K$.

Suppose first that $\mu_n\subset B_m$, where $m=n/2$.
Every $n$th-root field contains $B_m$ and thus $\mu_n$.  It contains
all roots of every $Z_i^n-D_i$, so every factor is the full splitting
field $L_n$.  Lemma~\ref{lem-puncture-abelian-radicals} gives
\begin{equation}\label{eq-puncture-growing-step-monomials}
 B_n=B_m(\sqrt{r_t}\,\zeta_{2n}^{\delta_t}:t\in\mathcal R_m).
\end{equation}
The group of units modulo $2n$ has the stated generators, and
$5^{n/4}=1+n\pmod{2n}$.  For $n=4$ this is immediate; successive
squaring, or $v_2(5^{2^j}-1)=j+2$, proves it at every later level.
An automorphism fixing $B_m$ has cyclotomic action $1$ or $1+n$
modulo $2n$.  Its action on
$\sqrt{r_t}\zeta_{2n}^{\delta_t}$ is multiplication by
$\exp(2\pi i\lambda_t)$, since
$\chi_{2n}(1+n)=1/2$.  Adjoining that element to $B_m$ therefore
gives exactly $B_mK_t$.  This proves
\eqref{eq-puncture-common-field-recursion}.  The element's square is
$r_t\zeta_n^{\delta_t}\in B_m$, proving the relative exponent bound.
These monomials are products of the actual roots.  If $\delta_t=0$,
division by a root of unity in $\mu_n$ gives $\sqrt{r_t}$ in every
factor.  If $\delta_t=1$, the monomial is
$\zeta_{2n}^j\sqrt{r_t}$ with $j$ odd.  An automorphism fixing it
satisfies $u=1+n\epsilon\pmod{2n}$, where $(-1)^\epsilon$ is its
action on $\sqrt{r_t}$.  The character
$\chi_{2n}+\chi_{r_t}$ then vanishes.  This also exhibits $K_t$
inside each factor directly.

We next prove that a missing cyclotomic layer stops every later step.
Work in $G=\Gal(L_n/\Q)$ and use both $G$-sets $\Omega_n$ and
$\Omega_m$.  Denote their generated stabilizer-commutator subgroups
by $J_n,J_m$.  The power map gives $J_n\subset J_m$.
For $g$ with $\chi_n(g)\ne1\pmod n$ one has
\[
       \gcd(n,\chi_n(g)-1)=\gcd(m,\chi_n(g)-1),
\]
since $n$ is a power of two.  The affine fixed-point criterion shows
that such an element has an upper fixed point whenever it has a
lower fixed point.  The remaining lower stabilizers lie in
\[
 T=\{h\in\ker\chi_n:b(h)\in m(\Z/n)^k\},
\]
whose elements fix every lower tuple.  Thus $J_m$ is generated by
$J_n$ and $T$.

If $\mu_n\not\subset B_m=L_n^{J_m}$, the cyclotomic image of
$J_m$ is nontrivial.  Commutators have trivial cyclotomic image, so
some lower stabilizer contains an element $g$ with
$\chi_n(g)\ne1$.  This element has an upper fixed point.  For
$h\in T$, the vector $b(hg)=b(h)+b(g)$ still satisfies the upper
fixed-point divisibility criterion: its added term is a multiple of
$m$, and $\gcd(n,\chi_n(g)-1)$ divides $m$.
Both $g$ and $hg$ belong to $J_n$, hence $h\in J_n$.
Consequently $J_m=J_n$ and $B_n=B_m$.  The resulting field still
lacks $\mu_n$, so it also lacks $\mu_{2n}$.  Repeating the same
argument at every doubling proves
\eqref{eq-puncture-permanent-flat-step}.

If \eqref{eq-puncture-negative-integral-relation} holds, the
invertible product $\prod_i z_i^{t_i}$ in any root field has
$n$th power $-1$.  For dyadic $n$ it is a primitive $2n$th root
of unity.  Thus each factor contains $\Q(\mu_{2n})$, proving the
unbounded alternative and its actual embeddings.

Suppose instead that there is no such integral vector.
The functional $\delta:\Z^k\to\Z/2$ then vanishes on the integral
kernel of $W^{\mathsf t}$.  In Smith coordinates, the condition
$W^{\mathsf t}t\equiv0\pmod{2^{a+1}}$ makes every coordinate
corresponding to a nonzero $d_j$ even.  The remaining coordinates
belong to the integral kernel and are killed by $\delta$.  Hence
\begin{equation}\label{eq-puncture-smith-sign-vanishing}
 W^{\mathsf t}t\equiv0\pmod{2^{a+1}}\quad\Longrightarrow\quad
                           \delta(t)=0.
\end{equation}
When $a=0$, this excludes a negative-square product of the $D_i$.
The quadratic characters of $K$ are exactly their squareclass span,
so $i\notin K$.  The flat step at $n=4$ makes the tower constantly
$K$.  If $\rho=0$, the same conclusion follows because the absence
of an odd signed kernel vector forces every $\delta_i=0$.

For $a\ge1$, put $n_0=2^{a+2}$ and $m_0=n_0/2$.
Every $t\in\mathcal R_{m_0}$ has $\delta_t=0$ by
\eqref{eq-puncture-smith-sign-vanishing}.  Therefore
\eqref{eq-puncture-splitting-abelian} places the maximal abelian
subfield of $L_{n_0}$ inside a compositum of $\Q(\mu_{n_0})$
and quadratic fields.  Its Galois group has exponent dividing
$n_0/4=2^a$.  The same is true of $B_{n_0}$.  The Galois group
of $\Q(\mu_{2n_0})$ has exponent $n_0/2$, so this cyclotomic
field cannot be contained in $B_{n_0}$.  The next step is flat and
remains flat forever, proving \eqref{eq-puncture-smith-threshold}.
Together with the negative integral relation this proves both
directions of the unboundedness criterion.  The odd-factor assertion
was proved in Lemma~\ref{lem-puncture-odd-factor}.
\end{proof}

\begin{corollary}[The squareclass range]\label{cor-puncture-squareclass-field}
If the squareclass of $-1$ is outside the span of the $D_i$ in
$\Q^\times/\Q^{\times2}$, then
\begin{equation}\label{eq-puncture-squareclass-field}
                  B_n=\Q(\sqrt{D_1},\ldots,\sqrt{D_k})
                                      \qquad(4\mid n).
\end{equation}
\end{corollary}
\begin{proof}
The hypothesis says exactly that $i\notin B_2$.  Apply the first
flat step of Theorem~\ref{thm-puncture-dyadic-recursion}, and then
Lemma~\ref{lem-puncture-odd-factor}.
\end{proof}

\subsection{Adding one puncture and preserving finite prescriptions}
Let $4\mid n$, let $c_1,\ldots,c_k$ be distinct rational numbers,
with $k\ge1$, and let $a_i\in\Q^\times$.  The old affine cover is
\begin{equation}\label{eq-puncture-old-cover}
 C:\quad T-c_i=a_iX_i^n\quad(1\le i\le k),\qquad
                                   \prod_iX_i\ne0.
\end{equation}
Fix $c\in\Q\setminus\{c_1,\ldots,c_k\}$, and put
\begin{equation}\label{eq-puncture-new-fibre}
 D_i=\frac{c-c_i}{a_i},\qquad
 \mathcal E_c=\Q[Z_i^{\pm1}:1\le i\le k]/(Z_i^n-D_i)_i,
 \qquad K=\Q(\sqrt{D_1},\ldots,\sqrt{D_k}).
\end{equation}
Write $B_c$ for the common abelian field of this finite fibre.
An initialization is a rational number $a\ne0$ for which
\begin{equation}\label{eq-puncture-augmented-cover}
 C':\quad T-c_i=a_iX_i^n,\qquad T-c=aY^n,
                                      \qquad Y\prod_iX_i\ne0
\end{equation}
is everywhere locally soluble.  Its forgetful map keeps $T$ and
all old root coordinates and forgets only $Y$.

For a finite character $\chi$ of $G_\Q$, write $(u,\chi)$ for the
cyclic Brauer class $u\mathbin{\smile}\delta\chi$.  We normalize
local reciprocity so that an unramified uniformizer acts by arithmetic
Frobenius.  Then
\begin{equation}\label{eq-puncture-reciprocity-convention}
 \operatorname{inv}_v(u,\chi)=\chi(\operatorname{rec}_v u).
\end{equation}
A local unit at $p$ acts on the $p$-power roots of unity by its
inverse and acts trivially on the prime-to-$p$ cyclotomic extension.
These are the conventions of
\cite[I, Example~3.13, p.~44; III, Proposition~3.6, p.~109]{MilneCFT}
with the global cyclotomic comparison in \cite[V, Example~5.4, p.~179]{MilneCFT}.
For a quadratic character $\chi_b$ we also write $(u,b)$.

Write $d=n^{k+1}$, let $g$ and $b$ be given by
\[
 2g-2=-2d+(k+2)d(1-1/n),\qquad b=(k+2)n^k,
\]
and choose an integer $B>(2g+b+2)^2$. Here $g$ is the genus of
the augmented proper curve and $b$ counts its geometric boundary
points. The bound is independent of the nonzero coefficients.

\begin{theorem}[The finite-character criterion]
\label{thm-puncture-finite-character-test}
Suppose the initial cover \eqref{eq-puncture-old-cover} is everywhere
locally soluble.  Let $S$ be a finite set of rational primes containing
all primes at most the bound \eqref{eq-puncture-uniform-bound}, all
primes dividing $n$, the supports of the old coefficients and of the
nonzero differences between any two of $c_1,\ldots,c_k,c$, the
denominators of these punctures, and the ramified primes of the
splitting field of $\mathcal E_c$.  For every
$v\in S\cup\{\infty\}$ choose $P_v\in C(\Q_v)$ with
$T(P_v)\ne c$.  Define
\begin{equation}\label{eq-puncture-finite-obstruction}
 \mathfrak o_c((P_v))=
 \prod_{v\in S\cup\{\infty\}}
        \operatorname{rec}_v(T(P_v)-c)|_{B_c}
                     \ \in\Gal(B_c/\Q).
\end{equation}
Then the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathfrak o_c((P_v))=1$;
\item there is $a\in\Q^\times$ such that
\eqref{eq-puncture-augmented-cover} has a point at every place and
every prescribed $P_v$ lifts through its actual forgetful map.
\end{enumerate}
When these conditions hold, $a$ can be chosen as a rational $S$-unit
times a product of distinct fresh primes, each with a Frobenius that
fixes an old-fibre root tuple at $c$.  It can have valuation one at
a fresh prime outside any specified finite set.

Equivalently, the complete test is
\begin{equation}\label{eq-puncture-finite-character-sums}
 \sum_{v\in S\cup\{\infty\}}
     \operatorname{inv}_v(T(P_v)-c,\chi)=0
                 \qquad\bigl(\chi\in\Hom(\Gal(B_c/\Q),\Q/\Z)\bigr).
\end{equation}
It suffices to test generators of the finite character group.
Every old local point outside $S$ has zero evaluation in this test;
at a point with $T=c$, evaluation means its continuous extension
by zero, since the existence of that point makes $B_c$ split locally.
The obstruction is constant on a product of sufficiently small
neighborhoods of the prescribed points, and changing only points
outside $S$ cannot alter it.
\end{theorem}
\begin{lemma}[A coefficient-independent local bound]
\label{lem-puncture-uniform-local-bound}
The smooth projective model of \eqref{eq-puncture-augmented-cover}
has geometric degree $d=n^{k+1}$ over the $T$-line, genus $g$, and
number of geometric boundary points $b$ given by
\begin{equation}\label{eq-puncture-genus-boundary}
 2g-2=-2d+(k+2)d(1-1/n),\qquad b=(k+2)n^k.
\end{equation}
Fix an integer
\begin{equation}\label{eq-puncture-uniform-bound}
                            B>(2g+b+2)^2.
\end{equation}
At any prime $p>B$ where $n$, all coefficients, and all nonzero
puncture differences are units and all punctures are integral, the
augmented affine cover has a $\Q_p$-point.
\end{lemma}
\begin{proof}
Over an algebraic closure, the classes of
$T-c_1,\ldots,T-c_k,T-c$ are independent modulo $n$th powers:
the valuation at each distinct zero detects its exponent modulo $n$.
Kummer theory gives degree $d=n^{k+1}$ and geometric connectedness.
At each finite branch point the ramification index is $n$.  At
infinity the ratios of the radicands are units with formal $n$th
roots after a constant extension, while one radicand has valuation
$-1$; the ramification index there is again $n$.  The cover is tame
in residue characteristic prime to $n$.  Riemann--Hurwitz therefore
gives \eqref{eq-puncture-genus-boundary}, and each of the $k+2$
branch fibres has $d/n$ geometric points.  These arguments also apply
to the reduction at every prime specified in the statement.  The
precise tame Riemann--Hurwitz statements are
\cite[Tags~0C1B, 0C1D, and 0C1F]{Stacks}.

The point bound for the smooth projective reduction is
$p+1-2g\sqrt p$.  Removing at most $b$ boundary points leaves
\begin{equation}\label{eq-puncture-interior-point-bound}
                              p+1-2g\sqrt p-b>0
\end{equation}
by \eqref{eq-puncture-uniform-bound}.  We use the trace formula and
weight estimate in \cite[(1.5.1), p.~275; Theorem~(1.6), p.~276]{Deligne1974}
and the curve cohomology dimensions in
\cite[Proposition~14.2, p.~90]{MilneLEC}.
At an interior residue point all root coordinates are nonzero and
the derivatives $nX_i^{n-1}$ and $nY^{n-1}$ are units.  Smooth
Hensel lifting gives an affine $\Q_p$-point with all these coordinates
nonzero.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm-puncture-finite-character-test}}
\begin{proof}
Write $n=2^rv$ with $v$ odd and $r\ge2$.  Proposition~
\ref{prop-puncture-character-classifier} gives
\begin{equation}\label{eq-puncture-character-order}
                           \operatorname{ord}(\chi)\mid 2^{r-1}\mid n.
\end{equation}
Equation \eqref{eq-puncture-reciprocity-convention} and separation
by characters identify \eqref{eq-puncture-finite-obstruction} with
\eqref{eq-puncture-finite-character-sums}.

Fix $p\notin S$ and an old point
$P=(T,X_1,\ldots,X_k)$ avoiding $c$.  The character is unramified,
so its evaluation is
\begin{equation}\label{eq-puncture-outside-unramified-evaluation}
             \operatorname{inv}_p(T-c,\chi)
                       =v_p(T-c)\chi(\operatorname{Frob}_p).
\end{equation}
If $v_p(T)<0$, then $v_p(T-c_i)=v_p(T)$ for all $i$.
The old equations and unit coefficients show that $n\mid v_p(T)$,
and $v_p(T-c)=v_p(T)$.  The evaluation is zero by
\eqref{eq-puncture-character-order}.  If $T$ is integral and $T-c$
is a unit it is zero directly.  In the remaining case $T$ is
integral and reduces to $c$.  Every $X_i$ is a unit and
\begin{equation}\label{eq-puncture-residue-fibre-point}
                            \overline{X}_i^{n}=D_i\quad\text{in }\F_p.
\end{equation}
This is a point of the actual etale boundary fibre.  Its Frobenius
fixes a root tuple, so every common character vanishes on that
Frobenius by Definition~\ref{def-puncture-common-field}.  This proves
zero evaluation in all cases, including points reducing to old
punctures, where $T-c$ is a unit.

If an old local point has $T=c$, its root coordinates give an
embedding of a boundary-fibre field into $\Q_p$.  Since $B_c$ is
Galois and is contained in that field, it splits completely over
$\Q_p$.  Every local character is then zero on $\Q_p^\times$.
The evaluation on the complement of $T=c$ therefore extends
continuously by zero to these points.  This gives the asserted
evaluation on every old local point without applying multiplicative
reciprocity to zero.

Suppose an augmented cover as in (ii) exists.  At the prescribed
places, and at chosen points of the augmented cover elsewhere,
$T-c=aY^n$.  By \eqref{eq-puncture-character-order} its cyclic
class equals $(a,\chi)$.  The old-point evaluations vanish outside
$S$ by the preceding calculation.  Global reciprocity for the
constant cyclic algebra therefore gives
\begin{equation}\label{eq-puncture-initialization-necessity}
 0=\sum_v\operatorname{inv}_v(a,\chi)
   =\sum_{v\in S\cup\{\infty\}}
                         \operatorname{inv}_v(T(P_v)-c,\chi).
\end{equation}
The global reciprocity statement is
\cite[Theorem~12.1.8, pp.~243--244]{CTSkoro2019}.
This proves necessity for every rational coefficient, without a
restriction on its prime support.

For sufficiency put $\alpha_v=T(P_v)-c$ and define the rational
$S$-unit and local units
\begin{equation}\label{eq-puncture-target-unit}
 d=\operatorname{sgn}(\alpha_\infty)
                           \prod_{p\in S}p^{v_p(\alpha_p)},
                  \qquad u_p=\alpha_p/d\in\Z_p^\times.
\end{equation}
One has $\alpha_\infty/d>0$.  Choose $N_p>2v_p(n)$ sufficiently
large that, with $M=\prod_{p\in S}p^{N_p}$, the cyclotomic field
$R=\Q(\mu_M)$ contains $B_c$.  This is a finite explicit choice:
\eqref{eq-puncture-two-primary-bound} reduces it to a two-power
cyclotomic conductor and finitely many quadratic conductors, all
supported in $S$.  Let $\rho\in(\Z/M)^\times$ be the Chinese
remainder class with
\begin{equation}\label{eq-puncture-prescribed-ray-class}
                        \rho\equiv u_p\pmod{p^{N_p}}\quad(p\in S).
\end{equation}
We also regard $\rho$ as the cyclotomic automorphism
$\zeta_M\mapsto\zeta_M^\rho$.

Outside $S$, $d$ is a unit and the characters of $B_c$ are
unramified.  Global reciprocity for $d$, together with
$\alpha_\infty/d>0$, therefore gives
\begin{equation}\label{eq-puncture-ray-obstruction}
 \prod_{p\in S}\operatorname{rec}_p(u_p)|_{B_c}
      =\mathfrak o_c((P_v))=\rho^{-1}|_{B_c}.
\end{equation}
The last equality is the local unit convention in
\eqref{eq-puncture-reciprocity-convention}, applied separately to
all prime-power cyclotomic factors of $R$.
Under condition (i), $\rho\in\Gal(R/B_c)$.

Let $L$ be the splitting field of $\mathcal E_c$,
$G=\Gal(LR/\Q)$, and $\pi_R:G\to\Gal(R/\Q)$ the restriction
map.  For its root-tuple set $\Omega$ the fixed-field calculation is
\begin{equation}\label{eq-puncture-ray-stabilizer-group}
 R^{\langle\pi_R(G_\omega):\omega\in\Omega\rangle}
       =R\cap\bigcap_{\omega\in\Omega}\Q(\omega)=B_c.
\end{equation}
Indeed the intersection inside the abelian field $R$ is an abelian
field common to every root factor, and $B_c\subset R$.
Consequently the images of the actual stabilizers generate exactly
$\Gal(R/B_c)$.  Write
$\rho=\gamma_1\cdots\gamma_t$, with each $\gamma_j=\pi_R(g_j)$
for some element $g_j$ fixing a tuple.  Each stabilizer image is a
subgroup, so inverses are included among the permitted factors.

Chebotarev supplies distinct arbitrarily large primes $q_j\notin S$
whose Frobenius classes in $G$ are those of $g_j$; we use
\cite[Theorem~8.31, p.~147]{ant}.
Conjugation does not change restriction to $R$ and preserves the
property of fixing a tuple.  Therefore each $q_j$ has a point on the
old residue fibre at $c$, and $\prod_jq_j\equiv\rho\pmod M$.
Choose a further distinct prime $q_*$ splitting completely in $LR$,
outside every specified finite set, and put
\begin{equation}\label{eq-puncture-new-coefficient}
                          a=d\,q_*\prod_{j=1}^tq_j.
\end{equation}
It satisfies $v_{q_*}(a)=1$ and $q_*\equiv1\pmod M$.
All chosen primes may be taken larger than $B$.

At $p\in S$, equations \eqref{eq-puncture-prescribed-ray-class}
and \eqref{eq-puncture-new-coefficient} give
$a/\alpha_p\in1+p^{N_p}\Z_p$.  Hensel's derivative-square
criterion at $1$, with $N_p>2v_p(n)$, makes this an $n$th power.
The same holds for its inverse.  Keep the exact old point and take
an $n$th root of $\alpha_p/a$ for $Y$.  At the real place that
ratio is positive and again has an $n$th root.  Thus all prescribed
points lift through the stated forgetful map.

At a fresh coefficient prime $q$, choose a nonzero residue tuple
$\overline X_i^n=D_i$.  Set
\begin{equation}\label{eq-puncture-fresh-prime-centre}
                                T=c+a,\qquad Y=1.
\end{equation}
The old equations become
$X_i^n=(c-c_i+a)/a_i$ and reduce to the chosen tuple.  Their
derivatives are units, so each root lifts.  All coordinates remain
nonzero.  At any other prime outside $S$ the coefficients,
puncture differences, and $n$ are units; Lemma~
\ref{lem-puncture-uniform-local-bound} supplies a point.  This
exhausts all places and proves sufficiency and the fresh-prime claim.

Finally, a finite character of a local multiplicative group is
continuous and locally constant.  Its value on $T(P_v)-c$ is
therefore constant in a sufficiently small neighborhood of each
prescribed point avoiding $c$.  There are only finitely many
characters and controlled places.  Intersecting the neighborhoods
proves the final assertion, while the outside-$S$ calculation shows
that no changes elsewhere can affect the obstruction.
\end{proof}

\begin{corollary}[A canonical obstruction for prescribed local centres]\label{cor-sel-prescribed-puncture}
For fixed local centres on the initial cover, enlarging the controlled set without changing those centres leaves the obstruction element unchanged. For compatible exponents $4\mid n\mid m$, its value at $m$ restricts to its value at $n$. If $B_n=\Q(\sqrt{D_i}:i)$, it is always trivial.
\end{corollary}
\begin{proof}
At every newly added prime the old evaluation vanishes by the outside-set calculation. In a power refinement, each upper root field contains its lower field, and every lower root tuple occurs in this manner. This gives $B_n\subset B_m$, with coefficient changes by powers absorbed in the specified rational root scaling. Each character evaluates on the same $T-c$ at every place, so restriction commutes with the product. Finally
\[
 T-c=a_i(X_i^n-D_i)
  =a_i\operatorname{Norm}_{\Q(\sqrt{D_i})/\Q}
             (X_i^{n/2}-\sqrt{D_i}).
\]
Each individual quadratic symbol equals the constant $(a_i,D_i)$, also in the split quadratic algebra case. Their global sums vanish by reciprocity. The characters of their compositum are generated by these individual ones.
\end{proof}

\section{A local test for every rational twist at a fixed level}
\label{sec-sel-local-punctures}
Fix distinct rational numbers $c_1,\ldots,c_k,c$ with $k\ge1$, a finite prime $p$ and $n\ge2$. For a rational twist $a=(a_i)\in(\Q^\times)^k$ set $D_i=(c-c_i)/a_i$. Write $B(a)$ for the largest abelian field over $\Q$ contained in $\Q(z_1,\ldots,z_k)$ for \emph{every} tuple of roots $z_i^n=D_i$. Consider
\[
 O_a=\{t\in\Q_p\setminus\{c,c_1,\ldots,c_k\}:(t-c_i)/a_i\in\Q_p^{\times n}\text{ for all }i\},
 \qquad e_a(t)=\operatorname{rec}_p(t-c)|_{B(a)} .
\]
Use arithmetic Frobenius for an unramified uniformizer. Constancy is vacuous on an empty set. Variation of $e_a$ measures the effect of changing the old local centre in Theorem~\ref{thm-puncture-finite-character-test}.

\begin{theorem}[All rational twists at one level]\label{thm-sel-local-universal}
There is a terminating algorithm taking only $p,n,c,c_1,\ldots,c_k$ as input and deciding whether $e_a$ is constant on $O_a$ for \emph{every} rational twist $a$. On a negative answer it returns rational $a_i$, rational $t,t'\in O_a$, local roots for all old coordinates at both centres (specified by polynomials and isolating $p$-adic balls), and a character of $\operatorname{Gal}(B(a)/\Q)$ with unequal evaluations. For an individual twist the algorithm computes the entire image of $e_a$. At any fixed finite collection of controlled places the complete global obstruction set with freely moving centres is the product of their local image sets, taking one element from each set.
\end{theorem}
For an individual twist, the local power conditions are instances of the semialgebraic sets treated by Macintyre \cite{Macintyre1976}. The reduction to finitely many rational twists below preserves the global characters as well as their local values. The theorem includes $p=2$ and composite $n$, with no local-solubility condition away from the place being tested. The assertion quantifies over all rational twists for the specified exponent. A cutoff for testing every exponent of a fixed marking remains open.

\begin{lemma}[The exact local Kummer image]\label{lem-sel-local-rows}
Let $d_1,\ldots,d_r$ be distinct $p$-integral rationals, $r\ge2$, and write $C_n=\Q_p^\times/\Q_p^{\times n}$. Set $L=\max_{i<j}v_p(d_i-d_j)$. Take $h=2v_p(n)+1$, or any positive $h$ with $1+p^h\Z_p\subset\Q_p^{\times n}$. As $t$ ranges over $\Q_p\setminus\{d_1,\ldots,d_r\}$, the image of $([t-d_i]_n)_i$ is the following union.
\begin{enumerate}
\item The complete diagonal of $C_n^r$.
\item For each $j$, every row whose columns $i\ne j$ equal $[d_j-d_i]_n$, with column $j$ arbitrary.
\item One row for each residue class of $p^{-h}\Z_p/p^{L+2h}\Z_p$ that remains after deleting the balls $d_j+p^{L+h}\Z_p$. Use any rational representative of the class.
\end{enumerate}
Every row admits a rational representative $t$. For nonintegral markings first multiply $t$ and all $d_i$ by the same $p$-power to make the markings integral, and divide every entry of the resulting rows by that scalar in $C_n$.
\end{lemma}
\begin{proof}
Hensel at $1$ for $X^n-u$ gives the indicated value of $h$. If $v_p(t)\le-h$, each $(t-d_i)/t$ belongs to $1+p^h\Z_p$. Take any sufficiently negative valuation in the required class modulo $n$ and choose the unit independently. This gives the whole diagonal. If $v_p(t-d_j)\ge L+h$, the quotient $(t-d_i)/(d_j-d_i)$ belongs to $1+p^h\Z_p$ for $i\ne j$. The $j$th class is arbitrary by taking its valuation sufficiently large modulo $n$ and choosing its unit. Off the deep balls every $v_p(t-d_i)<L+h$, and a change by $p^{L+2h}\Z_p$ preserves every column. These regions cover the line and none of the finite representatives is a mark. Rational units represent all local unit cosets. Compute $C_n$ by valuations modulo $n$ and unit classes modulo $p^h$ modulo their $n$th powers.
\end{proof}

\begin{lemma}[Exponent of the common field]\label{lem-sel-local-exponent}
The exponent of $\operatorname{Gal}(B(a)/\Q)$ divides $n$.
\end{lemma}
\begin{proof}
In a splitting field containing $\mu_n$, a Galois element acts on the root tuples $(\Z/n)^k$ by $v\mapsto b+uv$, with $u$ invertible. Its $n$th power fixes some tuple. At $\ell^j\Vert n$, if $u-1$ is a unit, the map itself fixes $(1-u)^{-1}b$. Otherwise $1+u+\cdots+u^{n-1}$ is zero modulo $\ell^j$. Indeed factoring off $j$ geometric sums of length $\ell$, with respective arguments $u^{\ell^i}$ for $0\le i<j$, gives $j$ factors divisible by $\ell$. Thus the translation of the $n$th power vanishes on this primary part and it fixes zero. Combine the choices by the Chinese remainder theorem. Every tuple stabilizer fixes $B(a)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-sel-local-universal}]
For a given twist compute a joint splitting field and its Galois action on the root tuples. By Lemma~\ref{lem-puncture-common-stabilizers}, quotient the group by its commutators and all tuple stabilizers to obtain the common abelian quotient. By Lemma~\ref{lem-sel-local-exponent} local reciprocity to that quotient factors through $C_n$. Apply Lemma~\ref{lem-sel-local-rows} with the last mark $c$. Retain the rows whose first $k$ entries are the classes of $a_i$. Apply reciprocity to the last column. This gives precisely $e_a(O_a)$.

These operations use finite algebraic-number calculations. For example search cyclotomic fields until one contains this computed abelian field, testing containment by polynomial factorization. Kronecker--Weber guarantees termination. On $\mu_{p^b}$ a local element $p^j u$ acts via $u^{-1}$, while on roots of order prime to $p$ it acts via $p^j$. These formulas give the restriction for every conductor. Rational row representatives give exact polynomials for every old local root. Find their existing simple roots by increasing precision until the Hensel inequality holds and the roots occupy disjoint balls. Finite abelian characters separate elements, so two distinct evaluations yield a character witness.

It remains to vary the rational twist. The $D_i$ are unrestricted nonzero rationals since $a_i=(c-c_i)/D_i$. Replacing $D_i$ by a rational $n$th-power multiple preserves all root fields, old local power classes and the evaluation map. Reduce each valuation modulo $n$ to $0,\ldots,n-1$, retaining signs. Keep the valuation rows separately at the primes of $S=\{s:s\mid 2np\}$. Group the remaining primes by their identical nonzero row $v=(v_1,\ldots,v_k)$ of valuations. Write $V$ for the set of occupied rows and $b_v$ for the product of \emph{all} primes carrying row $v$. These are positive squarefree integers greater than one, pairwise coprime and prime to $S$. The normalized radicands are
\[
 D_i=\epsilon_i\prod_{s\in S}s^{e_{si}}\prod_{v\in V} b_v^{v_i},
 \qquad \epsilon_i\in\{1,-1\},\quad 0\le e_{si}<n .
\]
The zero row has no effect. Record the signs, retained exponents, occupied subset $V\subset\{0,\ldots,n-1\}^k\setminus\{0\}$, and the unit residues $b_v\bmod p^h$. Dirichlet's theorem gives distinct positive primes $q_v\notin S$ satisfying $q_v\equiv b_v\bmod p^h$. Searching the progression finds an unused prime. Thus every record with admissible unit residues has a rational representative obtained by substituting $q_v$ for $b_v$.

This replacement preserves the local tests for the characters coming from the \emph{global} common field. Set
\[
 E=\Q(\mu_{2n},s^{1/n}:s\in S),\qquad
 L=E(b_v^{1/n}:v\in V),\qquad L'=E(q_v^{1/n}:v\in V).
\]
Use positive real roots of positive rational radicands. The Galois field $E$ is unramified outside $S$ by the discriminants of the cyclotomic and binomial polynomials. The $b_v$ generate a copy of $(\Z/n)^V$ in $E^\times/E^{\times n}$. For each $v$, a prime divisor of $b_v$ is unramified in $E$ and has valuation one in $b_v$ and zero in all other factors, so a relation forces each exponent to be divisible by $n$. This also works for the $q_v$. Kummer theory for composite $n$ therefore gives translation groups $(\Z/n)^V$ over $E$. Moreover $\Q(b_v^{1/n}:v\in V)$ has degree at most $n^{|V|}$ by adjoining the roots and at least that degree because its compositum with $E$ has that relative degree. It is linearly disjoint from $E$. Hence $\operatorname{Gal}(E/\Q)$ has a genuine lift fixing every selected $b_v^{1/n}$. The same calculation for $q_v$ identifies both groups with $(\Z/n)^V\rtimes\operatorname{Gal}(E/\Q)$, with the cyclotomic action on translations. This includes empty $V$ and arbitrary relations among the retained roots inside $E$.

For the roots of $D_i$ in these fields take the corresponding product of generators, including $\zeta_{2n}$ for a negative sign. The matched groups act identically on all these roots and their $\mu_n$-multiples. Their common abelian quotients, formed from commutators and every tuple stabilizer, are therefore matched. Fix an embedding of $E$ in $\overline{\Q}_p$ and extend it to $L$. Choose $u_v\in\Q_p^\times$ with $u_v^n=q_v/b_v$. Embed $L'$ by sending $q_v^{1/n}$ to $u_v$ times the local image of $b_v^{1/n}$. This is a field embedding since the monomials with individual exponents $0,\ldots,n-1$ form a basis over $E$. The two local Galois homomorphisms into the matched groups are equal: they coincide on $E$, and multiplication by each locally fixed $u_v$ preserves its translation coordinate. The restrictions to the global common quotients then coincide, as do their local reciprocity characters. The replacement also preserves each old $a_i$-class since $q_v/b_v$ is a local $n$th power.

Enumerate the finitely many records and test one representative for each. A nonconstant image provides the asserted witnesses, and if all images are constant the argument above proves universality. At independently controlled places the set of possible products is the set formed by choosing one local value at each place. At the real place use the sign intervals. For the exponents and controlled sets of Theorem~\ref{thm-puncture-finite-character-test}, membership of the identity in this product is exactly the existence of an everywhere locally soluble initialization allowing the specified choices of centres.
\end{proof}

\begin{corollary}[Dyadic quartic test without enumerating number fields]\label{cor-sel-quartic-menu}
At $p=2,n=4$ one can replace the enumeration of global fields by a test on the local rows alone. For each occupied row of old fourth-power classes $a_i$ let $\mathcal Y$ be the set of its possible last columns. Set $d_i=(c-c_i)/a_i$ in $C_4$. For each nonempty subset $I$ for which $-\prod_{i\in I}d_i$ is a square in $\Q_2^\times$, and each possible squareclass of a root $r$ of that product with the minus sign, test whether $(y,2r)_2$ is constant as $y$ ranges over $\mathcal Y$. The answer is affirmative for all these tests if and only if all rational twists have constant evaluation. A change of representatives of the $d_i$ changes either root by a square, up to its sign.
\end{corollary}
\begin{proof}
For rational radicands put $K=\Q(\sqrt{D_i}:i)$. The quartic instance of Theorem~\ref{thm-puncture-dyadic-recursion} gives
\[
 B_4=K\bigl(\sqrt{2r_I}:\prod_{i\in I}D_i=-r_I^2,\ r_I>0\bigr).
\]
Indeed if $i=\sqrt{-1}\notin K$ no negative rational relation exists and the recursion stops. Otherwise its relation vectors at that stage are the subsets with square absolute product. For a positive relation $I$ and a fixed negative relation $J$, the symmetric difference $I\triangle J$ is negative and $r_Ir_J=r_{I\triangle J}\prod_{i\in I\cap J}|D_i|$. The square roots of the factors $|D_i|$ are in $K$, so the positive-relation generators already lie in the displayed field. For each negative relation the inclusion is also literal: at any root tuple put $z=\prod_{i\in I}z_i$, $\iota=z^2/r_I$; then $\iota^2=-1$ and $((1-\iota)z)^2=2r_I$.

Each individual quadratic character has constant evaluation: $t-c=a_i(X_i^4-D_i)$ with $X_i^4-D_i$ the norm of $X_i^2-\sqrt{D_i}$. The only remaining generators are precisely the negative relations just described. The algorithm tests every locally possible character from such a relation, proving sufficiency. For necessity, fix any local representatives of the radicands for an occupied row, a subset $I$, and a local root $r$ giving unequal evaluations. Choose $j\in I$. Approximate all other radicands by nonzero rationals in their same local fourth-power classes, and choose a positive rational $r'$ sufficiently close to $r$ at two; its squareclass is preserved. Define the remaining rational $D_j$ by the exact product $-r'^2$. With sufficiently close approximations its local fourth-power class is the required one. Set $a_i=(c-c_i)/D_i$. The same old row and the two witnessing last columns occur, now on a rational twist with the global character of $\Q(\sqrt{2r'})$. This proves necessity and constructs a counterexample when the test fails.
\end{proof}

\begin{proposition}[A pointed quartic negative test]\label{prop-sel-quartic-small}
Take old marks $-7/4,4/15,64$, new mark $1$ and the twist $a=(7/4,-4/15,-64)$ from the rational point $t=0$. Specify $t_2=-4$ and $t_v=0$ at all other places. All the old fourth-power classes are globally compatible with these centres. No global squareclass can supply their added coordinate $t_v-1$ at every place.
\end{proposition}
\begin{proof}
At $-4$ the three ratios relative to $a_i$ are $-9/7,16,17/16$. Their valuations are multiples of four and their unit parts are $1$ modulo $16$, precisely the criterion for a fourth power in $\Q_2^\times$ (the fourth powers of odd units are $1+16\Z_2$, by the logarithm on $1+4\Z_2$). The boundary radicands are $11/7,-11/4,63/64$ with product $-(33/16)^2$. Every root field contains $\sqrt{66}$ by the negative-relation formula. The ratio of the new dyadic value to its rational base value is $5$, and $(5,66)_2=-1$: $\Q_2(\sqrt5)$ is the unramified quadratic extension and $v_2(66)=1$. At other places the ratio is $1$. A rational squareclass with these local ratios would have total Hilbert invariant zero by reciprocity, in contradiction. The rational old point supplies local points at every other place.
\end{proof}
The finite program enumerates the dyadic fourth-power classes as the pairs $(v_2\bmod4,u\bmod16)$ with odd unit $u$. The Hilbert symbol formula uses the parity of $(u-1)(v-1)/4+v_2(x)(v^2-1)/8+v_2(y)(u^2-1)/8$ for the units of $x,y$. With new mark $3$ and old marks $0,1,2$ the program finds 280 joint power-class rows and 224 distinct old rows, all passing the universal quartic test. It likewise tests the harmonic marking $0,1,1/2$ with new mark $2$ and produces witnesses on two nonconstant configurations. The algorithm in Theorem~\ref{thm-sel-local-universal} covers the higher levels for which individual quadratic field tests do not suffice.

\section{An order-512 quotient excluding a compact family}
\label{sec-sel-detector}
The quotient in Theorem~\ref{thm-ordinary-finite-quotient} can be prescribed before the completed pair is chosen. We now exhibit one quotient and continuum many pairs for which matching in that quotient fails. The calculation uses the proper Jacobian two-cover, reducing the global comparison to Stoll's finite descent theorem.

Put $h=1/2$, $R=529/382$, $c=-338/191$, $r=1119169$, $Q_0=139r$, and
\[
 \begin{gathered}a_0=529/382,\quad a_1=147/382,\quad a_h=(13Q_0)^2/191,\\
 a=a_0a_1a_h,\quad d=7\cdot17Q_0,\quad \rho=34/(7Q_0).\end{gathered}
\]
On the set $S$ of nine primes below prescribe $x_p=4T_p(1-T_p)$.
\[
\begin{array}{c|c}
 p&T_p\\\hline
 2&31/2\\
 3,7,13,23,191&R\\
 17&12277969/382\\
 139&6530689/382\\
 r&8179705070710109569/382
\end{array}
\]
\begin{theorem}[One quotient and nine local centres]\label{thm-sel-512}
The curve $D^\circ\to U$ with $W^8=t^2(1-t)/(64a^2)$ has genus-three compactification $D$. Let $H=\pi_1(D^\circ_{\bar\Q})\subset\Delta_U$ and $K$ the kernel of $H\to\pi_1(D_{\bar\Q})^{\rm ab}/2$. Then $K$ is arithmetic normal and
\[
 \Delta_U/K=(\F_2[z]/z^6)\rtimes C_8,
\]
where a generator acts by $1+z$. This group has order $512$ and nilpotency class six. No section of $\Pi_U/K$ with $[t^2(1-t)]_8=[64a^2]_8$ matches the point-section images of the nine $x_p$ and ordinary or cusp-section images at every other place. There is a topological embedding of $\{0,1\}^{\mathbf N}$ into the ordinary completed pairs, each satisfying this eighth-power condition and having these nine centres and two infinitely supported coordinates. In particular none of these pairs is the image of a full Selmer section.
\end{theorem}

\begin{proof}
\emph{The proper obstruction.}
The other model $aW^4=F(T)=T(T-1)(T-h)$ has $t=4T(1-T)$ and inverse $T=h-4aW^4/t$. Over the algebraic closure the eighth-power model is connected by the order-one zero at $t=1$. The degree-four model is totally ramified at its three simple zeros and its triple pole. Riemann--Hurwitz gives genus three. Each of the four boundary points, including infinity $O$, is rational. The quaternion $(T-c,d)$ extends to $\alpha\in\mathrm{Br}(D)[2]$. At $T=c$ a residue root satisfies $W^4=-\rho^2$, by direct substitution. Hence $i=W^2/\rho$ has square $-1$ and $((1-i)W)^2=2\rho$; moreover $d/(2\rho)=(7Q_0/2)^2$. Thus the quadratic residue character is trivial at each point over $c$. The pole of $T-c$ has even order four. All other residues vanish since $d$ is constant and $T-c$ is a unit.

Every rational sheet over a prescribed $x_p$ has $T=T_p$ or $1-T_p$. When the first sheet exists, the second occurs precisely when $-1$ is a local fourth power, because $F(1-T)=-F(T)$. Existence of the first is also checked in the quartic construction below. At two, $d\equiv5\pmod8$ and $v_2(T_2-c)=-1$, so the unramified quadratic symbol has invariant $1/2$. At $3,13,23$ both entries are units. At $191$ the entry $d$ is a square. At $7,17,139$ the residues of $T_p-c$ are respectively $2,9,7$, each a nonzero square. At $r$ its squareclass modulo $r$ is that of $1146$, a square there. The alternative sheet is possible in $S$ only at $17,r$; at $17$ its residue is $8$, a square, and at $r$ it has the same residue $h-c$ since $T_r\equiv h$. These give zero in every case apart from two.

At an odd $p\notin S$ all the coefficients, the differences of $c$ from the three finite branch values, and $d,\rho$ are units. For negative $v_p(T)$ the equation implies $4\mid v_p(T)=v_p(T-c)$. At integral $T$ the symbol vanishes unless $T\equiv c$. In that case the preceding residue-root identity over $\F_p$ makes $d$ a square, so it again vanishes. At the three finite boundary points $T-c$ is a unit, and at infinity multiplication by $(W/T)^4$ represents it by a unit of residue $a^{-1}$. Thus the same evaluations hold at proper boundary points, including restrictions from arbitrary inertia splittings. The real evaluation vanishes since $d>0$.

\emph{The finite geometric group.}
Choose meridians $x,y$ over zero and one. The cyclic character has values $2,1$ on them. Change basis to $u=xy^{-2},v=y$. By Schreier's formula the cyclic subgroup kernel has free generators $v^j u v^{-j}$, $0\le j<8$, and $v^8$. Killing its squares and commutators gives an elementary two-group of rank nine; $v$ permutes the first eight generators cyclically and has square-class $v^8$ in the kernel. In this quotient $v$ has order $16$. Passing to the proper compactification kills four geometric meridians conjugate to $x^4,v x^4v^{-1},y^8,(xy)^8$, reflecting the two degree-four branches above zero and the single degree-eight branches above one and infinity. Denote the eight basis vectors by $u_j$, and put $e=v^8$. Expansion gives respectively $e+\sum_{j\ {\rm even}}u_j$, $e+\sum_{j\ {\rm odd}}u_j$, $e$, and $e+\sum_j u_j$ (the last uses $xy=uv^3$). Their span, already stable under the cyclic shift, has rank three. In $\F_2[C_8]=\F_2[z]/z^8$ with $z=v-1$ the even sum is $z^6$, so precisely $z^6,z^7$ and $e$ are killed. This yields the group in the statement; its commutators of length $j\ge2$ form $z^{j-1}(\F_2[z]/z^6)$. Geometric deck transformations and arithmetic conjugation preserve the cover kernel and permute boundary inertia groups up to conjugacy and unit powers. Thus its quotient by their normal closure and exponent-two abelianization are arithmetic invariant. In particular the combined eighth-power character descends.

Suppose there were a section with the stated data. Vanishing of the eighth-root torsor class makes it fix a sheet of the actual cover. After geometric conjugation it therefore lands in $\pi_1(D^\circ)/K$, the quotient of $\pi_1(D)$ with geometric kernel $J_D[2]$. The Abel map $P\mapsto[P-O]$ induces this identification: after complex comparison it induces the identity on the period lattice. The rational base point $O$ splits the extension, so the section gives $z_0\in H^1(\Q,J_D[2])$. At any completion an ordinary local section lifts to a rational point on the fixed covering sheet. For a cusp section this sheet belongs to a stable inertia orbit, giving a rational point on the normalized boundary; passing to the proper curve kills the inertia in its decomposition group. The finite conjugator can be lifted to $\Delta_U$, and the preimage of $\pi_1(D^\circ)/K$ is $\pi_1(D^\circ)$, so this comparison applies to the specified conjugacies. It follows that $z_{0,v}$ is the local two-Kummer class of $[P_v-O]$ for a proper point $P_v$ as above at each place. Twisting the pullback of $[2]:J_D\to J_D$ by $z_0$ exhibits the resulting adelic tuple as surviving abelian two-descent. Stoll's finite-level theorem for a proper curve with rational degree-one divisor then makes it orthogonal to $\mathrm{Br}(D)[2]$ \cite[Theorem 7.2 and Corollary 7.7]{Stoll2007}; here $O$ supplies the divisor. Its evaluations against $\alpha$ sum to $1/2$. This contradiction proves the exclusion.

\emph{Producing completed pairs on those nine fibres.}
Consider $C:T-i=a_i X_i^4$ for $i=0,1,h$, with all roots nonzero. The three radicals are geometrically independent by their valuations at separate zeros, and the resulting tame cover of degree $64$ has four inertia indices $4$, genus $33$, and $64$ boundary points. The same proof applies in residue characteristic outside $S$. For $p>4500$ and $p\notin S$, the Weil bound $p+1-66\sqrt p-64>0$ therefore gives an interior point with unit roots; choosing a lift of its centre and applying Hensel to its simple roots gives an ordinary local point. For the $610$ primes up to $4500$ and the additional prime $r$, the supplementary table gives rational $T_p$, including the prescribed ones, certifying all three fourth-power conditions. More precisely, for $b=(T_p-i)/a_i$, the valuation is divisible by four and its normalized unit is one modulo $16$ at two or satisfies $u^{(p-1)/\gcd(4,p-1)}=1\pmod p$ at odd $p$. Here is an independent bounded way to regenerate the table. For each of the nine primes use the specified centre. At each other prime try $R$, then $i+a_i p^e$ for $i=0,1,h$ and $e=-8,-4,4,8$, then $h+(R-h)s^2p^4$ for $1\le s\le21$, then $T=1,\ldots,p-1$. Skip the marked values and $c$; require the three displayed fourth-power tests and, for every unramified boundary generator $b$ described below that is a nonsquare mod $p$, require $8\mid v_p((T-i)/a_i)$. Take the first survivor. The number of primes with a survivor is $611$, checked using integer valuations and modular exponentiation. These are necessary and sufficient by Hensel and the structure of dyadic units. At infinity take $R$, with roots $(-1,1,1/\sqrt{Q_0})$.

At each finite boundary $i$, for arbitrary exponents $4\mid n_j$ and coefficients changed by fourth powers, consider the common abelian field of the roots at $T=i$ of all equations other than the $i$th. It equals respectively
\[
 B_0=\Q(\sqrt{-1146},\sqrt{-382}),\quad B_1=\Q(\sqrt{382}),\quad
 B_h=\Q(\sqrt{191},\sqrt{-573}).
\]
Indeed these are the quadratic spans of $(i-j)/a_j$, $j\ne i$, and none contains $\sqrt{-1}$. All mixed factors contain these square roots. Each equal-exponent tuple for $n=\operatorname{lcm}n_j$ maps by powers to a mixed tuple, so its common field contains the mixed common field. Corollary~\ref{cor-puncture-squareclass-field} gives exactly the stated quadratic span for the equal-exponent problem. Changing coefficients by fourth powers leaves those quadratic spans unchanged.

For each $i$ the sum of the symbols of its chosen initial root $X_i$ against the characters of $B_i$ can be made zero. At two the three ratios have valuation zero and unit $17\bmod32$; choose the roots congruent to $5,3,5\bmod8$. The rows of Hilbert bits against the displayed generators are $(1,1)$, $(0)$, $(0,0)$, just as at infinity by the chosen signs. At $3,191$ take the given unit roots with square residue, achievable by a sign since these primes are $3\bmod4$. The fields are unramified at all remaining finite primes. There the certificate verifies, for each $b$ defining a generator of $B_i$, that $v_p((T_p-i)/a_i)/4$ is even whenever $b$ is a nonsquare modulo $p$. At the unlisted good primes all roots are units. Thus the real and dyadic rows cancel, and only the first coordinate needs a signed initial step.

We detail a single refinement. To change $X_i=uY_i^m$ and retain all old data in a finite controlled set, enlarge this set before choosing $u$. Include the new exponent, all coefficient and collision primes, ramification in the boundary splitting field, and every prime up to $(8D'+8)^2$, with $D'=m\prod_j n_j$. At any added prime use a previous unit-root ordinary point outside the previous controlled set. The bound at each stage follows since independent distinct zeros give degree $D'$, four branch values, genus with $2g-2\le2D'$, and at most $4D'$ boundary points; this proves $p+1-2g\sqrt p-4D'>0$ beyond that bound. Reductions are tame with these same data when $p$ divides none of the parameters. Initial enlargements beyond $4500$ use the bound for the initial good curve. At each good prime where a residue point has been chosen, vary its rational centre inside the same residue disc if needed to avoid $c$, lifting the roots again by Hensel. Put every divisor of a nonzero $c-i$ among the controlled primes. Thus at a fresh coefficient prime, reduction to an old mark automatically avoids $c$.

Let $b_0$ be the rational number with the sign of the chosen real root, valuation $v_p(X_i)$ at controlled primes, zero elsewhere. With $M$ a product of sufficiently high powers of the controlled primes, the CRT unit $X_i/b_0\bmod M$ restricts trivially to $B_i$: subtract reciprocity for $b_0$ from the zero global root-symbol sum. Use the stabilizer calculation in the proof of Theorem~\ref{thm-puncture-finite-character-test} on the actual mixed boundary fibre. In its splitting field composed with $\Q(\mu_M)$, the cyclotomic images of root stabilizers generate $\mathrm{Gal}(\Q(\mu_M)/B_i)$. Thus finitely many distinct fresh primes with residue roots have product equal to this CRT unit modulo $M$, and we can include an extra completely split prime. Define $u$ to be $b_0$ times their product. At controlled places the root $Y_i=(X_i/u)^{1/m}$ exists arbitrarily close to one as the CRT precision increases, and is itself a local square. All other roots and the centre are unchanged. Take the positive real root after matching the initial sign. At each new prime take $Y_i=1$, $T=i+a_i u^{n_i}$; the fixed residue roots at $i$ lift all the other coordinates. All newly chosen roots are units at unramified primes and have zero individual symbols. Elsewhere the bound gives unit roots. This preserves local solubility, keeps controlled centres exactly and, after the first refinement of $X_0$, makes every root-symbol zero separately. All fresh coefficient primes are now controlled and can be kept out of every subsequent fresh support. Their retained roots are units.

Refine the coordinates successively in cycles of factors $m=2,3,\ldots$, with coefficient update $a'_i=a_i u^{n_i}$ and $n'_i=mn_i$. The successive power classes thus stabilize modulo each fixed exponent and give classes $A_i$, equal locally to $[T_p-i]$ since each $p$ is eventually controlled. Each coordinate acquires permanently nonzero valuations at its own extra fresh primes, with the other coordinates units. Push the classes to the tripod by
\[
 A=-4A_0A_1,\qquad B=4A_h^2.
\]
They are ordinary at $x_p=4T_p(1-T_p)$ with the prescribed nine centres, have two infinite supports, and $[A^2B]_8=[64a^2]_8$ since $A_i/a_i$ is a fourth power in the completion.

For the binary choices, before refining coordinate zero in each cycle take a fresh prime $q$ split in all three $B_i$ and the current boundary splitting field at $T=0$, beyond the newly required bound. In one child choose $T_q=a_0^{\mathrm{cur}}q^{n_0}$, $X_0=q$, and lift unit roots at the other two coordinates by the split boundary fibre. In the other child choose a point with all roots units by the bound. Include $q$ in the controlled set before selecting the multiplier. All symbols there vanish by splitting even for the nonunit root. Thus these two changes give $v_q(A)=n_0$ and $0$ permanently, certifying distinctness at the first place of disagreement. Fix any valid choices at each node of this countable tree. Once the current exponents are divisible by a given integer, all descendant classes agree modulo that integer. Thus the map is continuous for the inverse limit of the discrete power quotients, and is an embedding by compactness and Hausdorffness.

Finally, a full Selmer section with one of the displayed completed pairs must be ordinary at every finite place: in a cusp packet one of $B,A,-A/B$ is one, whereas an ordinary interior point gives a different value for each of the three corresponding units. Local Kummer injectivity also forces its ordinary centre to equal the stated $x_p$. It would therefore give an excluded section in the quotient. This proves the last assertion.
\end{proof}

\begin{corollary}\label{cor-sel-harmonic}
For each source triple in this construction the completed coordinates at $0,1,1/2$ are everywhere ordinary, but the same local centres cannot acquire a completed coordinate for $c=-338/191$.
\end{corollary}
\begin{proof}
At the chosen centres the symbols $(T_p-c,d)$ sum to $1/2$ by the proper-curve computation. The construction avoids $c$ at each retained centre, so these local symbols are defined on nonzero numbers. A completed new coordinate would give a rational squareclass with these local symbols at every place, contradicting global reciprocity.
\end{proof}

\section{Unbounded integral obstructions above a single rational point}
\label{sec-sel-nil}
We return to the full arithmetic action. For $p=37$ choose the tangent at zero towards one to identify the geometrically pro-$p$ extension with $F\rtimes G_\Q$, where $F$ is free pro-$p$ on the standard inertia generators $x,y$. Write $F_1=F$, $F_{i+1}=\overline{[F,F_i]}$, $L_i=F_i/F_{i+1}$, $E_i=(F/F_{i+1})\rtimes G_\Q$. The central obstruction of a section of $E_{i-1}$ lies in $H^2_{\mathrm{cts}}(G_\Q,L_i)$, computed with continuous cochains and the compact coefficient topology. Fixing the predecessor matters even for the pair $([37],[-36])$, which comes from an actual point.

\begin{theorem}[Full Bernoulli order]\label{thm-sel-nil}
For each $w=32+36j$, $j\ge0$, put $M_w=37^{v_{37}(B_w/w)}$, with $B_1=-1/2$. There are pairwise geometrically nonconjugate sections $s_{w,a}$ of $E_{w-1}$ indexed by $a\in\Z_{37}$ with the class-$(w-2)$ projection of the point $37$. The next integral obstruction is $a\Omega_w$, where $\Omega_w$ has exact order $M_w$. Thus exactly the indices in $M_w\Z_{37}$ lift. The orders are unbounded, and $M_{284}=37^2$. Every one of these obstructions vanishes integrally at each completion and vanishes globally after every finite reduction of the central coefficient module. A nonzero obstruction therefore gives everywhere local lifts and separate finite-central lifts, but no compatible family of the latter above that fixed integral predecessor.
\end{theorem}

\begin{proof}
\emph{Scalar cohomology.}
Put $p=37$, $S=\{p,\infty\}$ and $S'=S\cup\{2,3\}$. Write $G_R$ for the group unramified outside $R$. The odd-primary integral comparison identifies $H^i(G_S,\Z_p(k))$ for $i=1,2$ and $k\ge2$ with the $p$-adic $K$-group in degree $2k-i$ of $\Z[1/p]$ \cite[VI.8.2 and its proof]{Weibel}. On the arithmetic scheme this follows by passing from finite coefficients to the inverse limit, since fixed-$S$ finite-module cohomology is finite \cite[II.2.9]{Milne}. Localization at $p$ preserves the $p$-part of these groups by the finite-field calculation. At weight $32$, $K_{62}(\Z)\{37\}\simeq\Z/37$ \cite[Examples VI.10.3]{Weibel}. For every $w$ under consideration compact third cohomology vanishes by $p$-cohomological dimension two and finite-level finiteness. Thus the reduction of $H^2(G_S,\Z_p(w))$ modulo $p$ is $H^2(G_S,\F_p(w))$, independent of $w$ modulo $36$. It has dimension one at $w=32$. Nakayama and the odd-part order formula \cite[VI.10.1]{Weibel} give a cyclic group of order $M_w$: the contribution in degree $2w-1$ is a roots-of-unity factor of order prime to $37$ since $36\nmid w$. Adding primes two and three changes no $p$-part by localization since $2^{w-1},3^{w-1}\equiv22,30\pmod{37}$.

Vandiver's assertion at $37$ is a verified finite calculation \cite[\S4]{BH}. The even irregular indices below $36$ consist only of $32$ by the Bernoulli recurrence. In the cited unit criterion take $q=149$, $z=5$ of order $37$ modulo $149$. The product $\prod_{j=1}^{18}(z^j-z^{-j})^{j^4}$ is $87\pmod{149}$, whose fourth power is $6$. Hence the criterion holds. It gives $K_{4a}(\Z)\{37\}=0$ for every $a>0$ by \cite[VI.10.9]{Weibel}, in particular $H^2(G_S,\Z_p(w-1))=0$. Reduction of $H^1(G_S,\Z_p(w-1))$ onto the corresponding mod-$p$ group is surjective. The integral group is free of rank one: Borel's rank gives one, and its $p$-torsion is zero by the coefficient sequence since $H^0(G_S,\F_p(w-1))=0$.

\emph{An actual generating cup.}
Over $K=\Q(\zeta_{37})$, write $\omega$ for the residual cyclotomic character. McCallum--Sharifi evaluate a nonzero cup of cyclotomic $p$-units $\eta_{31},\eta_{37}$: the coefficient of $[x_{31},x_{37}]$ in their relation is $-1$ \cite[Theorem 7.5, Theorem 8.2, Corollary 8.3]{MS}. Their $\eta_i$ is the $\omega^{37-i}$-projection of $1-\zeta_{37}$ modulo powers. Restriction and averaging over the group of order $36$, after identifying the Tate basis over $K$, identify rational classes with coefficients $\F_p(w-1)$ with the $\omega^{1-(w-1)}=\omega^6$ eigenspace of $H^1(G_{K,S_K},\mu_p)$. Thus $\eta_{31}$ descends and lifts to a primitive integral class $c\in H^1(G_S,\Z_p(w-1))$. The trivial-character projector gives $\eta_{37}^{36}=37$ modulo $p$th powers by the norm of $1-\zeta_{37}$. The reduction of $\kappa(37)\cup c$ restricts to $-\kappa(\eta_{37})\cup\kappa(\eta_{31})$, nonzero by the evaluated pairing. It generates the cyclic group of order $M_w$.

Inflation from $G_{S'}$ to $G_\Q$ in integral degree two and weight $w$ is injective. In fact, if an inflated normalized cocycle is $\delta b$, its primitive restricted to the kernel of $G_\Q\to G_{S'}$ is an equivariant homomorphism by the coboundary equation. Its restriction to inertia at $q\notin S'$ factors through the pro-$p$ tame quotient. Frobenius conjugation gives $(q^w-q)b(\tau)=0$. Torsion freeness kills the image, and these inertia groups normally generate the kernel. The same equation then gives $b(gn)=b(g)$ on its cosets, so $b$ descends continuously.

\emph{The two adjacent central degrees.}
Integral Hall collection gives $F/F_{r+1}$ coordinates in $\Z_p$, and $L_i$ is the degree-$i$ free Lie module on $X,Y$, of rank $\frac1i\sum_{d\mid i}\mu(d)2^{i/d}$ \cite[\S4, Theorem 4.1]{Hall}. Indeed ordered basic commutators have unique integral exponents in the discrete free nilpotent group. Their rational collection polynomials are integral on integer points and extend continuously to the $p$-adic coordinates. Truncated integral Magnus coefficients give finite $p$-group quotients separating these coordinates. Conversely every finite $p$-group of exponent $p^a$ kills ordered words all of whose exponents lie in $p^a\Z$. This identifies the coordinate topology with pro-$p$ completion. Every degree-$i$ bracket has arithmetic weight $\chi^i$.

For $n\ge2$ the module $F_n/F_{n+2}$ splits equivariantly into its two successive grades. Indeed the tangential action has $gx=x^{\chi(g)}$, $gy=f_g^{-1}y^{\chi(g)}f_g$, $f_g\in F_2$ \cite[\S2, equation~(2.1) and the following paragraph, author p.~7]{NS}. The involution $x\mapsto x^{-1},y\mapsto y^{-1}$ commutes with this action modulo $F_3$. Substituting a weight-three correction in a weight-$n$ commutator changes it only in weight at least $n+2$. The involution consequently commutes with the action on $F_n/F_{n+2}$, abelian since $2n\ge n+2$. Its two integral projectors $(1\pm\iota)/2$ split the two grades, of opposite parity. This avoids any restriction on the nilpotency class.

\emph{The deformation and its defect.}
Take $n=w-1$, $v=(\operatorname{ad}X)^{w-2}Y\in L_n$, and lift it to $\widetilde v$ in the indicated summand. Let $z_g$ be the geometric cocycle of the point $37$, with abelian class $\kappa(37)X+\kappa(-36)Y$. In class $w-1$ replace $z_g$ by $(a c(g)\widetilde v)z_g$, writing the high-weight subgroup additively. Since its image is central in that class, this is a cocycle. Use the same expression as a set lift one class further. Conjugation by $z_g$ adds $[z_g^{(1)},v]$ to $\widetilde v$. The terms of weight $w-1$ commute with each other, and the scalar action on the chosen lift is exact. Thus, with commutator $[u,v]=uvu^{-1}v^{-1}$, the cohomology class of the defect is
\[
 a\big((\kappa(37)\cup c)[X,v]+(\kappa(-36)\cup c)[Y,v]\big).
\]
Both coordinates inflate from $G_{S'}$, so $M_w$ kills this vector. The coefficient of the associative word $X^{w-1}Y$ is precisely the generating cup. Indeed it is one in $[X,v]$ and zero in $[Y,v]$. Integral inflation is injective, so the vector at $a=1$ has exact order $M_w$. Correcting a continuous set lift by a central cochain shows that vanishing of this class is necessary and sufficient for a lift. A conjugator between two displayed sections maps to a stabilizer in class $w-2$. A nonzero lowest-weight part of a stabilizer would be invariant under $\chi^i$ for some $i>0$, impossible on a free module. Thus the conjugator lies in the last central grade and changes the cocycle by a coboundary. The coefficient of $X^{w-2}Y$ detects $(a-b)c$, so $a=b$ by torsion freeness.

Finally the Bernoulli recurrence gives $B_{32}/32\equiv37$ and $B_{68}/68\equiv814\pmod{37^2}$, and $v_{37}(B_{284}/284)=2$. The divided difference is $21\pmod{37}$ after division by $37$. Kellner's nonsingular irregular-pair lifting theorem \cite[Theorem 3.1]{Kellner} gives weights in this progression with $p^d\mid B_w/w$ for each $d$, proving unboundedness.

\emph{Finite and local invisibility.}
Write $M=\Z/p^h(w)$, $M^D=\Z/p^h(1-w)$. A locally trivial cocycle in $H^1(G_\Q,M^D)$ factors through a finite Galois quotient containing its scalar action. Chebotarev gives $c(g)\in(g-1)M^D$ for every element, since this condition is invariant under conjugacy. The cocycle vanishes on the scalar kernel and descends to a cyclic group, as $(\Z/p^h)^\times$ is cyclic. Subtract a coboundary to make it vanish on a generator. Hence localization in this degree is injective. By Poitou--Tate duality \cite[I.4.10(a)]{Milne}, localization is injective in degree two for $M$. Fixed-$S'$ classes reduce locally to zero outside $S'$ by the cohomological dimension one of the unramified quotient. At $37$ dual invariants vanish by the nontrivial Teichm\"uller character $1-w$; at two and three they vanish by the displayed residues. At infinity the coefficients have odd order. Therefore every global finite reduction vanishes. At each local field the finite first-cohomology groups are finite, so the inverse-system derived limit in degree one vanishes \cite[I, Corollary 2.3]{Milne}. Integral local degree two thus injects into the limit of finite reductions. This proves local integral vanishing. A compatible family of lifts to the finite central pushouts would define a continuous lift to their inverse limit, the integral central extension. This contradicts the evaluated obstruction whenever $M_w\nmid a$.
\end{proof}

Wickelgren related central obstructions of nilpotent sections of the tripod to Massey products \cite{Wickelgren,WickelgrenThree}. The scalar cup used here is McCallum--Sharifi's published calculation. The additional statements are its realization on the specified predecessors in every indicated weight, its exact order, and the distinction between the compatible and the separate lifting conditions.

\section{Prescribed integral depth at all coefficient primes}
\label{sec-sel-all-depth}
A finite geometric quotient and an integral nilpotency class impose different tests. Here the class is fixed in advance, all its central lattices are integral, and every coefficient prime occurs. Write $G=G_\Q$, $F_\ell$ for the free pro-$\ell$ geometric group, $N_{r,\ell}=F_\ell/\Gamma_{r+1}F_\ell$, $E_{r,\ell}=N_{r,\ell}\rtimes G$, and abbreviate the subscript $37$. Use the tangent from zero to one for these actions. Write $S=\{37,\infty\}$ and $S'=\{2,3,37,\infty\}$, $T=\Z_{37}(32)$, and $\kappa$ for the pro-$37$ Kummer class. In this section an ordinary completed pair has signs $(+,-)$ and is realized by an ordinary point at every finite place. The sections constructed below match the prescribed abelian pair. Their higher localizations have no additional point condition. A Magnus congruence through class $R$ means equality in the truncated integral noncommutative power series in $X,Y$, reduced modulo the stated integer. For a rational point $t$ the two coordinates are $[t]$ and $[1-t]$.
\begin{theorem}[Finite-depth ordinary pairs and later empty fibres]
\label{thm-nil-allprime}
Put $\widehat N_R=\prod_\ell N_{R,\ell}$ and
$\widehat E_R=\widehat N_R\rtimes G$.
For every finite $R\ge32$, integer $N\ge1$, and finite set
$W\subseteq\{32+36j:j\ge0\}$ whose elements are at most $R$,
there exist an ordinary completed pair $(A,B)$ with both prime
supports infinite and a continuous section $\sigma_R$ of
$\widehat E_R\to G$ with that abelianization. Its representatives
can be chosen to agree with the point-$37$ section in the finite
arithmetic Magnus quotient modulo $N$. Both $A/[37]$ and $B/[-36]$
are global $N$th powers in $\widehat{\Q^\times}$.

For every $w\in W$ there is a separate family
$(\tau_{w,a})_{a\in\Z_{37}}$ of pairwise geometrically
nonconjugate sections through class $w-1$. Their zero member is
the projection of $\sigma_R$, and all members have its class-$(w-2)$
projection and the same abelianization $(A,B)$. Their obstruction
to class $w$ is $a\Omega_w$, supported only at coefficient $37$,
where $\Omega_w$ has exact order $M_w$ as defined in
Theorem~\ref{thm-sel-nil}. Such a lift exists exactly when
$a\in M_w\Z_{37}$. Compatibility of the separate twists as $w$
varies is not asserted. The finite-support point families in
Theorem~\ref{thm-sel-nil} also have this full-pronilpotent
interpretation.

These choices may additionally be made so that the pair has no full
geometrically pro-$37$ section. There is a finite prime $q$ with
$e=v_q(A)>0$ such that the least empty pro-$37$ class $r_{37}$
and the least empty full-pronilpotent class $r_{\rm nil}$ satisfy
\[
 R<r_{\rm nil}\le r_{37}\le10\bigl(37^{v_{37}(e)+1}-1\bigr).
\]
The pair may depend on $R,N,W$; $W$ may be empty. Existence of
one ordinary infinite-support pair surviving every depth remains open.
\end{theorem}
\section{Ordinary infinite-support predecessors}\label{sec-nil-infinite}

We construct locally ordinary completed pairs with infinite support and carry out the continuous correction argument through any prescribed finite class.

\begin{theorem}\label{thm-nil-infinite}
For every prescribed finite integer $R\ge32$, there is an ordinary pair $(A_R,B_R)\in(\widehat{\Q^\times})^2$ with both coordinates of infinite prime support and a continuous integral pro-$37$ section $\sigma_R$ through class $R$ whose abelianization is its $37$-primary image.
The class-$31$ projection of $\sigma_R$ belongs to a family $(\tau_a)_{a\in\Z_{37}}$ of pairwise geometrically nonconjugate class-$31$ sections, all with this same abelianization and the same class-$30$ projection, for which
\[
                    \operatorname{ob}_{32}(\tau_a)=a\Omega.
\]
Here $\Omega$ is the exact order-$37$ vector in Theorem~\ref{thm-sel-nil}, and $\tau_0$ is the projection of $\sigma_R$.
Thus $\tau_a$ lifts to class $32$ if and only if $a\in37\Z_{37}$.
The pair and its section may depend on $R$.
No higher local point-matching condition, or lift through all classes for one fixed pair, is asserted.
\end{theorem}

We first isolate why a suitably divisible infinite product preserves the cup used above.
Throughout this section $c$ is the integral class in the generating cup calculation in Theorem~\ref{thm-sel-nil}.

\begin{lemma}\label{lem-nil-cupstable}
Let $u\in H^1_{\cts}(\GQ,\Z_{37}(1))$ have valuation coordinates $u_q\in\Z_{37}$.
Suppose that, for $q\ne37$,
\[
 u_q=(q^{31}-1)b_q,\qquad b_q\in\Z_{37},\qquad b_q\longrightarrow0.
\]
Then $37(u\cup c)=0$ in $H^2_{\cts}(\GQ,T)$.
Consequently, if $37\mid C$ and
$A=[37]U^C$, $B=[-36]V^C$, where the valuation coordinates of $U,V$ satisfy this condition, then
\[
 \kappa(A)\cup c=\kappa(37)\cup c,\qquad
 \kappa(B)\cup c=\kappa(-36)\cup c.
\]
Here completed multiplicative classes are projected to their $37$-primary Kummer classes.
\end{lemma}
\begin{proof}
For a rational prime $q\ne37$, the cup $\kappa(q)\cup c$ is defined over $G_{S\cup\{q\}}$.
Integral localization identifies the quotient of its second cohomology by the image from $G_S$ with a subgroup of
\[
 H^1(\F_q,\Z_{37}(31))=\Z_{37}/(q^{31}-1).
\]
This also follows from Quillen localization, the finite-field group $K_{61}(\F_q)=\Z/(q^{31}-1)$, and the integral comparison already used above.
As $H^2(G_S,T)$ is killed by $37$, we have
\[
 37(q^{31}-1)(\kappa(q)\cup c)=0.
\]
Choose continuous integral Kummer cocycles $k_q$ and a continuous representative of $c$.
For each $q\ne37$, choose a continuous integral one-cochain $z_q$ with
\[
 \delta z_q=37(q^{31}-1)(k_q\cup c).
\]
Every value of every $z_q$ has $37$-adic norm at most one.
Thus $\sum_{q\ne37}b_qz_q$ converges uniformly to a continuous cochain, and its coboundary is
$37(\sum_{q\ne37}u_qk_q)\cup c$.
The Kummer description of $\Q^\times$ identifies $u$ with this sum plus $u_{37}k_{37}$; the sign has trivial $37$-primary image.
The remaining cup $37u_{37}(k_{37}\cup c)$ is a coboundary by the generating cup calculation in Theorem~\ref{thm-sel-nil}.
This proves the first assertion and hence the two equalities.
Uniform convergence of integral primitives is essential here: a finite-coefficient approximation by itself would not prove the assertion.
\end{proof}

\subsection{A variable-exponent construction based at thirty-seven}
We give the arithmetic construction and the continuous lifting argument, including the compatibility of the prime choices.
No local point-matching assertion for the higher sections is inferred from ordinarity of their abelian pair.

\begin{lemma}\label{lem-nil-radical37}
Suppose $16\cdot3\cdot37\mid n$ and put $F=\Q(\mu_n)$.
Let $a=37u^{24}$, $b=-36v^{24}$, $c_0=w^{24}$, where $u,v,w$ are positive rational numbers with zero valuations at $2,3,37$.
The three Galois extensions
\[
 F((b/c_0)^{1/n}),\qquad F((a/c_0)^{1/n}),\qquad
 F((-a/b)^{1/n})
\]
have maximal abelian subfield $F$.
Their degrees over $F$ are respectively $n/4,n/2,n/2$.
\end{lemma}
\begin{proof}
The positive radicands have square roots in $F$, since $\sqrt{37},\sqrt6\in F$.
Neither is a fourth power there: a fourth root, after dividing by rational powers and elements of $F$, would put $37^{1/4}$ in an abelian extension of $\Q$.
Its real quartic field is not normal, which is impossible in an abelian extension.
No odd-prime radical can lie in $F$ either: the valuation at $37$ is one, so its real radical has that odd prime degree and has nonreal conjugates.

For the negative radicand $-36(v/w)^{24}$, a fourth root is
$\zeta_8\sqrt6\,(v/w)^6\in F$.
An eighth root would, since $\zeta_{16}\in F$, put $6^{1/4}$ in $F$ after division by $\zeta_{16}(v/w)^3$.
The real quartic field of $6^{1/4}$ is again nonnormal.
An odd-prime radical is excluded by its valuation two at $2$, which is prime to every odd prime.
Kummer theory gives the displayed degrees. Explicitly, if the order of the cyclic kernel were $m<n$, the $m$th power of a chosen $n$th root would belong to $F$, making its radicand an $(n/m)$th power there. The preceding root exclusions give precisely the stated values of $m$.

Let $H$ be this cyclic kernel and $G$ the Galois group over $\Q$.
Conjugation on $H$ has cyclotomic multiplier, so $[H,G]=2H$: every multiplier is odd and complex conjugation supplies $-1$.
In the positive cases, the field fixed by $2H$ contains $37^{1/4}$.
In the negative case it contains $6^{1/4}$.
These assertions follow by taking the $(|H|/2)$th power of the chosen radical and dividing by the same elements of $F$ used above.
Consequently $G/2H$ is not abelian, since every subfield of an abelian extension is normal.
As $G/H$ is abelian and $H/2H$ has order two, this forces $[G,G]=H$.
The maximal abelian subfield is therefore exactly $F$.
\end{proof}

\begin{lemma}\label{lem-nil-variableshell}
Fix $d\ge2$, $24\mid C$, and $h\ge2d^2$ at least every prime divisor of $C$.
Put $n=h!$, $D=Cd!n^d$ and
\[
 E(z)=Cn\prod_{k=2}^d(z^k-1).
\]
For $p\mid n$, write $v=v_p(n)$, $e=v_p(d)$, and set $a_p=1$ for odd $p$, $a_2=2$.
Write $F_p(z)=\exp(E(z)\log z)$. This is a congruence-preserving bijection
\[
 1+p^v+p^{v+a_p}\Z_p
 \longrightarrow F_p(1+p^v)(1+p^{W_p}\Z_p),\qquad
 W_p=v_p(C)+(d+1)v+v_p(d!)+a_p+e.
\]
On this shell $v_p(E(z))=v_p(D)$ and $W_p\le2v_p(D)$.
For $p\nmid n$, a Teichmuller unit $\omega$ with $\omega^k\ne1$ modulo $p$ for $2\le k\le d$, and a fixed exponent class $e_0$ modulo $p-1$, the map
\[
 z\longmapsto\omega^{e_0}\exp(E(z)\log(z/\omega))
\]
is a congruence-preserving bijection from $\omega(1+p\Z_p)$ to $\omega^{e_0}(1+p\Z_p)$.
Both maps equal the ordinary power $z^{E(z)}$ on positive integer inputs with the stated exponent congruence.
\end{lemma}
\begin{proof}
For $z=1+p^vu$ factor
\[
 E(z)\log z=Cn\,d!\,p^{dv}u^dH(u),\qquad
 H(u)=\prod_{k=2}^d\frac{(1+p^vu)^k-1}{kp^vu}
                    \frac{\log(1+p^vu)}{p^vu}.
\]
We have $H\in1+p^{e+1}\Z_p\langle u\rangle$.
Indeed the coefficient indexed by $j\ge2$ in a polynomial factor has valuation at least $v(j-1)-v_p(j)$, by $\binom{k}{j}/k=\binom{k-1}{j-1}/j$; the logarithmic factor has the same estimate.
For $p\le d$, $v\ge\lfloor h/p\rfloor\ge2d$ absorbs the possible denominators.
For $p>d$, $e=0$ and the estimates are immediate; the logarithmic coefficients tend to zero.

Set $u=1+p^{a_p}t$.
The expansion has the form
\[
 u^dH(u)=H(1)+p^{a_p+e}(\lambda t+pG(t)),\qquad
 \lambda\in\Z_p^\times,\quad G\in\Z_p\langle t\rangle.
\]
For the binomial terms this follows from $v_p\binom dj\ge e-v_p(j)$ and $a_p(j-1)-v_p(j)\ge1$ for $j\ge2$.
After subtracting its constant term, the factor $H-1$ has the same extra divisibility.
The map $t\mapsto\lambda t+pG(t)$ is bijective by the contraction $t\mapsto\lambda^{-1}(y-pG(t))$.
Logarithm and exponential are inverse isometries on the indicated domains.
This proves the image and congruence claims.
Factoring each $z^k-1$ gives $v_p(E(z))=v_p(D)$, and
\[
 2v_p(D)-W_p=v_p(C)+(d-1)v+v_p(d!)-a_p-e\ge0.
\]
For $p\nmid n$, write $z=\omega(1+pt)$.
The logarithm of the output divided by $p$ is $E(\omega)t+pG_0(t)$, with $E(\omega)$ a unit; the same contraction applies.
The exponent class modulo $p-1$ is held fixed separately, as required for the integer-power identity.
\end{proof}

\begin{proposition}\label{prop-nil-ordinary37}
Fix $d\ge2$, $24\mid C$, and $J\ge\max(37,2d^2)$ at least every prime divisor of $C$.
Put $n_j=(j+J)!$ and $E_j(q)=Cn_j\prod_{k=2}^d(q^k-1)$.
There are pairwise distinct primes $q_j,r_j,s_j$, all different from $2,3,37$, for which
\[
 A=37\prod_{j\ge0}\frac{q_j^{E_j(q_j)}}{s_j^{E_j(s_j)}},\qquad
 B=-36\prod_{j\ge0}\frac{r_j^{E_j(r_j)}}{s_j^{E_j(s_j)}}
\]
are an ordinary completed pair with both coordinates of infinite support.
The ratios $A/[37]$ and $B/[-36]$ are global $C$th powers, also represented by the products with their exponents divided by $C$.
\end{proposition}
\begin{proof}
Write $D_j=Cd!n_j^d$, $B(D)=(D+1)^4$ and $H_j(p)=2v_p(D_j)+j+3$.
Starting at $(a_0,b_0,c_0)=(37,-36,1)$, maintain coefficients
\[
 a_j=37u_j^{24},\quad b_j=-36v_j^{24},\quad c_j=w_j^{24}
\]
with disjoint new prime supports, and two invariants:
\[
 a_jX^{D_j}+b_jY^{D_j}=c_jZ^{D_j}
       \text{ has a solution in }(\Z_p^\times)^3\text{ for every }p,
\]
\[
 v_p(a_j+b_j-c_j)\ge H_j(p)\quad\text{if }p\le B(D_j).
\]
The initial triple satisfies both at $(1,1,1)$.

At stage $j$ choose $P\ge B(D_{j+1})$ larger than all old support primes.
For each $p\le P$ choose a precision $L_p$ with
\[
 L_p\ge H_{j+1}(p),\qquad p^{L_p}>P,\qquad
 L_p\ge v_p(n_j)+a_p\quad(p\mid n_j).
\]
We choose three residue classes for the future prime variables, processing $p\le P$ in increasing order.
If $p\mid n_j$, use the shell in Lemma~\ref{lem-nil-variableshell}.
If $p\nmid n_j$, require a nonzero residue $z$ with $z^k\ne1$ for $2\le k\le d$.
The forbidden set has size less than $d^2<p/2$, so such residues exist.

When $p$ is reached, the earlier congruences determine each variable modulo $p-1$: every prime-power divisor of $p-1$ has smaller underlying prime and is at most $P$.
Thus the three values $e_i=E_j(z_i)\bmod(p-1)$ are already fixed.
The exact valuations in Lemma~\ref{lem-nil-variableshell} give
\[
 \gcd(e_i,p-1)=\gcd(D_j,p-1),\qquad
 (\F_p^\times)^{e_i}=(\F_p^\times)^{D_j}.
\]
For a prime dividing $p-1$ but not $n_j$, both exponent valuations are zero by the forbidden-residue condition.
Every forbidden residue has order dividing some $k\le d$; this order divides $D_j$, so all forbidden residues map to one under the relevant powers.

We solve the local equation $a_jF_1(z_1)+b_jF_2(z_2)=c_jF_3(z_3)$.
For $p\mid n_j$, the three shell images are the same multiplicative coset, hence the same additive ball of radius $p^{-W_p}$.
At its common centre the error is $(a_j+b_j-c_j)F_p(1+p^{v_p(n_j)})$, divisible by $p^{W_p}$.
At least one coefficient is a unit; varying that output cancels the error, and the shell bijection gives its input.
If $p\nmid n_j$ and $p\le B(D_j)$, choose a common value in $(\F_p^\times)^{D_j}$ different from one when possible.
It has no forbidden preimage; if the image has one element, the forbidden-set bound still leaves a permitted preimage.
The three output balls coincide, and their error is divisible by $p$; again a unit coefficient cancels it.
If $p>B(D_j)$, use the invariant unit solution and scale all three coordinates by one common unit so that none of its three $D_j$th-power residues is one.
There are at most three forbidden scaling powers, whereas $(p-1)/\gcd(D_j,p-1)>3$.
The local bijections therefore attain the three required output values.
This includes old support primes above $B(D_j)$.
Replacing the resulting inputs by residues modulo $p^{L_p}$ preserves the required error precision and the earlier choices.

The resulting CRT classes modulo $M=\prod_{p\le P}p^{L_p}$ are units and equal one modulo $n_j$.
By Lemma~\ref{lem-nil-radical37}, each of
\[
 \Q(\mu_{n_j},(b_j/c_j)^{1/n_j}),\quad
 \Q(\mu_{n_j},(a_j/c_j)^{1/n_j}),\quad
 \Q(\mu_{n_j},(-a_j/b_j)^{1/n_j})
\]
intersects $\Q(\mu_M)$ exactly in $\Q(\mu_{n_j})$.
Thus its identity automorphism and the chosen CRT cyclotomic automorphism agree on their intersection.
They define an element of the compositum Galois group.
Chebotarev \cite[Theorem 8.31]{ant} gives arbitrarily large distinct primes $q,r,s>P$ in these classes splitting in the respective radical fields.
Put
\[
 a_{j+1}=a_jq^{E_j(q)},\qquad b_{j+1}=b_jr^{E_j(r)},\qquad
 c_{j+1}=c_js^{E_j(s)}.
\]
The twenty-fourth-power forms and disjoint support persist.

At $p\le P$ the new error has valuation at least $H_{j+1}(p)>2v_p(D_{j+1})$.
Hensel's lemma, varying a coordinate with unit coefficient at $(1,1,1)$, gives a unit solution for exponent $D_{j+1}$.
At a new prime $Q\in\{q,r,s\}$ the imposed shells give
\[
                       \gcd(D_{j+1},Q-1)=n_j.
\]
Indeed the valuations of $Q-1$ at prime divisors of $n_j$ equal their valuations in $n_j$; every new prime divisor of $D_{j+1}$ is at most $j+J+1\le P$, and its forbidden-residue condition excludes $Q\equiv1$ there.
Consequently the $D_{j+1}$th and $n_j$th power images in $\F_Q^\times$ coincide.
At $q$ the split radical supplies the power residue $c_j/b_j$; at $r$ it supplies $c_j/a_j$; at $s$ it supplies $-b_j/a_j$.
The other new prime powers are $n_j$th powers.
Setting two coordinates to one and applying simple-root Hensel therefore gives the required unit solution at each new prime.

At any other prime $p>B(D_{j+1})$ the coefficients are units and $p\nmid D_{j+1}$.
The diagonal projective curve has genus $(D_{j+1}-1)(D_{j+1}-2)/2$ and at most $3D_{j+1}$ boundary points.
The finite-field curve bound \cite[(1.5.1) and Theorem (1.6)]{Deligne1974} gives at least
\[
 p+1-(D_{j+1}-1)(D_{j+1}-2)\sqrt p-3D_{j+1}>0
\]
points with nonzero coordinates.
For the inequality put $t=\sqrt p>(D_{j+1}+1)^2$ and bound the subtracted quadratic coefficient by $D_{j+1}^2$.
A nonzero coordinate derivative lifts such a point to a unit solution.
Both invariants hold at the next stage.

Every new exponent is divisible by $Cn_j$, so the infinite products, including those divided by $C$, converge in the full power completion.
At a fixed finite prime the valuations stabilize and later factors are units; their growing factorial exponents tend to one in every finite quotient of the local unit group.
Thus $a_j,b_j,c_j$ converge locally to nonzero $a_p,b_p,c_p$.
The increasing error precision gives $a_p+b_p=c_p$.
The point $x_p=a_p/c_p$ realizes the required completed pair.
Its real signs are $(+,-)$, as for the point $37$.
The private prime supports give both infinite-support assertions.
\end{proof}

\subsection{Strict localization and a lift through any prescribed class}
For $r\ge2$ put
\[
 \mathcal R=\{(z_q)_{q\ne37}\in\prod_{q\ne37}\Z_{37}:z_q\to0\},
 \qquad (d_rz)_q=(q^{r-1}-1)z_q.
\]
The image $d_r\mathcal R$ below is the image, not its closure.

\begin{lemma}\label{lem-nil-strictlocalization}
There is a short exact sequence
\[
 0\longrightarrow H^2_{\cts}(G_S,\Z_{37}(r))
 \longrightarrow H^2_{\cts}(\GQ,\Z_{37}(r))
 \xrightarrow{\Psi_r}\mathcal R/d_r\mathcal R\longrightarrow0.
\]
For normalized continuous cochains factoring locally through the tame $37$-inertia quotient, choose $T_q,F_q$ with $F_qT_qF_q^{-1}=T_q^q$.
The map on a two-cocycle $f$ is represented by
\[
 z_q(f)=q^{-1}\left(f(F_q,T_q)-f(T_q^q,F_q)
                  -\sum_{j=1}^{q-1}f(T_q^j,T_q)\right).
\]
It is coefficient-compatible and satisfies
$z_q(\delta b)=(q^{r-1}-1)b(T_q)$.
\end{lemma}
\begin{proof}
At coefficients $T_n=\Z/37^n(r)$, arithmetic purity and localization, together with the arithmetic Galois comparison \cite[II, Remark~1.7(b) and Proposition~2.9]{Milne}, give the triangle
\[
 R\Gamma(G_S,T_n)\longrightarrow R\Gamma(\GQ,T_n)
 \longrightarrow\bigoplus_{q\ne37}R\Gamma(\F_q,T_n(-1))[-1].
\]
One first removes finitely many primes and then takes the filtered union.
Every finite-valued continuous cochain factors through a finite Galois quotient, which is ramified at finitely many primes, so this union gives the displayed absolute complex.
The procyclic residue-field resolutions give the two-term complex
\[
 \left[\bigoplus_{q\ne37}\Z/37^n
      \xrightarrow{d_r}\bigoplus_{q\ne37}\Z/37^n\right].
\]
Its inverse limit is $[\mathcal R\xrightarrow{d_r}\mathcal R]$.
Jannsen's derived-limit comparison \cite[Proposition~1.6, pp.~211--212]{Jannsen} applies here. The transition maps of these complexes and of the continuous-cochain complexes are surjective in every degree: lift the finitely many values of a finite-valued cochain.
Thus their derived inverse limits equal their ordinary inverse-limit complexes; the mapping fibre of one minus shift on the product makes this assertion and preservation of the triangles explicit.
In the resulting exact sequence $\ker d_r=0$ by torsion freeness.
Also $H^3_{\cts}(G_S,\Z_{37}(r))=0$: odd-primary finite cohomological dimension is two, and finite fixed-ramification second cohomology has zero derived inverse limit.
This proves the short exact sequence.

For the cochain formula, expand $\delta b(g,h)=g b(h)-b(gh)+b(g)$ and use $F_qT_q=T_q^qF_q$.
The sum over $T_q^j,T_q$ telescopes to $qb(T_q)-b(T_q^q)$, giving the asserted identity.
To identify this cochain map with localization, represent $f$ by its extension with multiplication
$(u,g)(v,h)=(u+gv+f(g,h),gh)$.
The discrepancy in $(0,F_q)(0,T_q)=(0,T_q)^q(0,F_q)$ is exactly $qz_q(f)$.
The comparison of the two inertia splittings divides this by $q$, since Frobenius sends the argument $T_q$ to $T_q^{1/q}$.
Frobenius acts on an inertia homomorphism by $q^{r-1}$.
The successive cyclic resolutions for inertia and Frobenius therefore give the displayed two-term purity complex with exactly this map.
Reduction modulo every $37^n$ is compatible, so its inverse limit is the map $\Psi_r$.
Normalization and finite ramification of each finite cochain reduction give $z_q(f)\to0$.
\end{proof}

\begin{proposition}\label{prop-nil-finite-depth37}
For every integer $R\ge3$ and $m\ge1$, the pair in Proposition~\ref{prop-nil-ordinary37} can be chosen with $d=R-1$, with $37\mid C$, and with a continuous section $\sigma_R$ of $E_R\to\GQ$ whose abelianization is its $37$-primary image.
In the finite Magnus quotient modulo $37^m$, this section agrees with the point-$37$ section.
\end{proposition}
\begin{proof}
We work relative to the point section $s_{37}$; its action on each central graded piece remains cyclotomic.
Use integral Hall coordinates in $N_r$ and its Magnus embedding through degree $r$, sending the two generators to $1+X,1+Y$.
Let $K_r(M)$ be the subgroup whose nonconstant Magnus coefficients are divisible by $M$.
It is characteristic, since substitution of integral generator series preserves this coefficient ideal.
Let $h_R$ be the number of Hall elements through weight $R$ and put
\[
 D_H=(R!)^{h_R+1},\qquad T_R=2(R!)^R.
\]
The Hall set section with all new weight-$r$ coordinates zero satisfies
\[
             K_{r-1}(D_HM)\longrightarrow K_r(M).
\tag{\(\dagger\)}
\]
Here is a denominator check valid also when $R\ge37$.
Lowest Hall polynomials have distinct leading words with coefficient one.
Extract their exponents successively in that order.
For an exponent $a\in M\Z_{37}$ and $k\le R$, the identity
$\binom ak=(a/k)\binom{a-1}{k-1}$ loses at most a factor $R!$.
There are at most $h_R$ extractions, and one further factor allows their extension through degree $R$.
This proves $(\dagger)$ with the stated conservative $D_H$.

For each $2\le r\le R$, choose a positive integer $B_r$ killing
$H^2_{\cts}(G_S,\Z_{37}(r))$.
Such an integer exists by the integral comparison with the $37$-primary part of the finite even group $K_{2r-2}(\Z)$ \cite[Classical Data~VI.8.1 and Theorem~VI.8.2]{Weibel}; localization at $37$ does not change that part.
Put
\[
 D_r^0=(2^{r-1}-1)(3^{r-1}-1),\qquad M_R=37^m,
 \qquad M_{r-1}=D_HB_rM_rD_r^0.
\]
Choose $C$ divisible by $24$, $37$, $M_1$, and all $T_RB_rM_r$.
Apply Proposition~\ref{prop-nil-ordinary37} with $d=R-1$ and a permissible $J$.
Its relative abelian classes are $C$th powers, so choose literal Kummer cocycles pointwise divisible by $M_1$.
They give the starting relative class-one section.

We record the local bound used in the induction.
At a fresh support prime $q\ne37$, let the ordinary valuation pattern be $(E,0),(0,E)$ or $(-E,-E)$.
For any class-$(r-1)$ section with this pair, let $f$ be the defect of its zero-new-coordinate Hall set lift.
Then, whenever the indicated ideals are integral,
\[
 \frac{z_q(f)}{q^{r-1}-1}\in
 \frac{E}{T_R\prod_{k=2}^{r-1}(q^k-1)}\Z_{37}^{b_r}.
\tag{\(\ddagger\)}
\]
If both valuations are zero and $q\notin\{2,3,37\}$, its residue is zero.
We now prove these assertions in the arithmetic action.

The tangential action is unramified at $q\ne37$ in class two by the formula in Section~\ref{sec-sel-nil}.
Inductively the next automorphism kernel is a submodule of
$\operatorname{Hom}(N_1,L_{i+1})$, of Frobenius weight $i$.
Wild and prime-to-$37$ tame inertia vanish there; the tame relation kills the remaining image by $q^i-q\ne0$ for $i\ge2$.
Thus the action is unramified in every class.
The point-$37$ section has zero inertia outside $2,3,37$: its abelian inertia is zero, and a first possible higher coordinate would be killed by the same torsionfree tame relation.

In class two write the inertia as $y^nx^m[x,y]^t$.
Its central coordinate belongs to $(E/2)\Z_{37}$.
For completeness, if $a,b$ are the local Kummer cocycles and $v_q(A)>0$, then $b=\delta u$, since $1-x_q$ is a principal $q$-unit and is uniquely $37$-divisible; the central primitive $a(g)\chi(g)u$ has inertia divisible by $E$.
If $v_q(B)>0$, use the primitive $-u b(g)$ with $a=\delta u$.
For the negative pattern $b=a+\delta u$ in odd-primary coefficients, use $a(g)^2/2+a(g)\chi(g)u$.
Its inertia is divisible by $E/2$.
The identities follow by expanding the cocycle equation.
Every other class-two lift has the same inertia coordinate because a $\Z_{37}(2)$-cocycle has zero inertia by the torsion-free relation $(q^w-q)c(T_q)=0$ for weight $w\ge2$.
Extending this inertia canonically through degree $R$ therefore gives Magnus coefficients divisible by $E/(2R!)$.

At the next weight $i$, write the inertia as its canonical lower lift times a central coordinate $Z_i$.
If $U_q$ is its Frobenius coordinate and $\varphi_q$ is the unramified point action, the tame relation gives
\[
 U_q\varphi_q(\overline V)U_q^{-1}\overline V^{-q}
                          =Z_i^{-q(q^{i-1}-1)}.
\]
Integral substitution, multiplication and conjugation preserve any integral Magnus ideal.
Extract the central coordinate, divide by the unit $q$ and by $q^{i-1}-1$, and allow a factor $R!$ to extend its Hall power through degree $R$.
Induction bounds the canonical weight-$i$ inertia by
\[
 \frac{E}{2(R!)^{i-1}\prod_{k=2}^{i-1}(q^k-1)}.
\]
For a set lift, its central relator is $qz_q(f)$ by Lemma~\ref{lem-nil-strictlocalization}; one further division gives $(\ddagger)$.
At $r=2$ the just-constructed ordinary primitive directly gives the stronger bound $z_q(f)/(q-1)\in(E/2)\Z_{37}$.
Zero abelian inertia gives zero successive coordinates and hence zero residue.
All these cochains factor through the tame quotient: the tangential action is unramified, and maps from wild or prime-to-$37$ tame inertia to the geometric pro-$37$ group vanish.

Suppose a relative class-$(r-1)$ section is pointwise in $K_{r-1}(M_{r-1})$.
Its Hall set lift lies pointwise in $K_r(L)$ with $L=B_rM_rD_r^0$, by $(\dagger)$.
Its normalized central defect $f$ therefore has all values divisible by $L$.
In particular $f/(B_rM_r)$ is an integral continuous two-cocycle.
At $q=2,3$, its residue is divisible by $D_r^0$ by the explicit integral cochain formula, so division by $q^{r-1}-1$ is integral.
At a fresh support prime from stage $j$, its absolute valuation is
\[
 E=Cn_j\prod_{k=2}^{R-1}(q^k-1).
\]
By $(\ddagger)$,
\[
 \frac{z_q(f/(B_rM_r))}{q^{r-1}-1}
 \in\frac{Cn_j\prod_{k=r}^{R-1}(q^k-1)}{T_RB_rM_r}\Z_{37}^{b_r}
 \subset n_j\Z_{37}^{b_r}.
\]
The residue is zero elsewhere away from $37$.
Thus these coordinatewise primitives are integral and tend to zero.
Lemma~\ref{lem-nil-strictlocalization} puts
$\beta=[f/(B_rM_r)]$ in the image of fixed-ramification cohomology.
Since $B_r\beta=0$, the class of $f$ is zero.
Choose a continuous integral cochain $h$ with $\delta h=-f$.

We also retain the finite congruence.
Reduction of $h$ modulo $M_r$ is a cocycle, and its connecting class for multiplication by $M_r$ is
\[
                    [\delta h/M_r]=-B_r\beta=0.
\]
Hence that reduced class lifts to an integral one-cocycle.
Lift a finite zero-cochain to adjust representatives, obtaining a cocycle $z$ with $z\equiv h\pmod{M_r}$ pointwise.
Then $h-z$ still corrects the defect and is divisible by $M_r$.
The resulting class-$r$ section lies pointwise in $K_r(M_r)$.
This completes the induction through the prescribed $R$.
Since $K_R(37^m)$ is characteristic, adjoining the finite image of the point action gives a genuine finite arithmetic quotient; the two section maps agree there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-infinite}]
Apply Proposition~\ref{prop-nil-finite-depth37} at the prescribed $R\ge32$.
For its completed classes $U=(A/[37])^{1/C}$ and $V=(B/[-36])^{1/C}$, each nonzero new valuation divided by $q^{31}-1$ is, up to sign,
\[
 n_j\prod_{\substack{2\le k\le R-1\\k\ne31}}(q^k-1).
\]
These are integral and tend to zero $37$-adically.
Lemma~\ref{lem-nil-cupstable} therefore preserves both cups with $c$.
Let $\sigma$ be the class-$31$ projection of the constructed $\sigma_R$, and choose a cocycle $z_g$ for it in the tangential splitting.
As in the proof of Theorem~\ref{thm-sel-nil}, define
\[
 \tau_a(g)=\exp\bigl(a c(g)\operatorname{ad}_X^{30}Y\bigr)z_g
                                      \quad\text{in class }31.
\]
Because $\sigma$ has a class-$32$ lift, its own obstruction is zero.
The same class-$32$ multiplication calculation gives
\[
 \operatorname{ob}_{32}(\tau_a)
   =a\bigl((\kappa(A)\cup c)[X,\operatorname{ad}_X^{30}Y]
          +(\kappa(B)\cup c)[Y,\operatorname{ad}_X^{30}Y]\bigr)
   =a\Omega.
\]
The vector is the one already shown to have exact order $37$, so the lift criterion follows.
A geometric conjugator must project to a stabilizer of $\sigma$ in class $30$.
The positive-weight stabilizer argument in Theorem~\ref{thm-sel-nil} makes that projection trivial, leaving a central conjugator in class $31$.
The coefficient of $X^{30}Y$ then makes $(a-b)c$ a coboundary.
The torsionfree weight-$31$ calculation in the proof of Theorem~\ref{thm-sel-nil} gives $a=b$.
Finally $\tau_0$ is the constructed projection of $\sigma_R$, as required.
\end{proof}

\section{Selected pairs with a finite later failure}\label{sec-nil-later}

We impose one additional Frobenius condition that excludes every sufficiently deep section above the selected pair.

\begin{theorem}\label{thm-nil-later}
For every finite $R\ge32$ and positive integers $m,N$, the ordinary infinite-support pair in Theorem~\ref{thm-nil-infinite} can further be chosen to satisfy the following conditions. Its two ratios $A/[37]$ and $B/[-36]$ are global $N$th powers in $\widehat{\Q^\times}$, and its class-$R$ section agrees with the point-$37$ section in the finite arithmetic Magnus quotient modulo $37^m$. Nevertheless the pair has no full geometrically pro-$37$ section.

More precisely, at a selected positive private support prime $q$, write $e=v_q(A)>0$. Its least empty unrestricted integral pro-$37$ section fibre is a finite class $r$ with
\[
                       R<r\le10(37^{v_{37}(e)+1}-1).
\]
The class-$31$ families of Theorem~\ref{thm-nil-infinite}, and any prescribed finite collection in Theorem~\ref{thm-sel-nil}, can be retained.
\end{theorem}

The preceding obstruction distinguishes predecessors above one pair. The next argument instead makes an entire lifting fibre empty. Its local criterion works at any odd coefficient prime at least five; we retain that generality to expose its elementary input.

\begin{lemma}\label{lem-nil-augmentation}
Let $p\ge5$, $a\ge1$ and $M=p^a$. The universal two-generator group $P_M$ of nilpotency class at most three and exponent dividing $M$ has order $M^5$. If $I$ is the augmentation ideal of $\F_p[P_M]$, then
\[
                         I^{1+10(M-1)}=0.
\]
\end{lemma}
\begin{proof}
Write $c=[x,y]$, $d=[c,x]$, $e=[c,y]$, with $[u,v]=uvu^{-1}v^{-1}$. The class-three Hall coordinates give unique expressions $x^iy^jc^hd^ue^v$. Their denominators involve only two and three, so reduction modulo $M$ gives $M^5$ elements. Equivalently, apply the class-three Baker--Campbell--Hausdorff law to the free Lie algebra over $\Z/M$ with weights $1,1,2,3,3$. Powers multiply logarithms, so its exponent divides $M$. In any class-three exponent-$M$ group all five Hall generators have order dividing $M$, which proves the universal property.

Put $X=x-1$, $Y=y-1$, $C=c-1$, $D=d-1$, $E=e-1$ in the group algebra. The monomials $X^iY^jC^hD^uE^v$ with all five exponents less than $M$ form a basis: their expansions in the ordered group basis are triangular with diagonal one. Each variable has $M$th power zero. Give them weights $1,1,2,3,3$. The collection rules are
\[
\begin{split}
YX&=XY+(1+X)(1+Y)((1+C)^{-1}(1+D)^{-1}(1+E)^{-1}-1),\\
CX&=XC+(1+X)(1+C)D,\\
CY&=YC+(1+Y)(1+C)E.
\end{split}
\]
The last two variables are central, and the inverses are finite geometric series. No term on the right has smaller weight than the left. Collection terminates: first order the $X,Y$ letters, then move every intervening $C$ to their right; the first step strictly decreases their inversion count, and the second decreases the remaining $C$ inversions without increasing the first count. Thus products preserve the weight filtration. Its positive part is $I$, and the largest weight of a nonzero ordered basis monomial is $10(M-1)$. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem-nil-localexclusion}
Let $p\ge5$, let $q\ne p$ be a rational prime with $q\equiv1\pmod p$, and let $e\ne0$ be an integer. Put
\[
                  B(p,e)=10\bigl(p^{v_p(e)+1}-1\bigr).
\]
In the tangentially marked geometrically pro-$p$ quotient of the tripod over $\Q_q$ through integral class $B(p,e)$, no continuous section has both tame-inertia abelian coordinates $(e,0)$ and a geometric Frobenius image in $Z(H_p)\setminus\{1\}$, where $H_p$ is the class-two exponent-$p$ quotient.
\end{lemma}
\begin{proof}
Write $k=v_p(e)$, $M=p^{k+1}$ and $s=B(p,e)$. The group $P_M$ of Lemma~\ref{lem-nil-augmentation} is a characteristic quotient. The arithmetic action descends to it, and its first three Hall coordinates reduce to the quotient $H_p$.

Suppose the asserted local section exists, with geometric inertia and Frobenius coordinates $V,U$. The tangential action is unramified at $q$; the positive-weight tame argument used in Section~\ref{sec-nil-infinite} proves this for every coefficient prime different from $q$. If $\varphi$ is Frobenius, then
\[
 U\varphi(V)U^{-1}=V^q,\qquad \varphi(x)=x^q,\qquad
 \operatorname{gr}_i\varphi=q^i.
\]
In the rational class-$s$ Hall group over $\Q_p$, solve successively in central weights, dividing by $q^i-1$, to obtain $W$ with $W^{-1}U\varphi(W)=1$. Hence $V'=W^{-1}VW$ satisfies $\varphi(V')=(V')^q$ and has abelian image $(e,0)$. At the first higher weight where $V'$ differs from $x^e$, their difference is killed by $q^i-q\ne0$. Thus $W^{-1}VW=x^e$.

This rational conjugacy is used only to deduce integral cyclic-word identities. The sums of Magnus coefficients over every cyclic orbit of words through degree $s$ are equal for $V$ and $x^e$, because conjugation changes a series by an additive algebra commutator. The quotient of the integral word module by cyclic rotations is free, with those orbits as basis. Their integral difference is therefore an integral sum of additive commutators. Evaluate these identities, not the rational element $W$, in $\F_p[P_M]$. Lemma~\ref{lem-nil-augmentation} kills every term of degree greater than $s$. The images of $V$ and $x^e$ are equal in the group algebra modulo additive commutators. This quotient has the conjugacy classes of $P_M$ as basis, so some $h\in P_M$ satisfies $h^{-1}Vh=x^e$.

After this geometric conjugation the Frobenius coordinate is $U'=h^{-1}U\varphi(h)$. Its nonzero central image in $H_p$ is unchanged, because $\varphi$ acts trivially on $H_p$ when $q\equiv1\pmod p$. The tame relation gives $U'x^{qe}(U')^{-1}=x^{qe}$. In the class-three Lie basis $X_0,Y_0,C_0=[X_0,Y_0],D_0=[C_0,X_0],E_0=[C_0,Y_0]$, write
\[
 \log U'=aX_0+bY_0+cC_0+dD_0+fE_0.
\]
Then
\[
 \log(U'x^{qe}(U')^{-1})
 =qeX_0-qebC_0+qe(c+ab/2)D_0+qeb^2E_0/2.
\]
Since $v_p(qe)=k$, equality modulo $p^{k+1}$ first forces $b=0\pmod p$ and then $c=0\pmod p$. A central element of $H_p$ also has zero $a,b$ coordinates, so its central coordinate cannot be nonzero. This is the required contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-later}]
In Proposition~\ref{prop-nil-finite-depth37} choose $C$ divisible also by $N$; all previously required factors are retained. We impose one extra compatible condition on the first positive support prime $q$ of Proposition~\ref{prop-nil-ordinary37}.

Let $H=H_{37}$, and reduce the point-$37$ section in its tangential class-two exponent-$37$ quotient. Together with the cyclotomic character this is a homomorphism
\[
 \rho:G_{\Q}\longrightarrow H\rtimes\F_{37}^{\times}.
\]
It is surjective. Over $\Q(\mu_{37})$, the Kummer characters of $37,-36$ are independent, as their valuations at $37$ and $2$ show. Their images therefore span $H^{\rm ab}$; commutators then generate its center. The cyclotomic image is also full. The commutator subgroup of $H\rtimes\F_{37}^{\times}$ is exactly $H$: a scalar different from one produces its abelian coordinates, and their commutators produce the center. If $L$ is the fixed field of the kernel, its maximal abelian subfield is $\Q(\mu_{37})$.

Put $n=J!$ and let $F=\Q(\mu_D)$ be the full first-stage CRT field in Proposition~\ref{prop-nil-ordinary37}. Its specified automorphism $\sigma_F$ is the identity on $\Q(\mu_n)$. Set
\[
 R_b=F((-36)^{1/n}),\qquad R'=R_b(37^{1/37}).
\]
The radical lemma gives an extension of $\sigma_F$ to $R_b$ fixing the displayed root. The classes of $37,-36$ are independent modulo $37$th powers in any cyclotomic field: a nontrivial rational combination has a valuation at $37$ or $2$ prime to $37$, and its real $37$th-root field is nonnormal, so cannot lie in an abelian extension. The cyclic extension $R_b/F$ has degree $n/4$ and unique degree-$37$ subextension $F((-36)^{1/37})$. Hence $R_b\cap F(37^{1/37})=F$, and the chosen automorphism extends to $R'$ fixing both roots.

Since $L\cap F=\Q(\mu_{37})$, the group of $LF/F$ is $H$. The extension $R'/F$ is abelian and contains its maximal abelian subextension. Consequently
\[
 LF\cap R'=F(37^{1/37},(-36)^{1/37}).
\]
Choose a nonzero central element $z\in H$. Its action on $L$ and $\sigma_F$ on $F$ agree, and their combined action agrees with the preceding automorphism on the displayed intersection. Chebotarev supplies arbitrarily large primes $q$ satisfying all original CRT and radical conditions and $\rho(\operatorname{Frob}_q)=z$, up to conjugacy. Conjugation may rescale $z$ but cannot make it zero. Continue the rest of the original prime recursion unchanged. All ordinary-pair, cup-preservation and class-$R$ lifting conclusions persist.

We claim that every integral class-two section above this pair has the same $H$ reduction as the point-$37$ section, after geometric conjugation. Choose the literal convergent Kummer cocycles from the products. Every new exponent is divisible by $37$, so their reductions are the literal point cocycles. The central difference of two reductions is an $\F_{37}(2)$-cocycle. At a fresh support prime $t$, write $(a,b,c)$ for the logarithmic inertia coordinates and $(A_0,B_0,C_0)$ for the geometric Frobenius coordinates in class two. The tame relation gives, with a harmless fixed sign convention,
\[
                 (t-1)c=B_0a-A_0b.
\]
Here $(a,b)$ is $(e_t,0)$, $(0,e_t)$ or $(-e_t,-e_t)$. The exponent formula contains
\[
 e_t=C n_j\prod_{k=2}^{R-1}(t^k-1),\qquad
                         e_t/(t-1)\in37\Z_{37}.
\]
Thus $c$ is zero modulo $37$. This uses the tame factors, not merely divisibility of $e_t$ by $37$. At every other prime outside $2,3,37$, the same integral tame relation with $a=b=0$ gives $c=0$. At $2,3$ the difference is killed by $q'(q'-1)$, which is a unit modulo $37$. It is therefore unramified outside $37$.

The integral comparison with $K_3(\Z)$, whose 37-primary part is zero, gives $H^1(G_S,\Z_{37}(2))=0$. The integral comparison and $K_2(\Z)=\Z/2$ \cite[VI.10.1.1]{Weibel} give $H^2(G_S,\Z_{37}(2))=0$. The coefficient sequence therefore gives $H^1(G_S,\F_{37}(2))=0$. Our difference is a coboundary, proving the claim. At the selected $q$, such a central coboundary has zero Frobenius value, because $q\equiv1\pmod{37}$; geometric conjugation also preserves the central value. Thus every integral lift has this same nonzero central Frobenius image.

The ordinary inertia abelianization there is $(e,0)$, where $e=E_0(q)\ne0$. Lemma~\ref{lem-nil-localexclusion} excludes every global lift through class $10(37^{v_{37}(e)+1}-1)$ already after localization at $q$. Class $R$ is nonempty. Projection makes nonemptiness downward closed, so a least empty class exists, is greater than $R$, and is at most the stated upper bound. There is no full pro-$37$ section above the pair. Finally, $N\mid C$ makes the two ratios global $N$th powers, as required.
\end{proof}

\section{The finite-depth construction at every coefficient prime}
We now retain the real-place term and perform the finite induction simultaneously at all coefficient primes. No compatibility across increasing nilpotency classes is asserted here.

\begin{proof}[Proof of Theorem~\ref{thm-nil-allprime}]
Fix $R,N$ and the optional finite set $W$. The Hall-coordinate constants $D_H,T_R$ in Proposition~\ref{prop-nil-finite-depth37} are ordinary integers. Their proofs work over every $\Z_\ell$: the leading Hall words have coefficient one, and the identity
\[
                    \binom ak=\frac ak\binom{a-1}{k-1}
\]
loses at most the displayed factorial denominators, including at small coefficient primes. Substitution by the arithmetic action preserves the integral Magnus ideals. We specify the two coefficient-dependent steps before repeating the induction.

For $r\ge2$, the group $K_{2r-2}(\Z)$ is finite by finite generation and Borel's rank formula \cite[IV.6.9 and IV.1.17--1.18, author pp.~59 and 12]{Weibel}. Choose
\[
                         B_r=2\,|K_{2r-2}(\Z)|.
\]
This integer annihilates
$H^2_{\cts}(G_{\Q,\{\ell,\infty\}},\Z_\ell(r))$ for every $\ell$. At odd $\ell$, this is the integral comparison already used. At $\ell=2$, the exact comparison is \cite[VI.9.11, author pp.~57--58]{Weibel}. Its signature parameter satisfies $0\le\rho<r_1=1$, so is zero over $\Q$. When $r\not\equiv0\pmod4$, the group is the two-primary part of $K_{2r-2}(\Z[1/2])$. When $r\equiv0\pmod4$, its kernel under restriction to the real place is that group, and the remaining image has exponent at most two. The factor two in $B_r$ retains this term. Inverting $\ell$ does not change the $\ell$-primary part: the adjacent nonzero finite-field $K$-groups have order a power of $\ell$ minus one.

We also need strict integral localization at $\ell=2$. With
\[
 \mathcal R_\ell=\{(z_q)_{q\ne\ell}:z_q\in\Z_\ell,\ z_q\to0\},
 \qquad(d_rz)_q=(q^{r-1}-1)z_q,
\]
its statement is
\[
 0\longrightarrow H^2_{\cts}(G_{\Q,\{\ell,\infty\}},\Z_\ell(r))
 \longrightarrow H^2_{\cts}(G_{\Q},\Z_\ell(r))
 \longrightarrow\mathcal R_\ell/d_r\mathcal R_\ell
 \longrightarrow0.
\]
The denominator is the image. The coefficient-compatible supports triangle and its inverse-limit proof in Lemma~\ref{lem-nil-strictlocalization} apply with $\ell$ in place of $37$. For completeness, the final long exact sequence has the map from fixed-ramification third cohomology to absolute third cohomology; at two it must not be replaced by zero. For a finite coefficient module, \cite[I.4.10(c), author p.~57]{Milne} identifies degree at least three with real cohomology. Fixed-ramification second cohomology and real second cohomology are finite, so their relevant derived inverse limits vanish. Integral real restriction therefore identifies the source of this third-cohomology map with its real group and factors through its target, proving injectivity. This gives the same short exact sequence at two. The explicit normalized tame-cochain formula of Lemma~\ref{lem-nil-strictlocalization} is unchanged: its only additional scalar $q^{-1}$ is an $\ell$-adic unit when $q\ne\ell$.

The initial ordinary local class-two bound also holds at two, with the sign class retained. Here are explicit primitives. Write the class-two cocycle in the order $y^b x^a [x,y]^h$, so that $\delta h=-a\cup b$. At a finite place $q\ne\ell$, the Kummer class of a principal unit is zero, since taking $\ell$th powers is bijective on that group. For the positive inertia patterns $(E,0)$ and $(0,E)$, one of $a,b$ is consequently a coboundary; its elementary cup primitive has inertia value in $E\Z_\ell$.

For the negative pattern, choose Tate coordinates with
\[
 \epsilon(g)=\frac{\chi(g)-1}{2}=\kappa(-1)(g),\qquad
                         b=a+\epsilon+\delta u.
\]
The function
\[
                 h(g)=\frac{a(g)(a(g)+\chi(g))}{2}
                              +a(g)\chi(g)u
\]
is integral, also in $\Z_2$, because $\chi(g)$ is odd. Here $(\delta h)(g,h)=\chi(g)^2h(h)-h(gh)+h(g)$; direct expansion gives $\delta h=-a\cup b$. On tame inertia $\chi=1$, so its value belongs to $(E/2)\Z_\ell$. Any other integral central primitive has the same inertia: their difference is a $\Z_\ell(2)$-cocycle and the tame relation kills its inertia by the nonzero integer $q-1$. Thus the starting bound, and the subsequent factorial/tame-relator bounds proved in Proposition~\ref{prop-nil-finite-depth37}, hold at every coefficient prime.

Put
\[
 D_r^{\rm old}=\prod_{q\in\{2,3,37\}}(q^{r-1}-1),\qquad
 M_R=N,\qquad M_{r-1}=D_H B_r M_rD_r^{\rm old}
                   \quad(2\le r\le R).
\]
Choose the constant $C$ of Proposition~\ref{prop-nil-ordinary37} divisible by $24$, $37$, $M_1$, every $T_RB_rM_r$, and every $M_w$ for $w\in W$. Increase $J$ as permitted there. The ordinary prime recursion already takes place in the full power completion and has
\[
 E_j(q)=C n_j\prod_{k=2}^{R-1}(q^k-1),
                   \qquad n_j\longrightarrow0\text{ in }\widehat{\Z}.
\]
Its two relative classes are global $M_1$th powers. Choose their literal Kummer cocycles pointwise divisible by $M_1$.

Fix a coefficient prime $\ell$. Suppose the relative class-$(r-1)$ section is pointwise in $K_{r-1}(M_{r-1})$. Its Hall set lift is in $K_r(B_rM_rD_r^{\rm old})$, so the normalized central defect $f$ is divisible by $B_rM_rD_r^{\rm old}$. At an old support prime $q\in\{2,3,37\}$ different from $\ell$, the explicit residue of $f/(B_rM_r)$ can be divided integrally by $q^{r-1}-1$. At a fresh support prime the already proved tame bound gives
\[
 \frac{z_q(f/(B_rM_r))}{q^{r-1}-1}
 \in\frac{C n_j\prod_{k=r}^{R-1}(q^k-1)}{T_R B_rM_r}
                     \Z_\ell^{b_r}
 \subseteq n_j\Z_\ell^{b_r}.
\]
The residue is zero at the remaining primes away from $\ell$. These literal primitives tend to zero, so strict localization puts
$\beta=[f/(B_rM_r)]$ in the image of fixed-ramification second cohomology. The arithmetic bound gives $B_r\beta=0$, hence $[f]=0$.

Choose a continuous integral $h$ with $\delta h=-f$. Its reduction modulo $M_r$ has zero connecting class, since
\[
                       [\delta h/M_r]=-B_r\beta=0.
\]
It therefore agrees, after an integral coboundary adjustment, with the reduction of an integral one-cocycle. Subtract that one-cocycle from $h$. The resulting correction is pointwise divisible by $M_r$ and still bounds $-f$. This completes the class-$r$ induction while retaining the finite congruence. Continuous finite-valued cochains lift by choosing lifts of their finitely many values, so the coefficient exact sequences used here are literal continuous-cochain sequences.

Perform this finite induction for every $\ell$. A finite nilpotent group is the product of its Sylow groups, so the geometric class-$R$ pronilpotent quotient is $\widehat N_R$. Its arithmetic action preserves these characteristic factors. The product of the corrected component cocycles is continuous and has the full prescribed abelian pair. The characteristic Magnus subgroup modulo $N$ gives a finite arithmetic quotient, and its section map is literally the point-$37$ map by the prescribed congruence. Since $N\mid C$, the two ratios are global $N$th powers.

The choices of $C,J$ retain all the coefficient-$37$ cup identities and the optional first-prime condition in Theorem~\ref{thm-nil-later}. For each $w\in W$, twist only the $37$ component of the projected base section and leave its other components fixed. Those components already lift through class $R$, so the full obstruction has just the displayed $37$ component. Nonconjugacy and the exact scalar lift criterion follow from that component. For the finite-support pair, use the point section at every other coefficient prime. Finally, the selected $37$-primary empty fibre makes the full fibre empty at the same upper bound, while the full class-$R$ construction proves its lower nonemptiness. This proves every assertion with its fixed finite-depth quantifiers.
\end{proof}

\section{Compactness after fixing the abelian cocycle}
\label{sec-nil-compactness}
This section supplies the precise inverse-limit statement relevant to
the remaining infinite-support question. Fix a coefficient prime
$\ell$, put $G=G_{\Q}$, and use the groups $N_{r,\ell}$ above.
For spaces of continuous cochains we use the compact-open topology.
Because $G$ is compact, it is the topology of uniform convergence
in the profinite coefficient topology.

\begin{lemma}[Compact higher-weight cocycles]
\label{lem-nil-higher-cocycles}
For $w\ge2$, the module $Z^1(G,\Z_\ell(w))$ is finite free over
$\Z_\ell$ and compact in its cochain topology. The same holds for
a finite direct sum of these Tate modules.
\end{lemma}
\begin{proof}
At $q\ne\ell$ a cocycle restricts to an additive homomorphism on
inertia. Wild inertia has no pro-$\ell$ image; on tame inertia the
Frobenius relation gives $(q^w-q)c(T_q)=0$. Torsion-freeness gives
$c(T_q)=0$. The cocycle therefore factors through
$G_{\{\ell,\infty\}}$. This is the argument of
the torsion-free relation $(q^w-q)c(T_q)=0$ for weight $w\ge2$, with arbitrary $\ell$.

For each $m$, only finitely many continuous cocycles of this fixed
Galois group have values in $\Z/\ell^m(w)$. Indeed the cocycle
together with the fixed finite cyclotomic action gives a homomorphism
to a fixed finite semidirect product. Its kernel cuts out a Galois
extension of bounded degree, unramified outside the same finite set.
Hermite--Minkowski finiteness gives finitely many such extensions
\cite[Theorem~8.42 and proof, p.~151]{ant}; each finite
Galois group has finitely many maps to the target. Thus the inverse
limit of these finite cocycle sets is compact. It is exactly the
integral cocycle module, because continuity into the inverse limit
is equivalent to continuity at every finite level.

Reduction modulo $\ell$ has finite image and kernel precisely
$\ell Z^1(G,\Z_\ell(w))$: division by $\ell$ of a cocycle
whose values are all divisible by $\ell$ remains a continuous
integral cocycle. Choose finitely many representatives generating
that finite image. Successive division of the remainder by $\ell$
expresses every cocycle as a convergent $\Z_\ell$-linear
combination of these representatives. Completeness proves finite
generation, and torsion-freeness proves freeness. The product
argument gives the finite-direct-sum assertion.
\end{proof}

\begin{theorem}[A fixed abelian fibre is compact]
\label{thm-nil-fixed-fibre}
Fix one literal continuous cocycle $a:G\to N_{1,\ell}$.
Let $\mathcal S_r(a)$ be the space of continuous crossed
homomorphisms $c:G\to N_{r,\ell}$ with abelianization exactly
$a$. Then $\mathcal S_r(a)$ is compact. It has a continuous
surjective parametrization by a closed subset of a finite power of
$\Z_\ell$, with each Hall coordinate polynomial over $\Q_\ell$
in the parameters and fixed continuous cochains as coefficients.
No finite-support hypothesis is imposed on $a$.
\end{theorem}
\begin{proof}
We prove the stronger parametrization statement by induction on $r$.
At $r=1$ the parameter set is one point. Suppose the assertion
holds at $r-1$ with compact parameter set
$P\subset\Z_\ell^d$. In the Hall model of
the Hall coordinates used in Theorem~\ref{thm-sel-nil}, a lift is obtained by adjoining a
continuous cochain $z:G\to L_r$, where
$L_r\simeq\Z_\ell(r)^{b_r}$. The cocycle equation has the form
\[
                  \delta z=B(t),\qquad t\in P.
\]
Multiplication and the arithmetic substitution laws are polynomials
of bounded degree at this fixed class. By the induction hypothesis,
$B(t)$ is a finite polynomial in $t$ whose coefficients are fixed
continuous $\Q_\ell$-valued two-cochains, one for each coordinate
of $L_r\otimes\Q_\ell$.

Let $M$ be their finitely generated $\Z_\ell$-span in that
Hausdorff cochain space. It is torsion-free, hence finite free.
Its lattice topology equals its subspace topology: a basis defines
a continuous injection from a compact finite power of $\Z_\ell$
into a Hausdorff space, so is a homeomorphism onto its image.
The submodule
\[
             M_B=M\cap\delta C^1(G,L_r)
\]
is a submodule of a finite module over the noetherian ring
$\Z_\ell$. It is finite free and closed. Choose a basis
$b_1,\ldots,b_s$ and continuous integral primitives
$z_1,\ldots,z_s$ with $\delta z_i=b_i$. These choices define
a continuous linear right inverse to $\delta$ on $M_B$.

The parameter subset $P'=\{t\in P:B(t)\in M_B\}$ is closed
and compact. For every $t\in P'$, all central coordinates of
lifts are its chosen primitive of $B(t)$ plus
$Z^1(G,L_r)$. Lemma~\ref{lem-nil-higher-cocycles} makes the
latter a finite free compact module. Hence the full space of
lifts is the continuous image of $P'\times\Z_\ell^e$ and is
compact. In a basis of $M_B$, the coefficients of $B(t)$ are
restrictions of $\Q_\ell$-linear forms on its finite-dimensional
span. They remain polynomial in $t$. Adding the fixed basis
cocycles preserves the required polynomial coordinate description,
so the induction closes.

Only the higher-weight differences were made unramified outside
$\{\ell,\infty\}$. The fixed degree-one cocycle itself may
have infinite ramification support. This proves the assertion with
exactly its stated hypothesis.
\end{proof}

\begin{corollary}[A compatible section over a fixed pair]
\label{cor-nil-inverse-limit}
If $\mathcal S_r(a)$ is nonempty for every $r$, then
$\varprojlim_r\mathcal S_r(a)$ is nonempty and gives a section
of $F_\ell\rtimes G\to G$ with abelianization $a$.
The same conclusion holds after imposing any prescribed family of
compatible local conjugacy classes, provided the resulting space
is nonempty at every level.
\end{corollary}
\begin{proof}
The transition maps are continuous. In the compact product
$\prod_r\mathcal S_r(a)$, finitely many compatibility equations
can be solved by choosing a section at the highest occurring level
and projecting it. The finite-intersection property gives a
compatible family. Its inverse-limit map is continuous and obeys
the cocycle identity.

The natural map $F_\ell\to\varprojlim_rN_{r,\ell}$ is an
isomorphism. Every finite quotient of a pro-$\ell$ group is a
finite $\ell$-group and hence nilpotent; therefore every open
normal subgroup contains a sufficiently deep closed lower-central
term. Finite quotients give injectivity, while the
finite-intersection property in compact $F_\ell$ gives
surjectivity. A continuous bijection of profinite groups is an
isomorphism of topological groups.

For a fixed local cocycle, its conjugacy orbit is the continuous
image of the compact group $N_{r,\ell}$ in the local cochain
space and is therefore closed. Restriction of cochains is
continuous. Each prescribed local condition cuts out a closed
subspace, so any collection of such conditions preserves compactness.
Their assumed compatibility and levelwise nonemptiness give the
same finite-intersection argument. This proves the local assertion.
\end{proof}

For a fixed full completed abelian pair, the same argument may be
applied to every coefficient prime and the resulting sections
multiplied. This conclusion still requires that particular pair to
have a nonempty fibre at every depth. The construction of
Theorem~\ref{thm-nil-allprime}, which chooses its pair after the depth,
does not supply that premise.

\subsection{One fixed ordinary pair and all finite geometric tests}
For full finite geometric quotients, the analogous compatibility
principle is already part of Harari--Stix descent
\cite[Propositions~1.1--1.2, Lemma~1.4 and Theorem~2.1]{HarariStix}.
We spell out its application to the completed pairs used here.
Unlike the preceding nilpotent statement, it requires the same
local point sections throughout.

\begin{corollary}[Finite tests for one fixed ordinary pair]
\label{cor-sel-fixed-pair-finite-tests}
Let $(A,B)\in(\widehat{\Q^\times})^2$ be realized by an ordinary
point $x_p\in U(\Q_p)$ at every finite prime, and fix its ordinary
real component. The following conditions are equivalent.
\begin{enumerate}
\item There is a continuous section of $\Pi_U\to G_\Q$ with
completed pair $(A,B)$ whose localization is the point section
of $x_p$ at every finite prime and has the prescribed real component.
\item For every $N\subset\Delta_U$ normal in $\Pi_U$ and of
finite index in $\Delta_U$, the quotient $\Pi_U/N$ has a
continuous section locally geometrically conjugate to those same
point sections at every place.
\item For every such $N$, the joint quotient
$\Pi_U/(N\cap\overline{[\Delta_U,\Delta_U]})$ has a continuous
section with pair $(A,B)$ and with those same full joint local
point classes.
\end{enumerate}
In the second and third conditions any cofinal family of such
subgroups suffices. No separate compatibility assumption on the
chosen sections is needed.
\end{corollary}
\begin{proof}
The implications from the first condition to the third and from
the third to the second follow by projection. We prove the converse
to the second condition, retaining literal section maps until
the local conjugacy step.

Fix a representative of the rational-point section $s_3$.
For $Q=\Delta_U/N$, this identifies $\Pi_U/N$ with
$Q\rtimes G_\Q$, with a fixed continuous action on the finite
group $Q$. Let $\mathcal C_N$ be the set of its continuous section
maps which have the stated local conjugacy classes. It is nonempty
by assumption. We first prove it is finite.

Choose one crossed homomorphism $c_0$ in this set. For any other
one $c$, the function $d(g)=c(g)c_0(g)^{-1}$ is a crossed
homomorphism for the twisted action
\[
       g*h=c_0(g)\,g(h)\,c_0(g)^{-1}\qquad(h\in Q).
\]
Its class is locally trivial at every place. Choose a finite
Galois extension $L/\Q$ over which this twisted action is trivial.
The restriction $d|_{G_L}$ is a homomorphism to $Q$ and is
trivial on every local decomposition group of $L$: restriction
of a local coboundary becomes the constant cocycle when the
action is trivial. Its finite image is therefore trivial by
Chebotarev over $L$. Consequently $d$ factors through
$\operatorname{Gal}(L/\Q)$. Both this group and $Q$ are finite,
so there are only finitely many possible $d$, and hence only
finitely many literal section maps in $\mathcal C_N$.
This is the finite-fibre argument of Harari--Stix
\cite[Lemma~1.4]{HarariStix}; it does not assume that the family
$(x_p)$ is integral outside a fixed finite set.

Projection defines maps $\mathcal C_{N'}\to\mathcal C_N$ when
$N'\subseteq N$. The product of these nonempty finite sets is
compact. Any finitely many compatibility equations can be
satisfied by taking a section at a common refinement and
projecting it. Their closed solution sets therefore have the
finite-intersection property. A compatible family exists,
without a surjectivity assumption on the transition maps.
The geometric group $\Delta_U$ is topologically finitely generated,
so its characteristic finite-index subgroups are cofinal;
in particular these $\Pi_U$-stable quotients recover $\Delta_U$.
The corresponding crossed homomorphism into
$\varprojlim_N Q=\Delta_U$ is continuous because each finite
projection is continuous. It defines a section $s$ of $\Pi_U$.

At a fixed place $v$, choose one point section $s_{x_v}$, taking
any real point in the prescribed component when $v=\infty$.
For every $N$, the geometric elements conjugating $s|_{G_v}$
to $s_{x_v}$ modulo $N$ form a nonempty closed subset of
$\Delta_U$. A common refinement shows that these subsets have
the finite-intersection property. Compactness of $\Delta_U$
gives one geometric conjugator at every place for the full
section. All points in the chosen real component give the same
real section class.

It remains to identify the global completed pair. The map
\[
 \widehat{\Q^\times}\longrightarrow
                  \prod_v\widehat{\Q_v^\times}
\]
is injective. Indeed, at exponent $n$, a rational representative
which is an $n$th power at every finite place has all valuations
divisible by $n$, so is a rational $n$th power up to sign. For
even $n$ the real place determines that sign, and for odd $n$
the sign itself is an $n$th power. Apply this at every exponent
to each coordinate of the quotient of the pair of $s$ by
$(A,B)$. The local matching just proved makes that quotient
locally trivial, and hence globally trivial. This proves the
first condition and the equivalence. Cofinal families give
the same inverse limit and the same conjugator intersection.
\end{proof}

\subsection{Compact families of ordinary completed pairs}
Equip $\widehat{\Q^\times}$ with the inverse-limit topology of
its discrete power quotients $\Q^\times/(\Q^\times)^n$.
This topology is essential in the next statement.

\begin{proposition}[Closed feasible loci and compact families]
\label{prop-sel-compact-family-tests}
Let $\mathcal O\subset(\widehat{\Q^\times})^2$ be the locus
of everywhere ordinary completed pairs, with their ordinary
real components. For an arithmetic normal finite-index
subgroup $N\subset\Delta_U$, let $\mathcal O_N$ consist of
those pairs whose local point sections are matched, up to
geometric conjugacy at every place, by a continuous section
of $\Pi_U/N$.

Each $\mathcal O_N$ is closed in $\mathcal O$. The locus
$\mathcal S\subset\mathcal O$ coming from full continuous
sections with those ordinary local point sections is also
closed. If $P\in\mathcal O\setminus\mathcal S$, then one
finite geometric quotient excludes every ordinary pair in
some power-class neighbourhood of $P$.

For every compact $K\subset\mathcal O$, the following
conditions are equivalent:
\begin{enumerate}
\item $K\cap\mathcal O_N$ is nonempty for every $N$;
\item $K\cap\mathcal S$ is nonempty.
\end{enumerate}
Consequently, if $K$ contains no pair of such a full section,
one finite geometric quotient excludes every member of $K$.
Any cofinal family of the subgroups $N$ suffices.
\end{proposition}
\begin{proof}
We give the uniform ramification argument as well as the
compactness step. The latter is the fixed-family descent
principle of Corollary~\ref{cor-sel-fixed-pair-finite-tests}.

First, on the ordinary locus the local centre $x_p$ depends
continuously on the completed pair. All the spaces in question
are metrizable: for the global completion use the countable
cofinal exponents $n!$, and give each countable power quotient
the discrete topology. Suppose ordinary pairs converge to an
ordinary pair and their local centres have a subsequence
converging in the compact space $\mathbf P^1(\Q_p)$.
A limit at zero, one or infinity would make, respectively,
the completed class $B$, $A$ or $-A/B$ equal to one, since the
corresponding regular function $1-t$, $t$ or $t/(t-1)$ tends
to one. Each equality contradicts the ordinary limit pair.
Thus the limit lies in $U(\Q_p)$; continuity and injectivity
of the local multiplicative Kummer map identify it with the
centre of that pair. Every convergent subsequence has this
same limit, so the centres converge. At the real place the
two signs determine the component and are continuous modulo
squares. No closedness of the entire ordinary locus is being
asserted here.

For a fixed finite geometric quotient $Q=\Delta_U/N$, the
local point-section class in that quotient is locally constant
on $U(\Q_p)$. Indeed it is evaluation of a finite \'etale torsor.
After a finite Galois extension splitting its fibre at a given
point, disjoint Hensel neighbourhoods of the fibre points
continue those points uniquely near the given point; their
Galois permutations, and hence the torsor class, remain the
same. The analogous real class is constant on each component.

We next prove local finiteness of the possible literal global
section maps at this fixed quotient.
Use $s_3$ to write $\Pi_U/N=Q\rtimes G_\Q$, and let $F$
be the finite image of its action on $Q$. Set $e=\exp(Q)$.
Partition $\mathcal O$ into its clopen exponent-$e$ cylinders.
Fix one cylinder $W$ and rational representatives of its two
power classes. Outside a finite set $S_0$, every valuation of
either coordinate of every pair in $W$ is divisible by $e$.
More generally, any compact set has finite image in these
discrete power quotients; no compactness of the entire
completion is assumed.

The universal finite \'etale $Q$-torsor with this arithmetic
action spreads over $U_{\Z[1/S]}$ after enlarging $S_0$ to a
finite set $S$. Enlarge $S$ also by the primes dividing $e$,
the ramification of $F$, and the primes two and three.
Here spreading only uses finite presentation: the finite
algebra, its \'etaleness, its group action and its torsor
identities all descend after finitely many denominators are
inverted. The ambient compactification
$\mathbf P^1_{\Z[1/S]}$ is regular and its three boundary
sections are disjoint smooth divisors.

Let $p\notin S$ and take a centre supplied by any pair in $W$.
If its reduction is in $U$, evaluation of the extended torsor
is unramified. Otherwise let $z=t$, $1-t$ or $1/t$ be the
boundary coordinate at its reduction, and let
$m=v_p(z(x_p))>0$. Then $e$ divides $m$. In the strict local
ring of the compactification at that boundary point, the
orders of the geometric inertia groups divide $e$ and are
prime to $p$. Indeed $p\nmid e$ implies $p\nmid |Q|$ by
Cauchy's theorem, so the geometric cover after strict
localization has degree prime to $p$. The tame Kummer form
of Abhyankar's lemma
\cite[Expos\'e~XIII, Proposition~5.2 and Corollary~5.3,
original pp.~428--430]{SGA1} makes the pulled-back cover
\'etale after adjoining $z^{1/e}$. The strict henselian
valuation ring over $\Z_p$ contains this root at the given
point: its valuation is $m/e$, and its unit part has an
$e$th root by Hensel's lemma. Evaluation is consequently
unramified here as well. This argument allows nonintegral
centres at infinitely many primes; only their contact
multiplicities modulo $e$ matter.

The reference action is unramified outside $S$. Thus geometric
conjugacy to these local point sections forces every matching
global cocycle $c:G_\Q\to Q$ to be trivial on inertia outside
$S$: when inertia acts trivially on $Q$, conjugating the
trivial inertia cocycle leaves it trivial. Each $c$ therefore
gives a homomorphism to the fixed finite group $Q\rtimes F$
unramified outside $S$. Its kernel field has degree at most
$|Q\rtimes F|$. Hermite--Minkowski, in its bounded-degree,
fixed-ramification form \cite[Theorem~8.42, printed p.~151]{ant},
gives finitely many such kernel fields. There are finitely
many maps from each resulting finite Galois group into
$Q\rtimes F$. Hence there are only finitely many possible
literal cocycles $c$.

For each of these finitely many cocycles, the set of pairs in
$W$ whose centres give its local classes at every place is
closed in $W$: at each place the local class is a continuous
map to a discrete set, and one takes an intersection of its
closed fibres. Their finite union is exactly
$\mathcal O_N\cap W$. Since the cylinders form a clopen
partition, $\mathcal O_N$ is closed in $\mathcal O$.
By Corollary~\ref{cor-sel-fixed-pair-finite-tests},
$\mathcal S=\bigcap_N\mathcal O_N$, so $\mathcal S$ is
closed as well. If $P\notin\mathcal S$, some
$\mathcal O_N$ excludes it. The relatively open complement
contains a basic power-class neighbourhood of $P$ in
$\mathcal O$, proving the neighbourhood assertion.

Finally put $K_N=K\cap\mathcal O_N$. If all $K_N$ are
nonempty, any finite collection contains the nonempty set
$K_{N'}$ for a common refinement $N'$. Compactness of $K$
gives a pair in $\bigcap_N K_N$.
Corollary~\ref{cor-sel-fixed-pair-finite-tests} supplies its
full section with those same ordinary local point sections.
The converse follows by projection. If the intersection is
empty, finitely many closed sets already have empty
intersection; a common refinement then gives one empty
$K_N$. Cofinal systems have the same intersection.
\end{proof}

The proposition does not produce a compact family passing
all tests. It replaces that fixed-pair search by an equivalent
compact-family formulation: it is enough to construct one
compact family of infinitely supported ordinary pairs for
which every finite quotient is passed by some member.
The pair may vary with the quotient within this one family.
The constructions which choose a new family after the
quotient do not supply this premise.

\begin{corollary}[Separation from rational point pairs]
\label{cor-sel-compact-rational-pairs}
The set
\[
 \mathcal R=\{([a],[1-a]):a\in\Q\setminus\{0,1\}\}
 \subset (\widehat{\Q^\times})^2
\]
is closed and discrete for the topology of discrete power
quotients. If a compact set $K$ is disjoint from $\mathcal R$,
then for some integer $n\ge1$ no member of $K$ has the same
pair of $n$th-power classes as any rational point.
Consequently a compact family of infinitely supported ordinary
pairs cannot pass every finite geometric test using images of
rational point sections, even if the rational point is allowed
to depend on the test and on the member of the family.
\end{corollary}
\begin{proof}
Fix a pair of fourth-power classes, represented by
$a,b\in\Q^\times$. Each rational parameter in that pair lifts
to a rational point with $XYZ\ne0$ on
\[
                     aX^4+bY^4=Z^4.
\]
This is a smooth plane quartic: its three partial derivatives
cannot vanish at a projective point. It is geometrically
integral and has genus three. Faltings's theorem
\cite[\S6, Theorem~7, pp.~25--26]{faltings} makes its rational
points finite. Therefore each fourth-power cylinder meets
$\mathcal R$ in a finite set. Such a cylinder is open, and the
ambient completion is Hausdorff. Removing the finitely many
unwanted points proves both that $\mathcal R$ is closed and
that each of its points is isolated in $\mathcal R$.

The fourth-power image of $K$ is finite, by compactness and
discreteness. There are consequently only finitely many
rational parameters whose fourth-power pairs occur in that
image. For each of these finitely many point pairs $r$, the
complement of the compact, hence closed, set $K$ contains
an open power-class cylinder about $r$. Choose an exponent
$n_r$ defining such a cylinder. Take $n$ divisible by four
and all the $n_r$. If the $n$th-power pair of a rational point
occurred in the image of $K$, its fourth-power pair would
make it one of the finite candidates, but its $n_r$ projection
would exclude it. This is a contradiction.

The quotient with geometric group $(\Z/n\Z(1))^2$ records
exactly these two Kummer classes. Thus no rational point
section in this quotient can match the full local point
classes of a pair in $K$: equality at all places would force
equality of the global $n$th-power classes by the elementary
local-to-global injection used above. This proves the final
assertion. The argument supplies no effective bound for $n$.
\end{proof}

\section{What remains open}
The completed pairs in Proposition~\ref{prop-sel-infinite} have compatible power classes at all places. The remaining finite-test problem is to find one infinitely supported ordinary pair for which every finite geometric quotient has a section matching its fixed local centres. Corollary~\ref{cor-sel-fixed-pair-finite-tests} shows that compatibility then follows from the known descent principle; it is not an additional premise. Equivalently, by Proposition~\ref{prop-sel-compact-family-tests}, it suffices to find one compact family of such pairs for which every finite quotient is passed by some member. Theorem~\ref{thm-ordinary-finite-quotient} chooses its pair after the finite test and does not provide that compact family. Corollary~\ref{cor-sel-compact-rational-pairs} shows that a family staying disjoint from rational point pairs cannot pass all tests using rational point components, even if those points vary with the test. In the opposite direction, Theorem~\ref{thm-sel-realization} identifies a unique marked elliptic parameter whenever one representation is finitely ramified. General recognition of the section within that fibre requires excluding finite cusp localizations with more than one label. The isomorphisms of Tate modules alone give no identification of arbitrary splittings in a cusp packet.

The four accompanying programs enumerate fixed points in affine permutation groups, verify the marked four-torsion calculation by addition on finite elliptic curves, recover the twenty-one parameters, verify the irregular-pair arithmetic at 37, and regenerate all 611 local fourth-power witnesses for the order-512 exclusion. They test the computations underlying the proofs. They do not decide finite ramification for an unspecified section, prove a density statement by sampling primes, or test the modularity theorems. The analytic inputs are qualitative Chebotarev and the Weil bound over finite fields. No hypothesis on zeros of number-field $L$-functions occurs.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the paper in December 2026. A separate instance of the same model proved the density, realization and finite-character puncture theorems again from their statements before reading their proofs, then read the whole paper and reran the four programs. Claude Opus~5.5 (Anthropic) at effort max had read in full the four earlier manuscripts from which the paper was assembled and recomputed their finite claims with programs of its own. Claude Fable~5.2 (Anthropic) at effort max read the whole paper, reran the four programs with the same output, wrote the title and this paragraph, and corrected entries of the bibliography. The programs, the table of local centres used in Section~\ref{sec-sel-detector} and the records of the checks are in the \href{\workbenchurl}{workbench}, indexed at \url{\recordurl}. No human has checked this paper, and none of it is formalized. The text and computations are dedicated to the public domain under CC0~1.0.

\end{document}